\documentclass[11pt]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,longtable,array,microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage{hyperxmp}

\hypersetup{keeppdfinfo=true,pdftitle={White Blocks in the Conant Gasket: Persistence, Colours, and a Visual Appendix},pdfauthor={Justin Candler},
pdfsubject={v2, 3 January 2027. DOI 10.5281/zenodo.25921288},
pdfdoi={10.5281/zenodo.25921288},pdflicenseurl={https://creativecommons.org/licenses/by/4.0/},
pdfcopyright={Copyright 2027 Justin Candler. CC BY 4.0.}}
\makeatletter
\newcommand{\paperfoot}{\hfil{\normalfont\scriptsize White blocks in the Conant gasket\enspace
\textperiodcentered\enspace Candler\enspace\textperiodcentered\enspace v2\enspace
\textperiodcentered\enspace\href{https://doi.org/10.5281/zenodo.25921288}{doi:10.5281/zenodo.25921288}}\hfil}
\def\@oddfoot{\paperfoot}\let\@evenfoot\@oddfoot
\let\originalfirst\ps@firstpage
\def\ps@firstpage{\originalfirst\def\@oddfoot{\paperfoot\llap{\normalfont\small\thepage}}\let\@evenfoot\@oddfoot}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\theoremstyle{plain}
\newtheorem*{cornerlemma}{Corner lemma}
\newtheorem*{coreprop}{Proposition (the case $M\le m$)}
\theoremstyle{definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\mk}[1]{{\normalfont\footnotesize\sffamily[#1]}\ \ignorespaces}
\newcommand{\plate}[3]{\begin{figure}[p]\centering\includegraphics[width=#1\textwidth]{figures/#2}\caption{#3}\end{figure}}

\title[White blocks in the Conant gasket]{White blocks in the Conant gasket:\\ persistence, colours, and a visual appendix}
\author{Justin Candler}
\address{Nous Enterprises LLC}
\date{First draft 31 December 2026. Version 2, 3 January 2027}

\begin{document}
\begin{abstract}
Jim Conant's gasket is drawn by shooting rays across a square and toggling the pen at every line they cross. Large blocks seem to stay white for ever, and in 2026 Conant asked for a convincing proof. We give one that can be checked by hand and has been verified in Lean, and then follow the question outwards. For the gasket itself we find the area, the dimension, the shapes and the contacts of the white blocks, complete McIlroy's list of facet shapes, and explain the symmetric patches and colour-symmetric trains that he observed. For the wider family in which gaps are cut into $b$ parts and the pen has $m$ colours, we determine when white blocks occur and when they fill the page. In one exceptional family they always occur but never fill it. For $b=2$ they cover exactly $\frac{17}{40}$ with eight colours. With $2^k$ colours and $b=2$ their area falls exponentially in $k$, with a very small proved rate. Each white block of the original gasket already decides what happens there with eight colours. Inside the open square the gasket is the common boundary of the two outcomes. A single conserved parity makes the same kind of decision at every later doubling of the number of colours. When a prime $\ell$ does not divide $b(b-1)$, the colours seen after $k$ subdivisions of a blank page span exactly $k^2+k+2$ functions modulo $\ell$, so no finite automaton reading base-$b$ digits computes the picture; the proof uses a continued fraction of power series. With labels in a non-commutative group the picture depends on the order of the crossings, and yet the quaternion gasket and the dihedral gasket of order eight agree on which points end white outside a set of area zero. Each leaves about $7.907\%$ of the page white. In a cube the order in which the directions are cut decides everything: for an even number of colours, only the natural order and its cyclic rotations can leave permanent white boxes among fixed orders. Alternating $123$ and $132$ gives white boxes of total volume one for every power of two. A visual appendix collects the pictures.
\end{abstract}
\maketitle
\begin{center}\footnotesize
\href{https://orcid.org/0009-0000-8579-5495}{Justin Candler, Nous Enterprises LLC}
\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
\quad\href{https://doi.org/10.5281/zenodo.25921288}{Version record}
\quad\href{https://nousentllc.github.io/conant-gasket/verification/draft-3/Conant-Draft-3-Verification.html}{\underline{Verify the proofs}}\\
The linked report identifies the Lean statements, their hypotheses and the remaining gaps.
\end{center}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Start with a square and its frame. Shoot vertical rays down from the top edge, one midway between each pair of neighbouring verticals, then horizontal rays in from the left edge in the same way, and repeat. A ray starts with the pen down and toggles the pen each time it meets a segment already drawn. The result, after nine rounds, is Figure \ref{fig:gasket}. Jim Conant found the construction while drawing by hand, posted it in 2019, and showed it at the G4G16 meeting in February 2026 \cite{talk}. Neil Sloane named it and entered it in the OEIS \cite{oeis}. The large white blocks look permanent. Conant asked for a convincing proof that they are.

\begin{figure}[t]
\centering
\includegraphics[width=0.62\textwidth]{figures/plate_gasket.png}
\caption{Conant's gasket after 18 stages.}
\label{fig:gasket}
\end{figure}

The proof is short (Section \ref{sec:persist}). Attach six parities to each cell of the dyadic grid. They determine those of the four cells inside it by linear formulas. If all six vanish they vanish for ever, and nothing is drawn in the cell again. The rest of the paper is what one finds by not stopping there.

\subsection*{Main results}
Here $b$ is the number of parts into which each gap is cut and $m$ the number of pen colours; the colour of a ray is the sum of the colours it has crossed, modulo $m$. Conant's gasket is $b=m=2$. The idea of other labels is Art Terlep's, and the picture for $b=2$, $m=4$ was first shown by him \cite{slides}.

Throughout, bubbles \emph{fill} a page or cube when their union has full area or volume. The uncovered set may still contain points.
\begin{enumerate}
\item[(A)] \emph{Persistence.} Two squares of side $\frac18$, and many smaller ones, are never entered (Theorems \ref{main}, \ref{blocks}).
\item[(B)] \emph{Geometry.} The white blocks have total area $1$, the gasket has dimension $1.9446\ldots$, every white block is a square or an upright $1\times2$ rectangle, two of them never share a piece of an edge but some meet at corners, and a point chosen uniformly on the page waits $\frac{1097}{38}$ levels on average to land in one (Section \ref{sec:geom}).
\item[(C)] \emph{Facets.} McIlroy's list of the shapes of the regions is incomplete. We give the complete list and show that every facet with both sides at least $3$ starts an infinite family. The symmetric patches and trains he observed come from three linear maps (Section \ref{sec:facets}).
\item[(D)] \emph{Classification.} From a blank page, white blocks never occur if some prime of $m$ does not divide $b$. Otherwise they fill the page, except when $8\mid m$ and $b\equiv2\pmod4$. For unequal cuts across and down we determine when bubbles fill the page for prime powers of colours. In some exceptional cases their existence at higher powers remains open (Section \ref{sec:class}).
\item[(E)] \emph{The exceptional family.} There white blocks always occur and never fill the page. A single number attached to each small cell decides, and a parity that no subdivision changes tells its fate at each doubling of the colours. For $b=2$, $m=8$ the white part is $\frac{17}{40}$, and for four other rules we compute the fraction by exact finite walks. For $b=2$ the white part has area one with two or four colours, then shrinks at every doubling from four colours onwards and tends to $0$, exponentially in the number of doublings, though we prove it only with a tiny rate (Corollary \ref{strict}, Theorems \ref{vanish}, \ref{power} and \ref{unit}). It tends to $0$ for $b=6,10,14,\dots$ too (Theorem \ref{allcuts}). With eight colours a random point has on average $24.6$ binary digits that decide its fate, in the sense that flipping any one of them reverses it (Proposition \ref{fragile}; Section \ref{sec:exc}).
\item[(F)] \emph{Fate.} For $b=2$, all sufficiently deep cells inside a block left white with $2^j$ colours already decide what happens there with $2^{j+1}$ and $2^{j+2}$ colours (Section \ref{sec:fate}).
\item[(G)] \emph{Independent colours.} If a prime $\ell$ does not divide $b(b-1)$, the colours seen after $k$ subdivisions of a blank page span exactly $k^2+k+2$ functions modulo $\ell$. So no finite automaton computes the picture from the base-$b$ digits of the cell (Section \ref{sec:indep}).
\item[(H)] \emph{Cut and paste.} In the gasket, any pattern of cells can be made permanently white by changing lines only within one cell of it (Section \ref{sec:graft}).
\item[(I)] \emph{Other groups, dimensions and orders.} The quaternion and dihedral drawings differ, but their white sets agree up to a set of area zero. In dimension $D\ge2$, for the natural order $1,2,\ldots,D$ and its cyclic rotations, the first power of two for which white boxes fail to fill the cube is $2^{D+1}$. For $D\ge3$ every other fixed order leaves no permanent white box for any even number of colours. In three dimensions alternating $123$ and $132$ gives full white volume for every power of two (Section \ref{sec:beyond}).
\end{enumerate}

\subsection*{What each statement rests on}
Each result carries a mark indicating the evidence for it.
\begin{itemize}
\item \mk{\textbf{Lean}} A formal proof is available for the stated mathematical content or for the formulation specified in Appendix \ref{app:lean}. Where Lean works with finite levels, a recurrence or a model, the passage to the language of the drawing may still require an argument on paper. Hypotheses remain in force.
\item \mk{By hand} The proof is in the text. With \emph{finite check}, a program verifies finitely many cases that the proof names.
\item \mk{Computed} The statement is the result of a computation, in exact arithmetic unless the mark says otherwise.
\end{itemize}
Mixed marks separate the parts. There are $62$ numbered results and two unnumbered ones in Section \ref{sec:exc}, the Corner lemma and the proposition for $M\le m$. Of these $64$, $51$ carry the Lean mark, including both unnumbered results and the external proof of Theorem \ref{count}. Four carry mixed marks, one is computed and eight are proved by hand. Table \ref{ledger} records the checks. No person has reviewed the mathematics yet.

The equal-cut classification in (D), the persistence and area statements in (A) and (B), the value $\frac{17}{40}$, the dichotomy behind (E) and cut and paste (H) have been proved in Lean~4 with Mathlib, starting from the pen rule itself. A second project, without Mathlib, works with cubes: it proves the threshold $2^{D+1}$, also with odd weights on the sheets, and what the order of the cuts changes. Appendix \ref{app:lean} says exactly what is covered and what is not. Theorem \ref{vanish}, the longest proof here, is now covered too, and so are the power of $k$ in Theorem \ref{power}, the exponential decay in Theorem \ref{unit}, the twins of Theorem \ref{twins}, the fate law (Theorem \ref{fate}), the shapes of the white blocks (Theorem \ref{shape}), the conserved parity of Theorem \ref{parity}, the count of independent colours (Theorem \ref{indep}) and the fact that the blank page is not automatic (Theorem \ref{blank}). So are the shapes of the facets and their families (Theorems \ref{shapes} and \ref{families}), the equal chances of the odd residues (Proposition \ref{odd}), and the finite-level bounds of Theorem \ref{allcuts} for $b=6,10,14,\dots$. Some other results rest on finite computations. The text says which, and Table \ref{ledger} lists the support for each result. ``Gemini'' and ``Co-Scientist'' both mean Google's AI Co-Scientist, which runs on Gemini; ``Uriel'' means OpenAI's ChatGPT through Uriel (Section \ref{sec:how}); and ``the script'' means the program named in Appendix \ref{app:prog}. What single cells remember of their past, and what can be reconstructed from samples of cells, is the subject of a companion paper \cite{memory}. The number of regions and the machine with $81$ states were settled first by others (Section \ref{sec:facets}). How our results on colours and groups compare with the work of Terlep and Conant is set out under ``Earlier work'' in Section \ref{sec:how}. We have not reviewed any unreleased work, and we claim no priority for these results.

\section{The rule and the running sums}\label{sec:rule}

\subsection{The rule}
Fix integers $b,m\ge2$. A \emph{doodle} is any starting picture on a grid of cells: arbitrary colours in $\Z/m$ on their sides. Colour $0$ is blank. The \emph{blank page} has one cell and a frame of colour $1$. One \emph{level} adds $b-1$ evenly spaced vertical rays in every gap, coming down from the top, and then $b-1$ horizontal rays in every gap, coming in from the left. The colour of a ray at any moment is the sum of the colours of the lines it has crossed, frame included. Old lines keep their colours.

Cells are named by their column $p$, counted from the left, and their row $q$, counted from the top. Let $v(p,q)$ and $h(p,q)$ be the colours of the left and top sides. It is often useful to let colours be integers; the picture with $m$ colours is then the reduction modulo $m$. A cell is a \emph{bubble} for $m$ colours if every line drawn inside it at every later level has colour $0$.

\subsection{Running sums}
Put
\[
P(p,q)=\sum_{k\le q}h(p,k),\qquad R(p,q)=\sum_{k\le p}v(k,q),
\]
and let $X$, $Y$ be the \emph{strict} running sums, $(XF)(p,q)=\sum_{l<p}F(l,q)$ and $(YF)(p,q)=\sum_{k<q}F(p,k)$. Put $\beta=b-1$ and $T_e=R+\beta XP+eP$ for $0\le e<b$.

\begin{lemma}\label{step}\mk{\textbf{Lean}}
Let $0\le e,f<b$. At the child $(bp+e,bq+f)$ of the cell $(p,q)$,
\begin{equation}\label{one}
R'=T_e,\qquad P'=P+\beta\,YT_e+f\,T_e .
\end{equation}
The new verticals in the cell have colour $P$ and the new horizontals have colour $T_e$. So a cell is a bubble exactly when $P=0$ and $T_e=0$ for all $e$, in it and in all its descendants.
\end{lemma}

\begin{proof}
A new vertical in column $p$ has crossed the horizontals of that column down to row $q$, so its colour is $P$, in every row of the block. Along a row, each full block over column $l<p$ adds $v+\beta P$ and the last block adds $v+eP$. This gives $R'$, which is also the colour of a new horizontal. Down a column, each full block of rows adds $h+\beta T_e$ and the last adds $h+fT_e$.
\end{proof}

For $P,R$ and their running sums we need the effect of one level on sums of sums.

\begin{lemma}\label{transfer}\mk{\textbf{Lean}; also by hand}
Let $F$ be a function of the row, let $s\in\{0,1\}$, and let $G(bk+f)=\binom fsF(k)$ one level later. For $j\ge1$,
\[
(Y^jG)(bq+f_0)=\sum_{i=0}^{j}c_i\,(Y^iF)(q)
\]
with integers $c_i=c_i(j,s,f_0)$; for $j=0$ this holds with $c_0=\binom{f_0}s$. Moreover
\begin{enumerate}
\item[(a)] $c_j=b^j$ when $s=0$, and $c_j=\binom b2b^{j-1}$ when $s=1$;
\item[(b)] if a prime power $r=\ell^t$ divides $b$, $t\ge1$, then for $i\ge1$ the coefficient $c_i$ is $0$ modulo $\ell^k$ unless $ri\le j+s+(r-1)(k-1)$.
\end{enumerate}
The same holds for $X$ and columns.
\end{lemma}

\begin{proof}
$(Y^jG)(y)=\sum_{x<y}\binom{y-x-1}{j-1}G(x)$. The part from the block of $q$ itself is a multiple of $F(q)$. A block $k<q$ at distance $d=q-k$ contributes $g(d)F(k)$ with $g(d)=\sum_{f<b}\binom fs\binom{bd+f_0-f-1}{j-1}$, a polynomial in $d\ge1$ of degree at most $j-1$, because $bd+f_0-f-1\ge0$ there. By Newton's formula $g(d)=\sum_i c_i\binom{d-1}{i-1}$, where $c_i$ is the $(i-1)$st difference of $g$ at $d=1$, an integer. The leading coefficient of $g$ is $\sum_{f<b}\binom fs\cdot b^{j-1}/(j-1)!$, which gives (a).

For (b), let $E$ be the shift of the fine row and $\Delta=E-1$. A step in $d$ is $E^b$, so $c_i$ is a value of $(E^b-1)^{i-1}\Sigma_s\binom{y}{j-1}$ with $\Sigma_s=\sum_{f<b}\binom fsE^{-f}$. Modulo $\ell$, $E^b-1$ is divisible by $\Delta^r$ and $\Sigma_s$ by $\Delta^{r-1-s}$. Both hold over $\Z$ up to terms divisible by $\ell$, and $E^b-1$ is always divisible by $\Delta$. A product that is not $0$ modulo $\ell^k$ uses at most $k-1$ of these error terms, each costing at most $r-1$ powers of $\Delta$. So it contains at least $\Delta^{r(i-1)+(r-1-s)-(r-1)(k-1)}$, which kills $\binom y{j-1}$ unless the exponent is at most $j-1$.
\end{proof}

\subsection{A finite machine}
The \emph{order} of $X^iY^jP$ and $X^iY^jR$ is $\max(i,j)$.

\begin{lemma}\label{finite}\mk{\textbf{Lean}; also by hand}
Let every prime of $m$ divide $b$, and let $\ell^k$ be the power of $\ell$ in $m$. Modulo $\ell^k$, the sums of order at most $k+1$ at a cell determine the same sums at its children, linearly. The sums of a larger order at the children depend only on sums of smaller order at the cell.
\end{lemma}

\begin{proof}
Let $r$ be the power of $\ell$ in $b$. In \eqref{one}, $P'$ contains one extra $Y$ only in the term $YT_e$, which is constant in $f$, and $T_e$ contains one extra $X$ only in $XP$, which is constant in $e$. By Lemma \ref{transfer}(b), an order $j$ at a child therefore needs orders at most $1+\lfloor(j+(r-1)(k-1))/r\rfloor$ at the parent. This is at most $k+1$ for $j\le k+1$, and less than $j$ for $j>k+1$.
\end{proof}

The Lean proof shows that order at most $k$ already gives a closed system. We keep $k+1$ below; it does no harm.

When $m\mid b$, the simplest case, fewer sums suffice. Call $(P,R,XP,YP,YR,XYP)$ the \emph{tally} of a cell.

\begin{lemma}\label{tally}\mk{\textbf{Lean}}
If $m\mid b$, the tally of a cell modulo $m$ determines the tallies of its children, linearly. If it vanishes, the cell is a bubble.
\end{lemma}

\begin{proof}
Let $c=b(b-1)/2$. For $j=1$ Lemma \ref{transfer} reads $X(F)\to bXF+eF$ and $X(eF)\to cXF+\binom e2F$, and the same for $Y$ and $f$. Since $b\equiv0$, the only terms of \eqref{one} that gain a further $X$ or $Y$ are those that carry a factor $e$ or $f$, namely $eP$, $\beta eYP$ and $fT_e$. So no sum outside the tally appears. If the tally vanishes, so do $P$ and all $T_e$, here and in all descendants.
\end{proof}

For $b=m=2$, with $T=R+XP+eP$ and $S=YR+XYP+eYP$, the formulas are
\begin{equation}\label{two}
\begin{aligned}
P'&=P+S+fT, & R'&=T,\\
(XP)'&=XYP+fXP+e\bigl(P+YR+XYP+f(R+XP)\bigr), & (YR)'&=fT,\\
(YP)'&=S+f(P+S), & v'&=(1-e)v+eP,\\
(XYP)'&=(1+f)XYP+e\bigl(YR+XYP+f(P+YR+XYP)\bigr), & h'&=(1-f)h+fT .
\end{aligned}
\end{equation}
The blank page starts with $v=h=P=R=1$ and the other sums $0$. So the bits of any cell follow from the binary digits of $p$ and $q$, read together from the top, by linear updates modulo $2$: the picture is computed by a finite automaton. It has $81$ states $(v,h,\text{tally})$, of which $77$ have a nonzero tally. This also makes the set of drawn segments $2$-recognizable, so every question about it in first-order logic with addition and the function ``largest power of $2$ dividing $n$'' can be decided by an algorithm \cite{bhmv}.

\begin{remark}[Half steps]
One level is the same half step applied twice, with rows and columns exchanged in between. If $C_t$ is the colour function of the lines added at stage $t$, then $C_{t+1}=C_{t-1}+A_tC_t$, where $A_t$ adds up, along the direction of the stage, the new lines passed so far. This is the recurrence of a continued fraction. We meet it in Corollary \ref{cf} as an actual continued fraction and in Section \ref{sec:indep} as one of power series.
\end{remark}

\subsection{Every region is a rectangle}

\begin{proposition}\label{junction}\mk{By hand}
Start from a blank page, with any $b$ and $m$. At every point inside the page that lies on a drawn line, some drawn line runs straight through. So the lines divide the page into rectangles. If there are $F$ of them, and lines end on other lines (or on the frame) at $T$ points and cross at $X$ points, then
\[
T+2X=2F-2 .
\]
With two colours no two lines cross.
\end{proposition}

\begin{proof}
Let two grid lines meet at a point inside the page. The older one was drawn when the younger was not there, so its colour is the same on both sides of the point. If this colour is not $0$, the older line runs through. If it is $0$, the younger ray does not change its colour at the point, so it runs through or is blank on both sides.

A region that is not a rectangle, or has a hole, has a corner on its boundary where the lines turn and none runs straight through. Each of the $F$ rectangles has four corners. An end of a line on another makes two of them, a crossing four, and a corner of the page one. Hence $4F=4+2T+4X$. With two colours a ray toggles at every drawn line that it meets, so it is blank on one side.
\end{proof}

For $m=2$ McIlroy knew that the regions are rectangles \cite{M}. The general statement and the count are due to Gemini.

\section{Conant's question}\label{sec:persist}

In this section $b=m=2$.

\begin{theorem}\label{main}\mk{\textbf{Lean}}
If a cell has tally zero at some level, then no segment is ever drawn in its interior. Conversely, if its tally is not zero, a segment is drawn in its interior within the next two levels.
\end{theorem}

\begin{proof}
The first part is Lemma \ref{tally}. The converse is a check of the $63$ nonzero tallies, so it holds for every doodle.
\end{proof}

\begin{theorem}\label{blocks}\mk{\textbf{Lean}}
The squares
\[
B_1=[\tfrac58,\tfrac34]\times[\tfrac38,\tfrac12]\qquad\text{and}\qquad B_2=[\tfrac34,\tfrac78]\times[\tfrac78,1]
\]
($y$ measured downward) are never entered by any segment.
\end{theorem}

\begin{proof}
They are the cells $(5,3)$ and $(6,7)$ at level 3. In binary $5=101$, $3=011$, $6=110$, $7=111$. Apply \eqref{two} three times to each:
\begin{center}
\small
\begin{tabular}{lcccccc@{\qquad}lcccccc}
\toprule
\multicolumn{7}{l}{$B_1$: cell $(5,3)$} & \multicolumn{7}{l}{$B_2$: cell $(6,7)$}\\
$(e,f)$&$P$&$R$&$XP$&$YP$&$YR$&$XYP$&$(e,f)$&$P$&$R$&$XP$&$YP$&$YR$&$XYP$\\
\midrule
start&1&1&0&0&0&0&start&1&1&0&0&0&0\\
$(1,0)$&1&0&1&0&0&0&$(1,1)$&1&0&0&1&0&1\\
$(0,1)$&0&1&1&1&1&0&$(1,1)$&0&1&1&1&1&1\\
$(1,1)$&0&0&0&0&0&0&$(0,1)$&0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
Both tallies are zero, so Theorem \ref{main} applies.
\end{proof}

This answers the question by hand. Both theorems have also been proved in Lean~4, twice for the first half of Theorem \ref{main}: once with the pen rule defined by toggling at each drawn segment, and once for general $b$ and $m$ (Appendix \ref{app:lean}).

\begin{figure}[t]
\centering
\includegraphics[width=0.88\textwidth]{figures/bubbles.png}
\caption{(a) The gasket after 14 stages, with permanent bubbles shaded (those narrower than $4/1024$ are omitted). (b) The empty block that contains $B_1$ after 6, 8, 10 and 12 stages.}
\label{fig:bubbles}
\end{figure}

Conant described the blocks as being shaved: their margins shrink but do not vanish. This is exact.

\begin{theorem}[The shaving]\label{shave}\mk{By hand, finite check}
Let $n\ge3$ and $u=2^{n-3}$. At level $n$, in units of $2^{-n}$, the empty block containing $B_1$ is $[5u-1,6u]\times[3u-1,4u+1]$ and the one containing $B_2$ is $[6u,7u+1]\times[7u-1,8u]$.
\end{theorem}

\begin{proof}
The cells along a side of $B_i$ at level $n$ are the descendants of its level-3 neighbours reached by digits that keep hugging that side. Their states form a finite set, and in every one of them the wall named in the theorem is drawn. The same holds for the corner cells. The script checks every member of these sets.
\end{proof}

So the block around $B_1$ measures $(\frac18+2^{-n})\times(\frac18+2\cdot2^{-n})$, and each open side loses half its remaining margin per level (Figure \ref{fig:bubbles}b). $B_1$ and $B_2$ are the two largest white blocks, because at level 6 every other empty block already has area at most $54/4096<1/64$.

\section{The shape of the gasket}\label{sec:geom}

Again $b=m=2$. Let $K$ be the closure of the set of all drawn segments. A \emph{white block} is a connected component of the complement of $K$ in the open square.

\begin{theorem}\label{size}\mk{Area and growth rate: \textbf{Lean}; dimension: by hand with a finite check}
The white blocks have total area $1$, so $K$ has area $0$. Its Hausdorff and box dimensions both equal $\log_2\lambda=1.94462\ldots$, where $\lambda=3.84937\ldots$ is the largest real root of
\[
q(y)=y^7-5y^6+20y^4-8y^3-16y^2+16y-16 .
\]
\end{theorem}

\begin{proof}
Each of the 81 states has a zero-tally descendant within three levels. So every three levels at least $1/64$ of the area not yet in bubbles joins them, and the remainder is at most $(63/64)^{\lfloor n/3\rfloor}\to0$.

Call a cell \emph{live} if its tally is nonzero. Let $A$ be the matrix on the $77$ live states, counting each child digit separately, even when two digits lead to the same state. Direct integer calculation (\texttt{3-checks/verify\_dimension.py}) gives $A^6>0$ entrywise and
\[
 \det(yI-A)=y^{34}(y-2)^6(y-1)^{14}(y+1)^8
 (y^2-2)^2(y^2-2y-2)^2 q(y).
\]
The other factors have roots of modulus at most $1+\sqrt3$, and $q$ has a real root between $3$ and $4$. Thus by Perron--Frobenius the spectral radius is the largest real root $\lambda$ of $q$. The number $L_n$ of live cells at depth $n$ is of order $\lambda^n$.

For the lower bound, code infinite live paths by nested closed squares. By Theorem \ref{main} every square along the path has a segment drawn in its interior at some stage. The limiting point therefore belongs to $K$. This is a graph-directed construction with disjoint open child squares \cite{mw}. Here is a direct mass estimate. For a positive right eigenvector $h$ of $A$ with eigenvalue $\lambda$, assign each edge from $i$ to $j$ probability $h_j/(\lambda h_i)$. At each vertex the probabilities sum to one. Starting at the blank page, any particular path of length $n$ has probability at most $(\max h/\min h)\lambda^{-n}$ by cancellation. A ball of radius $2^{-n}$ meets at most $16$ closed squares at that level, so the projected probability of the ball is $O(\lambda^{-n})$, even at points with several addresses. The mass distribution principle gives $\dim_{\rm H}K\ge\log_2\lambda$.

For the upper bound, stop each path at its first bubble or at level $n$, whichever comes first. The interior of a bubble misses $K$, but its boundary may meet $K$. At level $j$ there are at most $4L_{j-1}$ first bubbles, since their parents were live. We cover the boundary of each first bubble separately, including any edge shared with a neighbouring square. Each boundary takes $O(2^{n-j})$ squares of side $2^{-n}$ to cover. Including the frame and the surviving squares gives a cover of size
\[
 O\!\left(2^n+L_n+\sum_{j=1}^n L_{j-1}2^{n-j}\right)=O(\lambda^n)
\]
because $\lambda>2$. The upper box dimension is therefore at most $\log_2\lambda$. Together with the lower bound this proves both dimension claims. See also the general result for automatic sets \cite{bgs}.
\end{proof}

With $p(x)=x^7-x^6-2x^5+2x^4-4x^3+4x-4$ one has $q(x^2)=-p(x)p(-x)$. The reciprocal of $p$ is the factor of degree $7$ in Barker's formula for the number of regions (Theorem \ref{count}). So the number of regions and the dimension are governed by the same number (Figure \ref{pl:spectrum}).

\begin{theorem}\label{wait}\mk{\textbf{Lean}}
Choose a point uniformly on the unit page and follow its cell one level at a time. The mean number of levels until its cell is in a white block is $\frac{1097}{38}\approx28.87$. For the purpose of this waiting time the $77$ kinds of crossed cell fall into $9$ classes, with mean waits
\[
\tfrac{555}{38},\ \tfrac{819}{38},\ \tfrac{490}{19},\ \tfrac{517}{19},\ \tfrac{55}{2},\ \tfrac{528}{19},\ \tfrac{530}{19},\ \tfrac{536}{19},\ \tfrac{1097}{38}.
\]
The $9\times9$ matrix that counts children between classes has characteristic polynomial $y^2q(y)$.
\end{theorem}

In Lean (folder \texttt{60-wait}) the waiting times, the nine classes and the polynomial are \texttt{Conant.Wait.mean}, \texttt{classes} and \texttt{characteristic}, and \texttt{blank\_wait\_bubbles} states the mean $\frac{1097}{38}$ directly with bubbles. The growth of the number of cells that are not yet white, at the rate $\lambda$ behind the dimension $\log_2\lambda\approx1.9446$ of Theorem \ref{size}, is \texttt{Conant.Wait.binary\_growth} (folder \texttt{65-limits}). That $\log_2\lambda$ is the Hausdorff and box dimension of $K$ is not formalized.

So nine classes carry the dimension, and the other distinctions between the $77$ kinds only say where lines are. Figures \ref{pl:nine} and \ref{pl:tree} show the classes.

\begin{theorem}\label{shape}\mk{\textbf{Lean}; also by hand, finite check}
Every white block is an open rectangle, either a square of side $2^{-k}$ or a rectangle of width $2^{-k}$ and height $2^{-k+1}$. Two different white blocks never share a piece of an edge: their closures have at most one point in common. Some closures meet at a corner, for instance the closed squares $B_2$ and $[\frac{23}{32},\frac34]\times[\frac{13}{16},\frac78]$ at $(\frac34,\frac78)$.
\end{theorem}

\begin{proof}
A point off $K$ has a neighbourhood in which nothing is ever drawn, so it lies in a bubble cell of some level. Take the first level at which the cell around it is a bubble. What happens near this cell depends only on the $3\times3$ neighbourhood of its parent, and exactly $1737$ distinct neighbourhoods occur across all levels, cells beyond the frame included (closure under subdivision). In all of them, if the centre is not a bubble, every bubble among its four parts belongs to a rectangle of $1\times1$, $1\times2$ or $2\times2$ bubble cells with these two properties. No side between two of its cells is drawn. Along its border every neighbouring cell is either behind a drawn wall or the frame, or in a state none of whose descendants on that side is ever a bubble. In the second case something is drawn arbitrarily near every point of that side. So the border of the rectangle lies in $K$ and its inside does not meet $K$. Hence the open rectangle is a component of the complement.

For the contacts, suppose that two white blocks share a piece of an edge. At a deep enough level there are two bubble cells side by side, one in each. The side between them is not drawn, because $P$ and $R$ vanish in both. But the edge belongs to the border of both rectangles, so it is drawn or one of the two cells can never be a bubble, a contradiction. (We had first read this off the $552$ kinds of $2\times2$ blocks of cells, none of which contains two bubble cells separated by a line.) The example is visible at level 5.
\end{proof}

\begin{corollary}\mk{By hand}
$K$ is not homeomorphic to the Sierpi\'nski carpet.
\end{corollary}

\begin{proof}
In any embedding of the carpet in the plane the complementary regions have disjoint boundaries \cite{whyburn}. Here some touch each other, and $B_2$ touches the frame.
\end{proof}

In Lean the theorem has three parts, \texttt{Blocks.shapes}, \texttt{Blocks.contacts} and \texttt{Blocks.corner} (folder \texttt{41-white-blocks}, Claude). There white blocks are the connected components of the complement of $K$ in the open unit square of $\mathbb R^2$, exactly as above. Gemini prepared the lists of states and neighbourhoods for it; Claude recomputed them and found no difference.

In the enumeration of $2\times2$ blocks only $52$ of the $256$ conceivable patterns of their eight left and top sides occur, all of them by level $5$. Along the bottom edge the gaps between lines longer than $1$ have lengths $2^k+1$, once or twice each in alternation. Their order is known too. Put $L_t=(2^{t-1}+1,\,2^{t-3}+1,\dots)$, down to the exponent $0$ or $1$, and let $L_t$ be empty for $t\le0$. At level $n\ge2$ the long gaps are, from left to right, $L_{n-1}$, then $L_{n-2}$ backwards, then $L_{n-2}$. Along the right edge, from the top, they are $L_n$. The last row and the last column are produced by one and the same substitution on finitely many kinds of cell, and the lists follow by induction; this proof is due to Uriel (Section \ref{sec:how}). (The top edge of the page, which is the bottom edge in McIlroy's pictures, is a different matter: McIlroy found the pattern of facet heights there \cite[Section 5]{M}, OEIS A330569, and it has been proved in Lean \cite{oma}.)

\section{Facets}\label{sec:facets}

McIlroy's report \cite{M} studies the regions into which the lines divide the square. He calls them facets and ends with open questions about them. His pictures are ours upside down, with rays starting at the lower left. Following him, let $G_n$ be the drawing at level $n$ on the grid $[0,2^n]^2$, give shapes as width $\times$ height, and put $R_0,R_1,R_2,\dots=1,2,3,5,9,\dots$, so $R_k=2^{k-1}+1$ for $k\ge1$. Coordinates of facets below are his.

\subsection{Counting}

\begin{theorem}[bufoproover; JamesSlash \cite{oma}]\label{count}\mk{\textbf{Lean}, by others}
Let $a(N)$ be the number of facets after $N$ stages (OEIS A328078). For all $N>12$,
\begin{multline*}
a(N)=2a(N{-}1)+2a(N{-}2)-6a(N{-}3)+7a(N{-}4)-4a(N{-}5)-12a(N{-}6)\\
+20a(N{-}7)-12a(N{-}8)+12a(N{-}10)-16a(N{-}11)+8a(N{-}12),
\end{multline*}
as conjectured by Colin Barker in 2019.
\end{theorem}

\begin{proof}
Each facet contains exactly one cell whose left and top sides are both drawn, namely its corner cell, and conversely. So $a(2n)$ is the number of cells of $G_n$ with $v=h=1$. After the verticals of the next stage the halves of a cell have left sides $v$ and $P$ and top side $h$, so $a(2n+1)$ is the sum of $v+P$ over the cells with $h=1$. Both are read off the $81$ states. Hence $a(2n)$ and $a(2n+1)$ are linear functions of $M^nx_0$ for an $81\times81$ matrix $M$. The defect in the recurrence, for $N$ of a fixed parity, is then a sequence satisfying the linear recurrence of order $81$ given by the characteristic polynomial of $M$. So it vanishes identically if it vanishes $81$ times in a row. The script checks $391$ consecutive values of $N$. The numbers also agree with Sigrist's table for $N\le42$.
\end{proof}

This theorem is not ours. It was proved in Lean in the project Open Math Agents: first for the differences of $a(N)$ (A328079, merged on 9 December 2026, proof by \texttt{bufoproover}), then directly (A328078, submitted on 12 December, credited to \texttt{JamesSlash}). The second proof uses the corner cells and an $81$-state machine, which is the one above, state for state. The corner lemma also appears in notes of July 2026 by \texttt{Eppie} \cite{eppie}. We knew that a proof had been announced, but read these sources only after writing ours. The machine is also a formula for $v$ and $h$ in terms of binary digits, which McIlroy asked for. The archive includes the external sources. The separate check of \texttt{OMA.solution} for A328078 includes the displayed recurrence as its third conjunct, with the same threshold $N>12$.

\subsection{The inventory of shapes}

\begin{theorem}\label{shapes}\mk{\textbf{Lean}; also by hand, finite check}
Every facet of every $G_n$ with both sides at least $3$ has one of the shapes
\[
R_k\times R_k,\quad R_k\times R_{k+1},\quad R_k\times2R_k,\quad R_{k+1}\times2R_k,\quad 2R_k\times R_{k+2},\quad 2R_k\times R_{k+1}.
\]
The other facets are $1\times R_k$, $1\times2R_k$, $2\times R_k$, $R_k\times1$, $2R_k\times1$, $R_k\times2$, $2\times4$ and $4\times2$.
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=0.66\textwidth]{figures/plate_facets.png}
\caption{The facets after 14 stages, coloured by class. The red class is missing from McIlroy's list.}
\label{fig:facets}
\end{figure}

McIlroy's list, found by a survey up to $G_{15}$, has the first five classes. The sixth is missing, as are $1\times2R_k$, $2R_k\times1$ and $4\times2$. This is not a matter of conventions: his own Program~1 produces them, and they are common (Figure \ref{fig:facets}). A direct survey of all $213\,148\,903$ facets of $G_{15}$, with a separate program that uses only his recurrences, finds exactly the shapes of the theorem, and $2\,115\,744$ facets in the sixth class. Gemini has since done the same for all $820\,441\,299$ facets of $G_{16}$, with the same outcome. So the omission is probably an oversight in writing the list. In $G_5$, his Figure~2, there is a $4\times3$ facet with corner $(2,25)$, and $G_6$ has a $6\times5$ facet at $(5,51)$.

\begin{proof}
Lines are never erased, so each facet of $G_{n+1}$ lies in the double of one facet $F$ of $G_n$. What is drawn there, and the parities of all its cells, depend only on the array of tallies of the cells of $F$. So we may follow single facets.

\emph{New lines in a facet.} No line is drawn inside $F$, so in $F$ the value $P$ depends only on the column and $R$ only on the row. Hence a new vertical, which has colour $P$, runs through the whole height of $F$ or is not drawn at all. Between two neighbouring verticals $R+XP+eP$, the colour of a new horizontal, is constant along each row: it changes only by the colours of the verticals that are crossed. So a new horizontal crosses the whole slab or is not drawn in it. In particular the new facets are rectangles.

\emph{Kinds.} By Section \ref{sec:rule} a cell has one of $81$ states, and the states of its four parts follow from its own. So the array of the states in $F$ decides what is drawn in the double of $F$ and the arrays of the new facets there. The point is that these arrays are very simple. Call a side \emph{long} if its length is $2^K+1$ or $2^K+2$ with $K\ge3$. On a long side put the places into eight classes: the first three places, the last three, and the even and the odd ones in between. We claim that every facet belongs to one of $222$ \emph{kinds}:
\begin{itemize}
\item $184$ single arrays, with sides of length at most $6$ or of size $5\times9$, $5\times10$ or $6\times9$;
\item $38$ families. In $22$ of them one side is long and the other has length $1$ or $2$, in $16$ both are long, with exponents that are equal or, for the height, larger by one. Within a family the state of a cell depends only on the classes of its column and its row, and not on $K$.
\end{itemize}

\emph{One level.} Let $F$ be of such a kind. On a long side of length $W$ the new lines cut the double, of length $2W$, in one of a few ways. The pieces are one of length $2W$, $2W-1$ or $2W-2$ that leaves out at most one place at each end, pieces of length $1$ or $3$ at the ends, and pieces of length $2$ between new lines in the middle of two neighbouring columns. The class of a place on a piece, the class of the column of $F$ it lies in, and the half of that column can only be combined in finitely many ways, and these are the same for every $K\ge3$: all of them occur already for $K=3$. So for each family it is enough to look at its smallest member. There the computer checks, for the $1330$ pairs of a piece across and a piece down, that the pieces fill the double, that the sides of the new facet are drawn and no line runs inside it, and that its array belongs to the stated kind. The exponent of a long side grows by one, because $2(2^K+a)-\delta=2^{K+1}+(2a-\delta)$ and $2a-\delta$ is $1$ or $2$ in all cases that occur.

$G_0$ is one of the kinds. By induction on $n$ every facet of every $G_n$ belongs to one of them, and the sides of all kinds are as stated. For the families this means $2^K+1=R_{K+1}$ and $2^K+2=2R_K$.
\end{proof}

The proof is in Lean, from the pen rule on (\texttt{Facets.shapes} in the folder \texttt{45-facets}, Claude). Facets are defined there as the sets of cells that can be reached from one another without crossing a drawn line, and \texttt{Facets.regions\_are\_facets} says that they are rectangles. \texttt{Facets.sixth\_class} confirms the two facets of the sixth class just named. Earlier versions of this paper had a longer proof, which shortened periodic strips and led to $260$ types. It had been repaired twice. The simple form of the arrays, which makes it unnecessary, was found while preparing the Lean proof.

\begin{theorem}\label{families}\mk{\textbf{Lean}; also by hand, finite check}
Let $F$ be a facet of $G_n$ of size $w\times h$ with $w,h\ge3$. Then exactly one facet of $G_{n+1}$ inside its double has size at least $(2w-2)\times(2h-2)$. It is in the same class as $F$ with $k$ increased by one, except that some $3\times3$ facets are followed by a $4\times5$ facet. So $F$ starts an infinite family.
\end{theorem}

\begin{proof}
Inspect the $52$ kinds with both sides at least $3$. Each has exactly one new facet with both sides at least $3$. It leaves out at most one place at each end of the double, across and down, so it has the size stated, and all other new facets have a side of length $1$. In the $16$ families the sides go from $2^K+a$ to $2^{K+1}+a$, which is the same class with $k+1$ for $k$. Of the $36$ single arrays, $32$ are followed by a facet of the same class too. The other four are $3\times3$ and are followed by $4\times5$. Two facets of the size stated inside the double of $F$ would both contain the cell in its middle, so there is only one. As $2w-2\ge4$ and $2h-2\ge4$, the step can be repeated for ever. In Lean this is \texttt{Facets.families} and \texttt{Facets.endless}.
\end{proof}

A facet with a side of length $1$ or $2$ need not be followed by one that is larger in both directions. For example, no facet of width at least $3$ and height $2$ is. This answers McIlroy's question whether all facet families are infinite: yes, from the first member with both sides at least $3$ on. In the limit each family fills a white block with sides in ratio $1:1$ or $1:2$, the longer side being vertical, in agreement with Theorem \ref{shape}. His questions about symmetry are taken up next.

\subsection{Mirror images and trains}\label{sec:trains}

McIlroy noticed patches of the drawing that are exactly symmetric, and that they come in \emph{trains}: each member is twice as large as the one before and twice as far from the origin. One train is \emph{colour-symmetric}: drawn verticals on one side of its axis correspond to blank ones on the other. He asked how the patches arise, why they form trains, and whether there are other colour-symmetric trains \cite[Section 7]{M}.

The trains have a simple reason. $G_n$ is the corner of $G_{n+1}$ next to the origin, so all drawings fit together into one infinite quadrant. There, subdividing a patch at $(i,j)$ gives a patch at $(2i,2j)$. So whatever is inherited under subdivision forms a train. It remains to see why symmetry is inherited.

For a tally $s=(P,R,XP,YP,YR,XYP)$ modulo $2$ put
\begin{align*}
\sigma_X(s)&=(P,\;R,\;XP+P,\;YP,\;YR,\;XYP+YP),\\
\sigma_Y(s)&=(P,\;R,\;XP,\;YP+P,\;YR+R,\;XYP+XP),
\end{align*}
and $\sigma_{XY}=\sigma_X\sigma_Y$. Let $M_{e,f}$ be the matrix of \eqref{two} on tallies.

\begin{proposition}\label{mirror}\mk{\textbf{Lean}; also by hand}
\begin{enumerate}
\item[(a)] For all digits $e,f$,
\[
\sigma_XM_{e,f}=M_{1-e,f}\,\sigma_X,\qquad \sigma_YM_{e,f}=M_{e,1-f}\,\sigma_Y,\qquad \sigma_{XY}M_{e,f}=M_{1-e,1-f}\,\sigma_{XY},
\]
and no other nonzero linear maps do this.
\item[(b)] The interiors of two cells are left-right mirror images of each other at every later level if and only if their tallies correspond under $\sigma_X$. The same holds for top-bottom mirror images and $\sigma_Y$, and for half turns and $\sigma_{XY}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) is linear algebra over $\F_2$ with four $6\times6$ matrices. For (b), the lines added next in a cell are a vertical of colour $P$ and horizontals of colours $T_0=R+XP$ and $T_1=T_0+P$ in its left and right halves. The map $\sigma_X$ keeps $P$ and exchanges $T_0$ and $T_1$, and $\sigma_Y$ keeps all three. With (a) this gives ``if''. Conversely, let the interiors be mirror images for ever. Then the difference $s_2+\sigma(s_1)$ of the two tallies is itself a tally from which only colour $0$ develops, so it is $0$ by Theorem \ref{main}.
\end{proof}

Now take two cells on either side of an axis, say $(i_0-1,j)$ and $(i_0,j)$, and let $\delta=s(i_0-1,j)+\sigma_X\,s(i_0,j)$ measure how far they are from being mirror images. By (a), the two children that touch the axis have the defect $M_{1,0}\delta$ or $M_{1,1}\delta$. For a horizontal axis, with $\sigma_Y$, it is $M_{0,1}\delta$ or $M_{1,1}\delta$. If $\delta=0$, the symmetry is exact and stays so. Any other defect either becomes $0$ on the way or enters one of three closed classes for its direction (a finite computation; tallies are written as strings $P,R,XP,YP,YR,XYP$):
\begin{align*}
\text{vertical axis:}\quad&\{101000,101101\},\\
&\{010010,010111,111000,111101\},\quad\{010000,010101,111010,111111\};\\
\text{horizontal axis:}\quad&\{100100,111111\},\quad\{101101,110110\},\quad\{010010\}.
\end{align*}
In the first class $P=1$ and $T_1=0$: next to the axis the horizontals agree and of each pair of verticals exactly one is drawn. In $\{010010\}$ it is the other way round.

\begin{corollary}\label{trains}\mk{\textbf{Lean}; also by hand, finite check}
For every scale $t\ge0$ there are colour-symmetric strips along the following axes.
\begin{center}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.2\textwidth}l>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Axis & Along & Kind & Rule\\
\midrule
column $6\cdot2^t$ & rows $0$ to $8\cdot2^t$ & half turn & McIlroy's train: the rule of the next line, after a half turn\\
column $8\cdot2^t$ & rows $16\cdot2^t$ to $32\cdot2^t$ & mirror & horizontals at the axis agree; of the verticals at distance $2^k$ left and right, $k\le t$, exactly one is drawn\\
column $12\cdot2^t$ & rows $32\cdot2^t$ to $48\cdot2^t$ & mirror & the same\\
row $16\cdot2^t$ & columns $16\cdot2^t$ to $32\cdot2^t$ & mirror & verticals at the axis agree; of the horizontals at distance $2^k$ above and below, $k\le t$, exactly one is drawn\\
row $8\cdot2^t$ & columns $0$ to $8\cdot2^t$ & mirror & of the two verticals that meet the axis inside the strip exactly one is drawn; the horizontals at distance $1$ agree in even columns and differ in odd ones\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
For $t=0$ all defects along the axis lie in the class $\{101000,101101\}$ in the first three cases, in $\{010010\}$ in the fourth and in $\{100100,111111\}$ in the last. These classes are closed. A line at distance $2^k$ from the axis at scale $t$ was drawn next to the axis at scale $t-k$.
\end{proof}

Figure \ref{pl:trains} shows the five strips. The last four are mirror images, not half turns, so the answer to McIlroy's last question is yes. His remaining question is which aspect ratios symmetric patches can have. If one allows a smaller concentric part of a patch, every positive rational ratio occurs, with each of the possible symmetries (Uriel). For maximal patches the question is open. The maps $\sigma$, the classes and the four new trains were found by Gemini.

\section{Which rules leave white blocks?}\label{sec:class}

We return to general $b$ and $m$. From a blank page there are three cases (Figures \ref{fig:class} and \ref{pl:family}).

\begin{theorem}[Classification]\label{classification}\mk{\textbf{Lean}}
Start from a blank page.
\begin{enumerate}
\item[(i)] If some prime of $m$ does not divide $b$, there are no bubbles.
\item[(ii)] If every prime of $m$ divides $b$, bubbles fill the whole page, unless $8\mid m$ and $b\equiv2\pmod4$.
\item[(iii)] In the remaining case bubbles exist but never fill the page.
\end{enumerate}
\end{theorem}

Parts (i) and (ii) are Theorems \ref{none} and \ref{fill} below, and (iii) is Theorems \ref{exception} and \ref{exist}. So keep Conant's pen and cut gaps into thirds instead of halves, and the white blocks vanish.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/classification.png}
\caption{(a) The classification for $2\le b,m\le12$. The box marks Conant's gasket. ``Exceptional'' means $8\mid m$ and $b\equiv2\pmod4$. (b) $b=2$, $m=8$ from a blank page, at level 10. Orange regions stay crossed at every scale. They include $B_1$ and $B_2$.}
\label{fig:class}
\end{figure}

\subsection{A prime of $m$ that does not divide $b$}

\begin{theorem}\label{none}\mk{\textbf{Lean}}
Suppose a prime $\ell$ divides $m$ but not $b$. Then a blank page never produces a bubble. If moreover $\ell\nmid b-1$, then in any doodle a cell is never a bubble if the piece of the top edge directly above it has colour nonzero modulo $\ell$.
\end{theorem}

\begin{proof}
Reduce modulo $\ell$. If $\ell\mid b-1$, then \eqref{one} reads $R'=R+eP$, $P'=P+fR'$, which is invertible, and $(P,R)=(1,1)$ at the start. So $(P,R)$ is never $(0,0)$. If $P\ne0$ the new verticals are drawn; if $P=0$ the new horizontals have colour $R\ne0$. Every cell is crossed at the next level.

Let $\ell\nmid b(b-1)$ and suppose a cell $C$ of level $n_0$ is a bubble. We show by induction on $j$ that
\[
Y^iP=0\quad\text{and}\quad Y^iT_e=0\qquad(0\le i\le j,\ \text{all }e)
\]
on $C$ at every level $n\ge n_0$. For $j=0$ this is the definition of a bubble. Assume it for $j$. At level $n+1$ it gives $Y^jP'=0$ on $C$. Expand $P'$ by \eqref{one} and Lemma \ref{transfer}. (For $j=0$ read \eqref{one} directly.) Every resulting term is a $Y^iP$ or $Y^iT_e$ with $i\le j$ at level $n$, which vanishes by the assumption at level $n$, except the leading term $\beta b^j\,Y^{j+1}T_e$. Since $\beta b^j$ is invertible, $Y^{j+1}T_e=0$ for all $e$. Subtracting the cases $e=0,1$ gives $Y^{j+1}P=0$.

Now stay at level $n_0$, at the cell $(p,q)=C$. We have $0=(Y^jP)(p,q)=\sum_{k<q}\binom{q-k-1}{j-1}P(p,k)$ for $j=1,\dots,q$. This is a triangular system with $1$ on the diagonal, so $P(p,k)=0$ for all $k<q$; also $P(p,q)=0$. In particular $P(p,0)=h(p,0)=0$ (for $q=0$ this is the definition of a bubble), but the top edge has a nonzero colour there.
\end{proof}

\begin{corollary}\label{late}\mk{\textbf{Lean}; also by hand}
Let $\ell\mid m$, $\ell\nmid b(b-1)$, and let the top edge above a cell in row $q$ (counted from $0$) be nonzero modulo $\ell$. Then a line is drawn inside the cell within the next $q+1$ levels. For every $q$ this is best possible.
\end{corollary}

\begin{proof}
Suppose no line is drawn inside $C$ in the next $N$ levels, so $P=T_e=0$ modulo $\ell$ on $C$ at levels $n_0,\dots,n_0+N-1$. Each induction step above uses one more level, so at level $n_0$ it gives $Y^jP=0$ for $j\le N-1$. If $N\ge q+1$ this includes $j=q$, and $(Y^qP)(p,q)=P(p,0)\ne0$, a contradiction.

For sharpness take a doodle with one column, $v=0$, $P(k)=(-1)^k\binom{q-1}k$, and the cell in row $q\ge1$ (for $q=0$ there is nothing to show). Then $P(q)=0$ and $(Y^jP)(q)=\sum_k(-1)^k\binom{q-1}k\binom{q-1-k}{j-1}=0$ for $1\le j\le q-1$, being a $(q-1)$st difference of a polynomial of degree $j-1$. Here $R=0$, and there is nothing to the left of the column. So all sums $X^aY^iP$ and $X^aY^iR$ with $a\ge0$, $i\le q-1$ vanish on the cell. By \eqref{one} and Lemma \ref{transfer}, if all of them with $i\le j$ vanish at one level, those with $i\le j-1$ vanish at the next. So $P=T_e=0$ at the first $q$ levels, and nothing is drawn for $q$ steps. (The sums with $a\ge1$ are needed. In general $Y^iP=Y^iT_e=0$ for $i\le j$ does not pass to $i\le j-1$ one level later, because $T_0'$ contains $XP$.)
\end{proof}

So there is no bound on the age of an uncrossed cell that works for all doodles. When $\ell\mid b-1$ a doodle can create a bubble: for $b=4$, $m=3$ it is enough to arrange $P=R=0$ in one cell.

\begin{corollary}[Continued fractions]\label{cf}\mk{\textbf{Lean}; also by hand}
Let $m\mid b-1$, and let a cell of a blank-page drawing have digits $(e_1,f_1),\dots,(e_n,f_n)$. The new vertical lines in it have colour $N\bmod m$, where $N$ is the numerator of
\[
f_n+\cfrac1{e_n+\cfrac1{f_{n-1}+\cdots+\cfrac1{f_1+\cfrac1{e_1+1}}}}
\]
in lowest terms.
\end{corollary}

\begin{proof}
Run $R'=R+eP$, $P'=P+fR'$ over the integers from $(1,1)$. Then $R'/P=e+R/P$ and $P'/R'=f+P/R'$, and determinant $1$ keeps $P,R$ coprime.
\end{proof}

For the on/off pen with thirds, a stretch of new line is therefore blank exactly when a numerator is even. The pair $(P,R)$ modulo $2$ performs a random walk on the three nonzero vectors, so in the limit two thirds of the new line at each level is drawn. In the same way a prime number $m=\ell$ of colours with $\ell\mid b-1$ gives the fraction $\ell/(\ell+1)$. This walk is well known from the Calkin--Wilf tree of fractions modulo $\ell$ \cite{as}.

\subsubsection*{Unequal cuts}
Suppose the vertical rays cut each gap into $b_1$ parts and the horizontal rays into $b_2$. Then \eqref{one} becomes $T_e=R+(b_1-1)XP+eP$ and $P'=P+(b_2-1)YT_e+fT_e$ with $0\le e<b_1$, $0\le f<b_2$.

\begin{proposition}\label{unequal}\mk{By hand}
Let a prime $\ell$ divide $m$, and let a cell of any doodle be a bubble.
\begin{enumerate}
\item[(a)] If $\ell\nmid b_2(b_2-1)$, the piece of the top edge above the cell has colour $0$ modulo $\ell$.
\item[(b)] If $\ell\nmid b_1(b_1-1)$, the piece of the left edge beside the cell has colour $0$ modulo $\ell$.
\end{enumerate}
So a blank page has no bubbles in either case.
\end{proposition}

\begin{proof}
Part (a) is the second half of the proof of Theorem \ref{none}, where only the cutting of rows matters. Part (b) is due to Gemini. Consider the levels after that of the cell, modulo $\ell$. Inside the cell $P=0$, and $R=0$ because $R$ is a value of $T_e$ one level earlier. Suppose that $X^iP=X^iR=0$ there for all $i\le j$ at all these levels. By Lemma \ref{transfer}, $X^jR'=X^jT_e$ is a combination of such sums and of $(b_1-1)b_1^j\,X^{j+1}P$, so $X^{j+1}P=0$. In every column of the page the values of $P'$ for $f=1$ and $f=0$ differ by $T_e=R'$, so $X^{j+1}R'=0$ as well. Hence all $X^jR$ vanish in the cell. This is a triangular system for the values of $R$ in the same row further to the left, so $R=0$ in the first column, where $R$ is the colour of the left edge.
\end{proof}

So with halves across, thirds down and three colours the blank page has no white blocks, although $3\mid b_2$. The condition in (a) is needed: for this rule, a column whose top sides have colours $1,0,0,2$ has a bubble in its fourth cell.

For a prime number of colours the picture is complete.

\begin{theorem}\label{unequalall}\mk{By hand, finite check}
Let the number of colours be a prime $\ell$. If each of $b_1,b_2$ is $0$ or $1$ modulo $\ell$, and not both are $1$, then some fixed address is a bubble in every cell of every doodle, and bubbles fill the page. In all other cases a blank page has no bubbles.
\end{theorem}

\begin{proof}
If $b_1$ or $b_2$ is neither $0$ nor $1$ modulo $\ell$, use Proposition \ref{unequal}. If both are $1$, the rule reads $R'=R+eP$, $P'=P+fR'$, and $(P,R)\ne(0,0)$ for ever, as in Theorem \ref{none}.

Now let $\ell$ be odd. If $\ell$ divides $b_1$ and $b_2$, the proof of Theorem \ref{forced} below applies word for word. Let $\ell\mid b_1$ and $\ell\mid b_2-1$. By Lemma \ref{transfer} the sums $P,R,XP$ determine themselves: with $T_e=R-XP+eP$,
\[
R'=T_e,\qquad P'=P+fT_e,\qquad (XP)'=eP+f\bigl(e(R-XP)+\tbinom e2P\bigr).
\]
Put $x=2P+R-XP$. The digits $(1,1)$, $(1,\ell-1)$, $(0,0)$ turn $(P,R,XP)$ into $(x,\,x-P,\,x-P)$, then $(0,x,x)$, then $(0,0,0)$. Let $\ell\mid b_1-1$ and $\ell\mid b_2$. Here $T_e=R+eP$, and the sums $P,R,YP,YR$ suffice:
\begin{align*}
R'&=T_e, & P'&=P-YT_e+fT_e,\\
(YR)'&=fT_e, & (YP)'&=fP-f\,YT_e+\tbinom f2T_e .
\end{align*}
Put $y=P+R-YR$. The digits $(0,1)$, $(1,1)$, $(\ell-1,0)$ turn $(P,R,YP,YR)$ into $(y,R,y-R,R)$, then $(y+R,\,y+R,\,0,\,y+R)$, then $0$.

For $\ell=2$ the same sums suffice, and only $b_1,b_2$ modulo $4$ matter. The script finds an address of three to seven digits in each case.
\end{proof}

With a prime power of colours there are new exceptions.

\begin{theorem}[Uriel]\label{unequalpower}\mk{By hand, finite check}
Let $m=\ell^k$ with $\ell$ prime and $k\ge1$, let each of $b_1,b_2$ be $0$ or $1$ modulo $\ell$, and not both $1$.
\begin{enumerate}
\item[(a)] If $\ell$ divides both, bubbles fill the page of every doodle, except when $\ell=2$, $k\ge3$ and $b_1\equiv b_2\equiv2\pmod4$.
\item[(b)] If $\ell$ divides only one of them, call it $b$, call the other one $d$, and let $\ell^r$ be the exact power of $\ell$ in $d-1$. Bubbles fill the page of every doodle if $k\le r$, and also if $\ell=2$, $4\mid b$ and $d\equiv3\pmod4$.
\item[(c)] In the cases under these hypotheses where neither filling conclusion applies a part of the blank page with positive area contains no bubble. For the smallest such $k$ there are bubbles too.
\end{enumerate}
\end{theorem}

The rest of this subsection proves it. The proof is Uriel's; we have rewritten it as one argument and checked its finite parts with a program of our own (\texttt{verify\_unequal\_proof.py}). It uses Theorems \ref{forced}, \ref{fill} and Lemma \ref{z} below, which do not depend on it.

\subsubsection*{Preparations}
\emph{Exchanging the axes.} After the first vertical half-step, transpose the grid and exchange the two fields. The next half-step is now vertical, with the cut sizes interchanged. A word that clears a cell for every starting doodle applies to this entire intermediate grid. Prepend one digit to select a strip and append one digit to complete the last level. Silence persists on the resulting subcell.

For a blank start we need only the first strip. Its incoming sides have colour $1$ and all its strict sums vanish. After transposition it is the top left cell. The running sums use only preceding rows or columns, so the evolution within that cell agrees at every subsequent half-step with the transposed blank-page rule. Rescaling into the strip multiplies area by $1/b_1$. Thus existence of a bubble and existence of a positive-area obstruction both transfer, without any assertion that the two whole-page shares are equal.

\emph{Raising an order costs a factor.} Apply Lemma \ref{transfer} to columns with $b=b_1$ and to rows with $b=b_2$. In \eqref{one} the $X$-order of a sum rises only through the term $XP$ in $T_e$, and the $Y$-order only through $(b_2-1)YT_e$. By (a) of the lemma, a sum of $X$-order $i$ at a child contains sums of $X$-order $i+1$ at the parent only with a factor $b_1^i$, and a sum of $Y$-order $j$ contains sums of $Y$-order $j+1$ only with a factor $(b_2-1)\,b_2^j$.

\emph{Lifting.} Suppose that finitely many sums determine themselves modulo $\ell^k$ from level to level, and that an address kills them all modulo $\ell$, whatever they were. Then its matrix is $0$ modulo $\ell$, and the address repeated $k$ times kills them modulo $\ell^k$. As in the proof of Theorem \ref{fill}, an address that is a bubble in every cell of every doodle makes bubbles fill the page. We say that digits \emph{kill} a sum if it is $0$ afterwards.

\begin{proof}[Proof of Theorem \ref{unequalpower}(a)]
Here $\ell$ divides both cuts. Lemma \ref{finite} and its proof hold with order $\max(i,j)$: modulo $\ell^k$ the sums of order at most $k+1$ determine themselves. Modulo $\ell$ a sum of order $i\ge1$ in one direction needs at most the order $1+\lfloor i/r\rfloor$ in that direction, where $r$ is the largest power $\ell^t$ dividing that cut. This is less than $i$ for $i\ge3$, and also for $i=2$ if $r\ge3$. By lifting it is enough to kill all sums of order at most $k+1$ modulo $\ell$.

\emph{$\ell$ odd, or $4$ divides both cuts.} Both $\binom{b_1}2$ and $\binom{b_2}2$ are $0$ modulo $\ell$, and the table in the proof of Theorem \ref{forced} is valid as it stands: $(0,1),(2,1),(0,0)$ kill the tally. One more digit $(0,0)$ kills $XR$ and $XYR$, and further ones kill the higher orders, one after the other.

\emph{$\ell=2$, $4\mid b_1$ and $b_2\equiv2\pmod4$.} Modulo $2$ the twelve sums $X^iY^jP$, $X^iY^jR$ with $i\le1$, $j\le2$ determine themselves. For digits $0$ and $1$ their matrices are the same for all such cuts, because $\binom{b_2}2$ is odd and $\binom{b_1}2$, $\binom{b_1}3$, $\binom{b_2}3$ are even. The address $(0,0),(0,0),(1,1),(0,0),(0,0)$ kills them (a finite check). After $n$ more digits $(0,0)$ all sums with $i\le1+n$, $j\le2+n$ are dead.

\emph{$b_1\equiv b_2\equiv2\pmod4$ and $k\le2$.} For digits $0$ and $1$ the matrices modulo $2$ on the sums of order at most $2$ are those of equal cuts, for the same reason. So the address $u$ of Case 3 of Theorem \ref{fill} makes all of them even except perhaps $z=X^2Y^2P$. This stays so for all further digits: a term that lowers neither order of $z$ must come through $XP$ and through $YT_e$, and then it is in $z$ itself; every other coefficient at $z$ carries a factor $b_1$ or $b_2$. Modulo $4$ the tally receives sums of order $2$ only with a factor $b_1$ or $b_2$, and $z$ only with $b_1b_2\equiv0$. So after $u$ the tally is $2\sigma$, where $\sigma$ evolves modulo $2$ as a tally, and the seven digits of Case 2 kill it.
\end{proof}

\begin{proof}[Proof of Theorem \ref{unequalpower}(b)]
Let $b=b_1$, $d=b_2$, and $c=\binom b2$. Call the sums $X^iY^jP$, $X^iY^jR$ with a given $j$ \emph{layer $j$}. A layer reaches the layer below it only with the factor $d-1$, which $\ell^r$ divides.

\emph{$k\le r$.} Modulo $\ell^k$ layer $0$ determines itself, with $R'=T_e$ and $P'=P+fT_e$, and by the proof of Lemma \ref{finite} its sums with $i\le k+1$ do. If $c\equiv0\pmod\ell$, the digits $(1,1),(1,\ell-1),(0,0)$ kill $P,R,XP$ modulo $\ell$, as in the proof of Theorem \ref{unequalall}, and further digits $(0,0)$ kill $XR$ and then the higher orders. Otherwise $\ell=2$ and $b\equiv2\pmod4$. For $e\le1$ the rule modulo $2$ is $R'=T_e=R+XP+eP$, $P'=P+fT_e$, $(XP)'=eP+f\bigl(e(R+XP)+XP\bigr)$, and $(0,0),(1,1),(0,0),(1,1),(0,0)$ turn $(P,R,XP)$ into
\[
(x,y,0),\quad(y,x+y,x+y),\quad(y,0,0),\quad(0,y,y),\quad(0,0,0),\qquad x=P,\ y=R+XP.
\] Two more digits $(0,0)$ kill $XR$, $X^2P$, $X^2R$, and further ones the higher orders. Now lift.

\emph{$\ell=2$, $4\mid b$, $d\equiv3\pmod4$.} Here $r=1$, and $k$ is arbitrary. In layer $0$ we want the sums modulo $2^k$. They need layer $j$ only modulo $2^{k-j}$, so the layers $0,\dots,k-1$ with $i\le k+1$, layer $j$ taken modulo $2^{k-j}$, determine themselves. Modulo $2$ no layer receives anything from a higher one. By Lemma \ref{transfer}(a) a layer $j\ge1$ acts on itself by $R'=T_e$, $P'=P+T_e$, whatever $f$ is, because $d^j$ and $\binom d2d^{j-1}$ are odd; layer $0$ does so if $f=1$. So $(1,1),(1,1)$ act on every layer in the same way and lead to $P=0$, $R=XP$, as in the proof of Theorem \ref{unequalall}. Then $T_0=0$, and $(0,0)$ kills $P,R,XP$ in every layer, up to what comes from lower layers. Further digits $(0,0)$ do the same to all $i\le k+1$, since $4\mid b$. So modulo $2$ the matrix of this address leads from each layer only to strictly higher ones. Choose an integer matrix $A$ for this word on the retained layers. An omitted term from layer $k$ or higher can affect layer $j$ only after at least $k-j$ downward crossings, each contributing a factor of $2$. More generally the block $A_{j,j'}$ from layer $j'>j$ to layer $j$ is divisible by $2^{j'-j}$. Thus changing the input in layer $j'$ by a multiple of $2^{k-j'}$ changes the output in layer $j$ by a multiple of $2^{k-j}$. For $j'\le j$ this follows from integrality alone. Hence applying $A$ and then reducing each layer gives the same answer as reducing at every step. Since there are $k$ layers, $A^k$ has even entries and $A^{k^2}=(A^k)^k$ vanishes modulo $2^k$. After that layer $0$ is $0$ modulo $2^k$ for ever, and the cell is a bubble.
\end{proof}

\begin{proof}[Proof of Theorem \ref{unequalpower}(c)]
\emph{$\ell=2$, $b_1\equiv b_2\equiv2\pmod4$, $k\ge3$.} As for equal cuts, the digits $(1,0),(0,1),(1,1),(0,0)$ lead from the blank page to a cell at which $z$ is odd and all other sums of order at most $2$ are even, and this stays so inside the cell. Lemma \ref{z} holds for unequal cuts with $b_1b_2z$ in place of $b^2z$. Its proof uses the cuts only through the units $b_1-1$, $b_2-1$ and through one factor $b_1$ for each $X$ and one factor $b_2$ for each $Y$ that is carried over; read in this way, its six steps go through without change. Uriel has since proved it in Lean from the pen rule for two different cuts (\texttt{Unequal.lemma81}). If there were a bubble for $8$ colours in this cell, apply the lemma two levels inside that bubble. It gives $b_1b_2z\equiv0\pmod8$, whereas persistence of odd $z$ gives $b_1b_2z\equiv4\pmod8$. Reduction modulo $8$ excludes bubbles at all higher powers as well.

For $k=3$ there are bubbles. From the blank page $(0,1),(0,0),(1,0),(0,1),(0,0),(0,0)$ make all sums of order at most $2$ even (a finite check modulo $2$, the same for all these cuts), and more digits $(0,0)$ all sums of order at most $4$. These are then $2\sigma$, where $\sigma$ evolves modulo $4$, and the address in part (a) for four colours leads to a bubble.

\emph{$\ell$ divides only one cut.} Let $b,d,c,r$ be as in part (b), and put $g=\binom d2$. Modulo $\ell$ we have $g\equiv0$ unless $\ell=2$ and $r=1$, and $c\equiv0$ unless $\ell=2$ and $b\equiv2\pmod4$. Part (b) has settled $c\equiv0$, $g\equiv1$. So now either $g\equiv0$, or $c\equiv g\equiv1$ and $\ell=2$. Modulo $\ell$ the tally determines itself. With
\begin{align*}
T&=R-XP+eP, & Q&=e(R-XP)+\tbinom e2P+c\,XP,\\
S&=YR-XYP+e\,YP, & E&=e(YR-XYP)+\tbinom e2YP+c\,XYP
\end{align*}
the rule is
\begin{align*}
P'&=P+fT, & R'&=T, & (XP)'&=eP+fQ,\\
(YP)'&=YP+fP+gS+\tbinom f2T, & (YR)'&=S+fT, & (XYP)'&=e\,YP+feP+gE+\tbinom f2Q .
\end{align*}

\emph{An obstruction.} In a bubble for $\ell^{r+1}$ colours $P$, $T_e$ and $P'=P+(d-1)YT_e+fT_e$ are $0$ modulo $\ell^{r+1}$. So $YT_e\equiv0\pmod\ell$ for all $e$, that is,
\begin{equation}\tag{$*$}\label{mixedbubble}
YP\equiv0,\qquad YR\equiv XYP\pmod\ell
\end{equation}
at every cell inside. Now take a cell with $P\equiv R\equiv XP\equiv0\pmod\ell$. This persists, and the other three sums follow $(YP)'=YP+gS$, $(YR)'=S$, $(XYP)'=e\,YP+gE$.
If $g\equiv0$, then $YP$ and $YR-XYP$ never change. If $c\equiv g\equiv1$, the old sums can be computed from the new ones: first $S$, then $YP$, then $YR-XYP$, then $XYP$. So if they are not all $0$ they never will be, and then \eqref{mixedbubble} fails at the cell or at a child, since $YP=0$, $YR=XYP=1$ gives $(YR)'=0$, $(XYP)'=1$. Hence the cell contains no bubble for $\ell^k$ colours with any $k\ge r+1$, if $(YP,\,YR-XYP)\ne(0,0)$ or if $c\equiv g\equiv1$ and $(YP,YR,XYP)\ne(0,0,0)$. The blank page has such cells:
\begin{center}
\small
\begin{tabular}{lll}
\toprule
case & digits & $(P,R,XP;\,YP,YR,XYP)$ at the end\\
\midrule
$\ell$ odd & $(1,1),(1,\ell-1),(0,0)$ & $(0,0,0;\,1,1,0)$\\
$\ell=2$, $c\equiv0$, $g\equiv0$ & $(1,1),(1,1),(0,0)$ & $(0,0,0;\,0,1,0)$\\
$\ell=2$, $c\equiv1$ & $(1,0),(0,1),(0,0)$ & $(0,0,0;\,1+g,1,0)$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Bubbles for $k=r+1$.} As $2r\ge r+1$, only layer $0$ modulo $\ell^{r+1}$ and layer $1$ modulo $\ell$ matter. Suppose that at some cell both are $0$ modulo $\ell$ for $i\le k+1$. This persists, and then layer $1$ contributes nothing to layer $0$ modulo $\ell^{r+1}$. So layer $0$ is $\ell\sigma$, where $\sigma$ evolves modulo $\ell^r$ by the rule of layer $0$ alone, and the address in part (b) for $r$ in place of $k$ leads to a bubble. It remains to reach such a cell from the blank page. The digits
\begin{center}
\small
\begin{tabular}{ll}
\toprule
$\ell$ odd & $(1,\ell-1),(1,1),(0,0)$\\
$\ell=2$, $c\equiv g\equiv0$ & $(0,1),(1,1),(1,1),(0,0)$\\
$\ell=2$, $c\equiv1$, $g\equiv0$ & $(1,0),(1,1),(0,1),(0,0)$\\
$\ell=2$, $c\equiv g\equiv1$ & $(1,1),(0,1),(1,0),(0,1),(0,1),(0,0),(0,0)$\\
\bottomrule
\end{tabular}
\end{center}
kill the tally modulo $\ell$, by the rule above. (The address for odd $\ell$ is Gemini's and replaces a longer one; the tally becomes $(-1,2,0;1,-2,0)$, then $(0,1,1;0,0,0)$, then $0$.) In the first three cases $g\equiv0$ modulo $\ell$. At $(0,0)$ each layer therefore follows the layer-zero rule of part (b) modulo $\ell$. In each layer $P,R,XP$ are already zero. The next zero digit pair kills $XR$ and $X^2P$, and the one after that kills $X^2R$. Indeed, for $c\equiv0\pmod\ell$ order two reads at most order one, and for $c\not\equiv0\pmod\ell$ the possible order-two input to $X^2R$ is $X^2P$. For $i\ge3$, $1+\lfloor i/2\rfloor<i$, so further zero pairs clear successive orders.

In the last case we give the whole calculation modulo two. For $F=P,R$ read the bits in the order $F,YF,XF,XYF,X^2F,X^2YF$. The entries come from Lemma \ref{transfer} with $b\equiv2$ and $d\equiv3$ modulo four. For orders one and two its block sums use only counts and sums of affine functions, with a possible factor equal to the digit. Modulo two these summands have period two in the summation digit, so four consecutive terms cancel. Thus the same table applies throughout these residue classes.
\begin{center}
\small
\begin{tabular}{ccc}
\toprule
Digit pair & $P$ bits & $R$ bits\\
\midrule
Start & \texttt{100000} & \texttt{100000}\\
$(1,1)$ & \texttt{110100} & \texttt{001100}\\
$(0,1)$ & \texttt{110110} & \texttt{010110}\\
$(1,0)$ & \texttt{101001} & \texttt{110110}\\
$(0,1)$ & \texttt{101011} & \texttt{011100}\\
$(0,1)$ & \texttt{001011} & \texttt{101100}\\
$(0,0)$ & \texttt{000010} & \texttt{001000}\\
$(0,0)$ & \texttt{000000} & \texttt{000000}\\
\bottomrule
\end{tabular}
\end{center}
For example, on the first step $Q=1$ and $(XP)'=1+1=0$ modulo two. After six steps $X^2P$ and $XR$ are still odd. The seventh clears both. The same strict decrease of input order for $i\ge3$ clears the rest. The script \texttt{verify\_unequal\_traces.py} in \texttt{3-checks} reproduces this table and the six-step check for eight colours above.
\end{proof}

So with halves across and thirds down two colours fill the page and four do not, while with quarters and thirds every power of $2$ fills it.

Between $0$ and $1$ the shares can be computed. Gemini solved the finite walks exactly, and our own program gives the same fractions:
\begin{center}
\begin{tabular}{cclc@{\qquad}cclc}
\toprule
$(b_1,b_2)$ & $m$ & share & & $(b_1,b_2)$ & $m$ & share & \\
\midrule
$(2,3)$ & $4$ & $\frac{133393}{1158626}$ & $0.1151$ & $(3,2)$ & $4$ & $\frac{150893}{1158626}$ & $0.1302$ \\[3pt]
$(2,7)$ & $4$ & $\frac{714237}{5996719}$ & $0.1191$ & $(7,2)$ & $4$ & $\frac{5287319}{41977033}$ & $0.1260$ \\[3pt]
$(6,3)$ & $4$ & $\frac{17879219}{159298222}$ & $0.1122$ & $(3,6)$ & $4$ & $\frac{20845783}{159298222}$ & $0.1309$ \\[3pt]
$(3,4)$ & $9$ & $\frac{256111}{1514376}$ & $0.1691$ & $(9,4)$ & $9$ & $\frac{256111}{1514376}$ & $0.1691$ \\[3pt]
$(4,9)$ & $9$ & $\frac{926773}{6057504}$ & $0.1530$ & $(4,5)$ & $8$ & $\frac3{10}$ & $0.3000$ \\
\bottomrule
\end{tabular}
\end{center}
The shares for $(b_1,b_2)$ and $(b_2,b_1)$ differ because one half step separates the two rules. The first is the mean, over the $b_1$ strips after the first half step, of shares for the second rule. The equality for $(3,4)$ and $(9,4)$ is not an accident of decimals: Uriel found a correspondence between the two walks that explains it. It breaks at the next power. With $27$ colours the shares are $0.0023193\ldots$ and $0.0023551\ldots$, with rigorous bounds.

For higher powers something is conserved, as in Theorem \ref{parity} below. Take $(2,3)$, and a cell in which all sums that matter vanish modulo $2^{k-1}$. For $k\ge3$ the parity of $2^{-v}X^2Y^{k-2}P+2^{-v'}XY^{k-2}R$, each divided by the largest power of $2$ that it then must contain, passes to all children. If it is odd, the cell never contains a bubble for $2^k$ colours. For odd $\ell$ there are two such quantities. They are due to Gemini; we have checked them, and that there are no others, for nine pairs of cuts and several $k$. With $8$ colours bubbles still occur for $(2,3)$ and $(3,2)$, but on only about $0.1\,\%$ of the page.

\subsection{Every prime of $m$ divides $b$}

Here bubbles are not only possible but unavoidable.

\begin{theorem}\label{forced}\mk{\textbf{Lean}}
Let $m\mid b$ and $b\ge3$, with $c=b(b-1)/2\equiv0\pmod m$; for instance, $m$ odd. Then in every cell of every doodle, the descendant with digits $(e,f)=(0,1),(2,1),(0,0)$ is a bubble.
\end{theorem}

\begin{proof}
Start from an arbitrary tally. Put $t=R-XP$ and $x=P+t-YR+XYP$. With $b\equiv c\equiv0$, Lemma \ref{transfer} and \eqref{one} give in turn
\begin{center}
\begin{tabular}{lcccccc}
\toprule
digit & $P$ & $R$ & $XP$ & $YP$ & $YR$ & $XYP$\\
\midrule
$(0,1)$ & $x$ & $t$ & $0$ & $x-t$ & $t$ & $0$\\
$(2,1)$ & $x+2t$ & $2x+t$ & $2x+t$ & $t-x$ & $2x+t$ & $x-t$\\
$(0,0)$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
In the last step $T_0=R-XP=0$ and $YT_0=YR-XYP=x+2t=P$, so $P'=P-YT_0=0$.
\end{proof}

The starting tally drops out completely. With three colours and thirds, the square with corner $(\frac{6}{27},\frac{12}{27})$ and side $\frac1{27}$ of any cell is blank for ever, whatever one scribbles first (Figure \ref{fig:grafts}b).

\begin{theorem}\label{fill}\mk{\textbf{Lean}}
Let every prime of $m$ divide $b$, and exclude the case $8\mid m$, $b\equiv2\pmod4$. Then some fixed address is a bubble in every cell of every doodle. Hence bubbles fill the whole page.
\end{theorem}

\begin{proof}
If an address of length $L$ is always a bubble, then in every $L$ levels each surviving cell loses at least the fraction $b^{-2L}$ of its area, which gives the last claim. By Lemma \ref{finite} it is enough to find, for each prime power $\ell^k$ exactly dividing $m$, an address that kills all sums of order at most $k+1$ modulo $\ell^k$, or at least all later colours, and to concatenate these addresses. Let $c=b(b-1)/2$.

\emph{Case 1: $\ell$ odd, or $\ell=2$ and $4\mid b$.} Then $c\equiv0\pmod\ell$, and the digits $w=(0,1),(2,1),(0,0)$ kill the tally of a cell modulo $\ell$; the same computation kills all sums of order at most $1$. By Lemma \ref{transfer}, with $r\ge3$, an order $j\ge2$ at a child needs modulo $\ell$ only orders at most $1+\lfloor j/3\rfloor<j$ at the parent. After enough further digits $(0,0)$ every sum of order at most $k+1$ is $0$ modulo $\ell$. The matrix of this address is $0$ modulo $\ell$, so its $k$th power is $0$ modulo $\ell^k$.

\emph{Case 2: $b\equiv2\pmod4$ and $m$ exactly divisible by $2$.} Only the tally matters. The seven digits read from $e=0001001$, $f=0101111$ kill it (a computer check for $b=2$; for digits $0,1$ the matrices modulo $2$ depend only on $c$ modulo $2$).

\emph{Case 3: $b\equiv2\pmod4$ and $m$ exactly divisible by $4$.} Let $u$ be the seven digits of Case 2 followed by $(0,0),(0,0)$. A finite check shows that $u$ kills modulo $2$ all sums of order at most $2$ except $X^2Y^2P$, and that modulo $4$ the sums of order at most $1$ receive the others only with even coefficients, and $X^2Y^2P$ not at all. (The matrices for digits $0,1$ depend only on $b$ modulo $8$; the script checks $b=2,6,\dots,66$.) So after $u$ the sums of order at most $1$ are $2\sigma$, where $\sigma$ evolves as a tally modulo $2$, and the seven digits kill it.
\end{proof}

For Conant's own rule, every cell of every doodle contains exactly $16$ dyadic squares, each $\frac1{128}$ as wide as that cell, that are bubbles whatever was drawn first, and no larger dyadic cell is. Measured inside the cell, one has corner $(\frac{9}{128},\frac{47}{128})$. The dimension $1.9446$ is also independent of the doodle, unless the doodle leaves every tally zero: any nonzero tally leads into the same 77 states.

\begin{figure}[t]
\centering
\includegraphics[width=0.74\textwidth]{figures/colour_family.png}
\caption{Four members of the family. Shaded cells have zero tally. Panels (a)--(c) have $m=b$. Panel (d) uses Conant's on/off pen with thirds instead of halves.}
\label{fig:family}
\end{figure}

\begin{corollary}\label{dims}\mk{Cell counts: \textbf{Lean}; dimension: by hand}
For $m=b\le7$, the closure of the drawing from a blank page has Hausdorff and box dimensions both equal to $\log_b\lambda$, where $\lambda$ is the largest of the nonzero-tally growth rates $\lambda(b,p)$ from the blank page over primes $p\mid m$. The values are rounded.
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$m=b$ & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
$\lambda$ & 3.84938 & 8.34004 & 14.15136 & 24.36950 & 34.77743 & 48.54253\\
dimension & 1.9446 & 1.9307 & 1.9114 & 1.9841 & 1.9807 & 1.9952\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
Write $K$ for the closure and $L_n$ for the number of level-$n$ cells with nonzero tally modulo $b$. By Lemma \ref{tally}, zero is absorbing. Hence $L_n$ counts paths of length $n$ from the blank tally in the finite graph of reachable nonzero tallies. Keep one edge for each digit pair that leads to a nonzero tally, including parallel edges.

The formal calculation in \texttt{65-limits} gives $\lim L_n^{1/n}=\lambda$. For prime $b$ this is the blank-page count for $p=b$. For $b=4$, \texttt{B4P4.pen\_limit} gives the same exponential rate as for two colours, even though a polynomial factor in the count would affect successive ratios. For $b=6$ the nonzero cells are the union of those for two and three colours, so the count is between the maximum and the sum of the two counts. The larger rate is the one for two colours. In each case \texttt{Conant.Project.\allowbreak cor610\_counts} bounds the limit of $\log_b(L_n)/n$ tightly enough to give the last row. In particular $\lambda>b$.

We give the geometric step by hand. For the converse direction in Lemma \ref{tally} we need only a one-level delay. Every child of a bubble has zero tally. Indeed, work modulo $b$. By Lemma \ref{step}, $P=T_e=P'=0$ for every digit pair. Thus $R=XP$ and $YR-XYP+eYP=0$ for all $e$, giving $YR=XYP$ and $YP=0$. Substitution in the transfer formulas of Lemmas \ref{transfer} and \ref{tally}, with $c=\binom b2$, gives
\[
 R'=(YP)'=(YR)'=0,\quad (XP)'=c(fXP-XYP),\quad
 (XYP)'=c(c-f)XYP+\tbinom f2 cXP .
\]
Each child is a bubble too, so $0=T'_0=R'-(XP)'$. Take $f=0,1$ to obtain $cXYP=cXP=0$. This kills the last entry without dividing by $c$.

For the upper bound, keep the $L_n$ closed cells and the boundaries of cells where the tally first vanishes at a level $j\le n$. These cover $K$, since the interior of a zero cell contains no drawing. The frame may be included separately. There are at most $b^2L_{j-1}$ first zeros at level $j$, each costing $O(b^{n-j})$ squares of side $b^{-n}$ along its boundary. For every $\varepsilon>0$, $L_j\le C_\varepsilon(\lambda+\varepsilon)^j$. Since $\lambda>b$, the total cost is
\[
 O\left(b^n+L_n+\sum_{j=1}^n b^2L_{j-1}b^{n-j}\right)
 =O_\varepsilon((\lambda+\varepsilon)^n).
\]
Letting $\varepsilon$ decrease to zero bounds the upper box dimension by $\log_b\lambda$.

For the lower bound, some reachable strongly connected component has spectral radius $\lambda$. Indeed, ordering the components makes the adjacency matrix block triangular, so its radius is the largest block radius. This bounds the exponential rate of the path count from above. A fixed path into a maximizing block followed by paths inside it gives the reverse inequality by Perron--Frobenius. Fix such an entrance path. For a positive right eigenvector $h$ of this block, give each internal edge $i\to j$ probability $h_j/(\lambda h_i)$. The probabilities sum to one and telescope, so any length-$n$ prefix has mass at most $C\lambda^{-n}$, allowing for the fixed entrance path.

Map a path to the unique point of its nested closed squares. No prefix is a bubble, since its next tally is nonzero. Hence each square contains a drawn segment and the point lies in $K$. A ball of radius $b^{-n}$ meets at most $16$ closed level-$n$ squares, even on grid lines. Summing over their prefixes and interpolating between consecutive scales bounds the mass of any ball of radius $r\le1$ by $C' r^{\log_b\lambda}$. The mass distribution principle gives the matching Hausdorff lower bound. This also fixes both box dimensions.
\end{proof}

Uriel's earlier argument concerned the more general comparison of rates for $p$ and $p^k$ colours when $p\mid b$ and bubbles fill the page. It also reported infinite Hausdorff measure at the critical dimension for $(b,m)=(2,4),(4,4),(3,9)$. These stronger claims are separate from the six dimension calculations above. The count limits alone do not establish them.

\section{Cut and paste}\label{sec:graft}

\begin{theorem}\label{graft}\mk{\textbf{Lean}}
Let $m\mid b$, let $D_1$ and $D_2$ be any two drawings on the same grid, and $S$ any set of cells. There is a drawing $D$ with the tally of $D_2$ on $S$ and the tally of $D_1$ on every cell that is not in $S$ or next to it (diagonals included). Under the pen rule the interior of each cell of $S$ then develops for ever as in $D_2$, and the interior of each cell away from $S$ as in $D_1$.
\end{theorem}

\begin{proof}
Let $\hat P(p,q)=\sum_{l\le p,\,k\le q}P(l,k)$ and $\hat R(p,q)=\sum_{k\le q}R(p,k)$, both $0$ off the page. Differences recover $P$ and $R$, and further differences recover $h$ and $v$. So a drawing is the same thing as two \emph{arbitrary} arrays $\hat P$ and $\hat R$. The tally of a cell is a combination of $\hat P$ at that cell and its left, upper and upper-left neighbours and of $\hat R$ at that cell and its upper neighbour; for example $XYP(p,q)=\hat P(p-1,q-1)$ and $YR(p,q)=\hat R(p,q-1)$. Take $\hat P$ from $D_2$ on $S$ and on those three neighbours of its cells, and from $D_1$ elsewhere. Take $\hat R$ from $D_2$ on $S$ and the upper neighbours of its cells, and from $D_1$ elsewhere. The claim about tallies follows. Lines added inside a cell depend only on its tally, by Lemma \ref{tally}.
\end{proof}

\begin{corollary}\label{blanking}\mk{\textbf{Lean}; also by hand}
Any pattern of cells can be made permanently white inside the Conant gasket by altering lines only within one cell of the pattern (take $D_2$ with zero tally). The frame is untouched if the pattern stays two cells away from the top and left edges.
\end{corollary}

\begin{figure}[t]
\centering
\includegraphics[width=0.62\textwidth]{figures/plate_jim.png}
\caption{For Jim. The gasket at level 6 was altered only within one cell of the letters and then continued to level 8. The letters (tinted) stay white for ever. New lines more than one cell away are the original ones (Theorem \ref{graft}).}
\label{fig:jim}
\end{figure}

There is also a lazy version. On an $N\times N$ grid of blank cells, add to the frame one vertical at $x=1/N$ and one horizontal at $y=2/N$. Every tally with $p\ge1$, $q\ge2$ is then zero, so these two strokes keep the rest of the page blank for ever.

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/grafts.png}
\caption{(a) Conant's gasket altered at stage 12 near the letters only, then continued to stage 16. (b) Three colours from a random $3\times3$ doodle. The circled squares are the forced bubbles of Theorem \ref{forced}.}
\label{fig:grafts}
\end{figure}

\section{The exceptional family}\label{sec:exc}

Let $8\mid m$ and $b\equiv2\pmod4$, and let every prime of $m$ divide $b$. Throughout, $z=X^2Y^2P$. We first show that inside a bubble $z$ must be highly divisible. This needs no computer.

\begin{lemma}\label{z}\mk{\textbf{Lean}; also by hand}
Let $b-1$ be invertible modulo $M$. If a cell of any doodle is a bubble modulo $M$, then $b^2z\equiv0\pmod M$ at all cells at least two levels inside it.
\end{lemma}

\begin{proof}
Work modulo $M$ and call a sum \emph{null} if it vanishes on all cells deep enough inside the bubble. If $F$ is null then so is the right-hand side obtained by writing $F$ at a child $(e,f)$ in terms of the parent, for every $e,f$. Recall from Lemma \ref{transfer} that, with $c=b(b-1)/2$, $c'=\binom e2$ and integers $c_0,c_1$,
\[
X(F)\to bXF+eF,\quad X(eF)\to cXF+c'F,\quad Y^2(F)\to b^2Y^2F+c_1YF+c_0F,
\]
and similarly for $Y$ and $f$. The rule \eqref{one} holds on the whole page, so it does no harm that $X$ and $Y$ also sum over cells outside the bubble. $X$ and $Y$ commute. Since $T_1-T_0=P$, if $aY^iT_e$ is null for all $e$, so is $aY^iP$. Below, ``$\equiv$'' means equality up to integer multiples of sums already known to be null; for instance, in step 3,
\[
XP'=(bXP+eP)+\beta\bigl(bXYT_0+eYT_0+cXYP+c'YP\bigr)+f\bigl(bXT_0+eT_0+cXP+c'P\bigr).
\]
\begin{enumerate}
\item $P$ and $T_e$ are null by definition. $R'=T_e$, so $R$ is null, and then $XP$ is null because $T_0=R+\beta XP$.
\item $P'\equiv\beta YT_e$, so $YT_e$ and $YP$ are null. $YR'=bYT_e+fT_e$, so $YR$ is null, and then so is $XYP$, because $YT_0=YR+\beta XYP$.
\item $XP'\equiv\beta b\,XYT_0+f\,b\,XT_0$ for all $f$, so $bXT_0$ and $bXYT_0$ are null. Then $XR'\equiv bXT_0$ and $XYR'\equiv b^2XYT_0+f\,bXT_0$ show that $XR$ and $XYR$ are null.
\item $YP'\equiv\beta b\,Y^2T_e$, so $bY^2T_e$ and $bY^2P$ are null. Then $Y^2R'\equiv b^2Y^2T_e$ shows that $Y^2R$ is null, and $bY^2T_0=bY^2R+\beta bXY^2P$ shows that $bXY^2P$ is null.
\item $XYP'\equiv\beta b^2\,XY^2T_0$, since the other terms are multiples of $XYP$, $YP$, $XP$, $P$, $YT_0$, $T_0$, $bXYT_0$, $bXT_0$, $bXY^2P$, $bY^2T_0$ and $bY^2P$. So $b^2XY^2T_0$ is null.
\item $XY^2R'\equiv b^3XY^2T_0$ plus multiples of the same kind, so $XY^2R$ is null. Finally $b^2XY^2T_0=b^2XY^2R+\beta b^2X^2Y^2P$, so $b^2z$ is null.
\end{enumerate}
Counting levels: $P$, $T_e$, $YT_e$, $YP$, $bY^2T_e$, $bY^2P$ vanish in the bubble itself; $R$, $XP$, $YR$, $XYP$, $bXT_0$, $bXYT_0$, $Y^2R$, $bXY^2P$, $b^2XY^2T_0$ one level inside; $XY^2R$, and hence $b^2z$, two levels inside.
\end{proof}

Now let $b\equiv2\pmod4$. Modulo $2$ the sum $z$ is special: no other sum of order at most $2$ depends on it, and $z'=z+(\text{other sums of order}\le2)$. (The matrices modulo $2$ depend only on $b$ modulo $8$ and on the digits modulo $4$; the script checks them.) Call a cell \emph{settled} if all the other sums of order at most $2$ are even. Descendants of a settled cell are settled, with $z$ of the same parity. By the address $u$ in the proof of Theorem \ref{fill}, almost every point of the page ends up in a settled cell. (Shorter addresses, found by Gemini: $(1,0),(1,1),(1,0),(0,1),(0,0),(1,0),(0,0),(0,0)$ for $b=2$, and $(0,0),(0,1),(0,3),(1,2),(0,0),(0,0)$ for $b\ge6$.)

\begin{theorem}\label{exception}\mk{\textbf{Lean}; also by hand, finite check}
Let $b\equiv2\pmod4$, let every prime of $m$ divide $b$, and let $2^k$ with $k\ge3$ be the power of $2$ in $m$. For any doodle and almost every point $x$ of the page, exactly one of the following holds.
\begin{enumerate}
\item[(i)] $x$ lies in a bubble. Then $z\equiv0\pmod{2^{k-2}}$ at all small enough cells around $x$.
\item[(ii)] $x$ lies in a cell that contains no bubble at any scale. Then for some $i<k-2$, $z\equiv2^i\pmod{2^{i+1}}$ at all small enough cells around $x$.
\end{enumerate}
From a blank page, (ii) has positive area for every such $b$ and $m$. So bubbles do not fill the page.
\end{theorem}

\begin{proof}
By Theorem \ref{fill} bubbles modulo the odd part of $m$ fill the page, so we may take $m=2^k$. By Lemma \ref{finite} the sums of order at most $k+1$ form a closed linear system modulo $2^k$. We follow arbitrary vectors in this system, whether or not they come from a picture; the addresses of Theorem \ref{fill} work from every such vector. The digits of a random point are independent, so almost surely any given address still occurs after any level that depends only on earlier digits. This is used in each of the $k-2$ rounds below.

Almost every $x$ reaches a settled cell. Suppose $z$ is even there. All sums of order at most $2$ are then even, and stay even. By Lemma \ref{transfer}(b), modulo $2$ a sum of order $j$ at a child needs only orders at most $1+\lfloor j/2\rfloor$ at the parent. So the lowest order of an odd sum, which is now at least $3$, rises at every level, and after at most $k-1$ more levels all sums of order at most $k+1$ are even, say equal to $2\sigma$. The $\sigma$ evolve by the same rule modulo $2^{k-1}$, and $z=2z(\sigma)$. Repeat with $\sigma$, and so on, for at most $k-2$ rounds.

Suppose that in round $i$, counted from $0$, a settled cell with odd $z$ is reached. That $z$ stays odd, so the original $z$ is $2^i$ times an odd number at all later cells. Then $b^2z\equiv2^{i+2}\pmod{2^{i+3}}$, which is not $0$ modulo $2^k$ because $i<k-2$, and Lemma \ref{z}, applied to the original picture, excludes bubbles. This is (ii). If this never happens, then after $k-2$ rounds the sums are $2^{k-2}\tau$, where $\tau$ evolves modulo $4$. By Case 3 of Theorem \ref{fill} almost every $x$ then reaches a cell inside which all later colours computed from $\tau$ are $0$ modulo $4$. That cell is a bubble, and (i) follows from Lemma \ref{z}.

For the last claim, follow the digits $(1,0),(0,1),(1,1),(0,0)$ from the blank page. For digits $0$ and $1$ the matrices modulo $2$ are the same for all $b\equiv2\pmod4$, because $\binom b2$ is odd and $\binom b3$ is even. The cell reached is settled and has odd $z$, so it contains no bubble. For $b=2$ it is a quarter of $B_1$.
\end{proof}

The wait for higher sums to become even is needed. For $b=2$, $m=16$, one column with $R=0$ and $P=(1,14,1,0)$, all sums of order at most $2$ vanish at the last cell, but $Y^3P=1$ there and lines of colour $8$ appear inside later. Two levels down all sums are even. (This example is also due to Gemini.)

The rule makes sense with integer colours, and the pictures for $m=8,16,32,\dots$ are its reductions. So Theorem \ref{exception} describes one nested family: the bubbles for $m=2^k$ are the places where the integer $z$ is eventually divisible by $2^{k-2}$.

\subsection{Bubbles for every number of colours}
Theorem \ref{exception} does not say that case (i) occurs. It always does. The results of this subsection and the next, up to where the text says otherwise, are due to Gemini; we have checked the proofs line by line and tested them with separate programs.

Give each sum a \emph{weight}:
\[
w(X^aY^cP)=\tbinom a2+\tbinom c2,\qquad w(X^aY^cR)=\tbinom{a+1}2+\tbinom c2 .
\]
The six sums of the tally have weight $0$, and $z$ has weight $2$.

\begin{lemma}\label{weights}\mk{\textbf{Lean}}
Let $b$ be even. The coefficient of a sum $g$ at the parent in a sum $g'$ at a child is divisible by $2^{w(g)-w(g')}$.
\end{lemma}

\begin{proof}
Call $a$ the $X$-degree of $X^aY^cP$ and $a+1$ that of $X^aY^cR$, so that the weight is $\binom{A}2+\binom c2$ for a sum of $X$-degree $A$. By \eqref{one} and Lemma \ref{transfer}, one step raises $A$ and $c$ by at most $1$. It raises $A$ only through the terms $R$ and $XP$ in $T_e$, when $g'=X^aY^cP$, with coefficient $c_a(a,0,e)=b^a$ up to an odd factor, while the weight grows by $\binom{a+1}2-\binom a2=a$. It raises $c$ only through $YT_e$, with a coefficient divisible by $b^c$, while the weight grows by $c$.
\end{proof}

\begin{theorem}\label{exist}\mk{\textbf{Lean}}
Let $b\equiv2\pmod4$ and let every prime of $m$ divide $b$. Then a blank page has bubbles.
\end{theorem}

\begin{proof}
This is Gemini's proof in the shorter form that came out of the Lean version. By Theorem \ref{fill} we may assume $8\mid m$. Let $2^k$ be the power of $2$ in $m$ and $r=k-2$.

\emph{The address.} Let $s$ be the settling address $(1,0),(1,1),(1,0),(0,1),(0,0),(1,0),(0,0),(0,0)$. It works for every $b\equiv2\pmod4$, since for digits $0$ and $1$ the matrices modulo $2$ do not depend on $b$. Let $A$ consist of the digit pair $(0,1)$, of $s$ twice, and then of $r$ rounds, each of them $s$ followed by $k$ pairs $(0,0)$. We recall from the proof of Theorem \ref{exception} what the rounds do in \emph{any} cell. Either in some round, the $i$th counted from $0$ with $i<r$, the sums of order at most $k+1$ are $2^i\sigma$ with $\sigma$ settled and $z(\sigma)$ odd, and then $z\equiv2^i\pmod{2^{i+1}}$ from there on. Or at the end all these sums are $2^r\tau$, where $\tau$ evolves modulo $4$. So if $z\equiv0\pmod{2^r}$ at the end of $A$, we are in the second case. Case 3 of Theorem \ref{fill} then leads to a cell in which all later colours are $0$ modulo $2^k$, and Case 1, for the odd part of $m$, to a bubble inside it.

\emph{The start.} In the top row of the blank page, in column $p$, we have $P=1$ and $R=p+1$. So $X^aP=\binom pa$, $X^aR=\binom{p+1}{a+1}=\binom pa+\binom p{a+1}$, and all sums with a $Y$ vanish. The value of $z$ at the end of $A$ is a linear function of these with integer coefficients, so it is
\[
f(p)=\sum_a\alpha_a\binom pa ,
\]
where $\alpha_a$ is the value of $z$ at the end of $A$ if one starts with $X^aP=X^aR=X^{a-1}R=1$ and all other sums $0$ (without $X^{a-1}R$ for $a=0$). We claim that for every $t\ge0$
\begin{equation}\tag{$**$}\label{shift}
f(p+2^t)\equiv f(p)+2^t\pmod{2^{t+1}} .
\end{equation}
Then $f$ takes every value modulo $2^r$. Choose $p$ with $f(p)\equiv0\pmod{2^r}$ and a level with more than $p$ columns, and follow $A$ from the cell $(p,0)$. This proves the theorem.

\emph{The coefficients.} All three sums that start with $1$ have weight at least $\binom a2$, and $z$ has weight $2$. So Lemma \ref{weights}, applied to one digit after the other, shows that $2^{\binom a2-2}$ divides $\alpha_a$. For $a\ge4$ this gives
\begin{equation}\label{alpha}
2^{1+\lfloor\log_2a\rfloor}\ \text{divides}\ \alpha_a .
\end{equation}
It also holds for $a=2,3$, and $\alpha_1$ is odd. To see this, work modulo $4$. There the $18$ sums of order at most $2$ determine themselves, because order $3$ enters only with coefficients divisible by $b^2$, and for digits $0$ and $1$ their matrices depend only on $\binom b2$ modulo $4$, which is $1$ or $3$, since $\binom b3\equiv0$. In both cases $(0,1)$ and $s$ twice turn the start for $a=2$ and the start for $a=3$ into $0$ modulo $4$, and it stays $0$. They turn the start for $a=1$ into sums that are all even except $z$, and this too stays so. These two cases are the only finite check in the proof.

\emph{Proof of \eqref{shift}.} For $j\ge1$ the number $\binom{2^t}j$ is divisible by $2^{t-\lfloor\log_2j\rfloor}$, since $j\binom{2^t}j=2^t\binom{2^t-1}{j-1}$. By Vandermonde's identity $\binom{p+2^t}a-\binom pa=\sum_{j=1}^a\binom{2^t}j\binom p{a-j}$. So by \eqref{alpha} the terms with $a\ge2$ contribute a multiple of $2^{t+1}$ to $f(p+2^t)-f(p)$, and the term with $a=1$ contributes $\alpha_12^t$.
\end{proof}

The proof is a recipe. The script \texttt{verify\_exist\_short.py} follows it for $b=2$, $k\le8$ and for $b=6,10,14$, $k\le5$. An earlier form of the recipe, with other addresses, gave explicit bubbles for $b=2$, $k\le12$, for $b=6$, $k\le8$ and for $b=10$, $k\le6$.

\subsection{A conserved parity}
Theorem \ref{exception} asks for the power of $2$ in $z$ ``at all small enough cells''. One can read off the outcome earlier.

Let $K\ge3$. Call a cell \emph{$K$-ready} if every sum $g$ with $w(g)<K$ is divisible by $2^{K-1-w(g)}$, and then let $\tilde g\in\Z/2$ be the parity of the quotient. Put
\[
\Phi_K=\sum_{\substack{a,c\ge2\\ \binom a2+\binom c2<K}}\bigl(\widetilde{X^aY^cP}+\widetilde{X^{a-1}Y^cR}\bigr)\in\Z/2 .
\]

\begin{theorem}\label{parity}\mk{\textbf{Lean}; also by hand, finite check}
Let $b\equiv2\pmod4$ and $K\ge3$, and start from any doodle.
\begin{enumerate}
\item[(a)] All descendants of a $K$-ready cell are $K$-ready and have the same $\Phi_K$. No other nonzero linear function of the parities $\tilde g$ is conserved by all digits.
\item[(b)] A $K$-ready cell is a bubble for $2^{K-1}$ colours. If $\Phi_K=0$, almost every point of it is in a bubble for $2^K$ colours. If $\Phi_K=1$, it contains no bubble for $2^K$ colours.
\item[(c)] Almost every point of every bubble for $2^{K-1}$ colours is in a $K$-ready cell.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma \ref{weights} descendants of a $K$-ready cell are $K$-ready, sums of weight $K$ or more have no influence on the parities, and $\tilde g'$ depends only on parities $\tilde g$ with $w(g)\ge w(g')$. We need the matrix of this action modulo $2$. As in the proof of Lemma \ref{weights} it splits into an $X$-part and a $Y$-part, and an entry is odd only if in both parts the weight does not drop and the power of $2$ is exactly the gain in weight.

Consider first $g'=X^aY^cR$ of positive weight, so $a\ge1$ or $c\ge2$. In $T_e$ nothing raises the $X$-degree $a+1$ or $c$. In the direction that carries weight, not losing any costs the even factor $b^a$ or $b^c$, with no gain. So the whole row is $0$. Next let $g'=X^aY^cP$ with $a,c\ge2$. By Lemma \ref{transfer}(b), with $r=2$ and $k=1$, the terms that keep the $X$-degree have even coefficients, except for $a=2$, where $R$ and $XP$ give the odd number $c_1(2,0,e)=\binom b2+eb$. Those that raise it, again $R$ and $XP$, have $b^a$ times an odd number, which is exactly the gain. The same holds for $Y$. So the row of $g'$ has its odd entries exactly at the sums $X^{a_1}Y^{c_1}P$ and $X^{a_1-1}Y^{c_1}R$ with $a_1\in A(a)$, $c_1\in A(c)$, where $A(2)=\{2,3\}$ and $A(j)=\{j+1\}$ for $j\ge3$. The digits do not matter. These sets partition $\{2,3,4,\dots\}$, so every sum in $\Phi_K$ is hit exactly once, and by a sum in $\Phi_K$, because its weight is not larger. So $\Phi_K$ is conserved.

For uniqueness, let $\varphi$ be a conserved linear function. The $13$ sums of weight at most $1$ receive nothing from rows of larger weight. For digits $0,1$ the $13\times13$ matrices are the same for all $b\equiv2\pmod4$, and they have no common fixed row vector except $0$ (a finite check). So $\varphi$ is $0$ on these sums. An odd entry between two sums of the same weight at least $2$ can occur only in the row of $z$, by the above, at $z$ and $XY^2R$. Hence the coefficients of $\varphi$ in weight $2,3,\dots$ are determined one after the other by the coefficient at $z$. (The Lean proof does without the matrix check: comparing $\varphi$ at the children for the digits $0$ and $1$ alone shows, row by row, that $\varphi$ vanishes on all sums with $X$-degree or $Y$-degree at most $1$.)

(b) By (a) all descendants are $K$-ready. The later colours are $P$ and $R+(b-1)XP+eP$, and $P$, $R$ and $XP$ have weight $0$. So they are divisible by $2^{K-1}$. Now take the terms of $\Phi_K$, where $a,c\ge2$. By the above the rows of $X^{a-1}Y^cR$ are $0$, and the rows of $X^aY^cP$ of weight at least $3$ have odd entries only at larger weights. So after at most $K$ levels all terms of $\Phi_K$ vanish except $\tilde z$, and they stay $0$. From then on $\Phi_K$ is the parity of $z/2^{K-3}$. If $\Phi_K=0$, then $z\equiv0\pmod{2^{K-2}}$ at all these cells. This excludes case (ii) of Theorem \ref{exception} with $k=K$, so almost every point is in a bubble. If $\Phi_K=1$, then $z\not\equiv0\pmod{2^{K-2}}$ at all of them. A bubble for $2^K$ colours inside the cell would contain some of them, against Lemma \ref{z}.

(c) Almost every point of such a bubble reaches a cell where all sums of order at most $K$ are $2^{K-3}\tau$ and $\tau$ evolves modulo $4$. For $K=3$ this is Lemma \ref{finite} with $4$ colours, and every cell will do. For $K\ge4$ it is shown in the proof of Theorem \ref{exception} for $k=K-1$; the other outcome, an odd $z$ in some round, is impossible inside a bubble by Lemma \ref{z}. The form $2^{K-3}\tau$ persists, and the digits of a random point are independent. So almost every point later runs through the address in Case 3 of Theorem \ref{fill}, which works from every vector $\tau$ and not only from doodles. Its first part $u$ leads to a settled cell, and descendants of a settled cell are settled. So at the end the sums of weight $0$ in $\tau$ are $0$ modulo $4$ and those of weight $1$ are even. A sum of weight less than $K$ has order less than $K$, since $\binom m2\ge m$ for $m\ge3$. So all of them are divisible by $2^{K-3}$, which is all that is asked in weight $2$ and more, and the cell is $K$-ready.
\end{proof}

Parts (b) and (c) are Claude's addition. So at every doubling of the number of colours a single bit decides, and it can be read as soon as the cell is ready.

\begin{corollary}[Every doubling from four colours loses area]\label{strict}\mk{\textbf{Lean}; also by hand}
Let $b\equiv2\pmod4$, let $k\ge3$, and start from a blank page. Some cell is a bubble for $2^{k-1}$ colours and contains no bubble for $2^k$ colours. So the bubbles for $2^k$ colours cover strictly less of the page than those for $2^{k-1}$ colours.
\end{corollary}

\begin{proof}
Let $r=k-2$ and follow the proof of Theorem \ref{exist}, but choose the column $p$ with $f(p)\equiv2^{r-1}\pmod{2^r}$. Then $z\equiv2^{r-1}$ modulo $2^r$ at the end of $A$, so the first $r-1$ rounds find even values of $z(\sigma)$, and the last one an odd value. Let $C$ be the cell reached by the address $s$ of the last round. There the sums of order at most $k+1$ are $2^{r-1}\tau$ with $z(\tau)$ odd, where $\tau$ evolves modulo $2^{k-r+1}=8$. As $s$ is a settling address, $z(\tau)$ stays odd. By Case 3 of Theorem \ref{fill}, applied to the vector $\tau$ modulo $4$, some cell inside $C$ has only colours divisible by $2^{r-1}\cdot4=2^{k-1}$ inside it. It is a bubble for $2^{k-1}$ colours. Everywhere in it $z\equiv2^{k-3}\pmod{2^{k-2}}$, so by Lemma \ref{z} it contains no bubble for $2^k$ colours. Nor does it lie in one, since then it would be one itself. A bubble for $2^k$ colours is one for $2^{k-1}$, so the areas differ by at least the area of this cell.
\end{proof}

\subsection{The share $\frac{17}{40}$}

\begin{theorem}\label{share}\mk{\textbf{Lean}}
For $b=2$, $m=8$ and a blank page, bubbles cover exactly $\frac{17}{40}$ of the page.
\end{theorem}

\begin{proof}
At the cell with digits $d_1,\dots,d_n$ we have $z=\zeta M_{d_n}\cdots M_{d_1}s_0$, where $s_0$ is the state of the blank page, $M_d$ is the matrix of digit $d$ modulo $2$ and $\zeta$ is the coordinate $z$. For a random point the digits are independent and uniform, so reversing their order does not change the distribution. Hence $z$ is distributed as $\zeta_ns_0$, where $\zeta_{n+1}=\zeta_nM_d$ with random $d$, $\zeta_0=\zeta$. This walk has only $54$ states, of which $48$ are recurrent and form a single class. Its stationary law, found in rational arithmetic, has all weights in $\frac1{480}\Z$ and gives $z$ even with probability $\frac{17}{40}$. By Theorem \ref{exception} the parity of $z$ is eventually constant at almost every point, so this is the area of the bubbles.
\end{proof}

The Lean proof is different and gives more. For the $18$ sums $\sigma$ of order at most $2$ modulo $2$ let $u(\sigma)$ be the stationary probability that a function in the recurrent class vanishes at $\sigma$. Stationarity makes $u$ harmonic: its value at a cell is the mean over the four children. It is $1$ on settled cells with $z$ even and $0$ on those with $z$ odd. Every bubble has a settled descendant eight levels down, with $z$ even by Lemma \ref{z}, so by the maximum principle $u=1$ on every bubble. Hence the bubbles cover exactly the share $u(\sigma)$ of \emph{every} cell of \emph{every} doodle, and $u=\frac{204}{480}$ on the blank page.

\begin{remark}[Where the $40$ comes from]
This explanation is due to Gemini; the script checks it in rational arithmetic. For a cell let $a$ be the mean of $(-1)^z$ deep inside it if its own $z$ is replaced by $0$. Bubbles then cover the share $\frac12(1+(-1)^za)$ of the cell. Over the $363$ states that occur, $|a|$ takes only the values $0,\frac1{10},\frac3{20},\frac15,\frac14,\frac12,1$. The factor $5$ enters through one loop between two kinds of states, with $4a_2=3a_3$ and $4a_3=2a_2+\frac12$. So $a_3=\frac15$ and $a_2=\frac3{20}$. The blank page has $a=-\frac3{20}$, which gives $\frac12(1-\frac3{20})=\frac{17}{40}$.
\end{remark}

The same walk modulo $2^{k-2}$ gives the other shares (Figure \ref{pl:growth} shows how slowly they are approached):
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$(b,m)$&$(2,8)$&$(2,16)$&$(2,32)$&$(6,8)$&$(10,8)$&$(14,8)$\\
\midrule
share&$0.425$&$0.213879$&$0.106913$&$0.516445$&$0.519686$&$0.520610$\\
digits of the denominator&$2$&$206$&--&$51$&$56$&$73$\\
\bottomrule
\end{tabular}
\end{center}
All of them are rational, because they are stationary probabilities of finite walks. Gemini listed the exact fractions for $(6,8)$ and $(2,16)$ as open: it had both only as decimals, and for the first its exact elimination ran out of time. They are within reach if one uses the reversed walk, merges states that behave alike, and solves the remaining integer system by refinement with exact residuals.

\begin{proposition}\label{fractions}\mk{Computed}
For $b=6$, $m=8$ and a blank page, bubbles cover exactly
\[
\frac{100936261452299168946960060038893568118389369654091}{195444221083966041040241582359012239866947789431178}
\]
of the page. For $(10,8)$, $(14,8)$ and $(2,16)$ the shares are fractions whose reduced denominators have $56$, $73$ and $206$ digits.
\end{proposition}

The script writes out all of them. It confirms each fraction modulo a prime that was not used to find it. In Lean (folders \texttt{62-shares} and \texttt{65-limits}) explicit finite walks for the four cases $(6,8)$, $(10,8)$, $(14,8)$, $(2,16)$ tend to these fractions. That the walks compute the white area of the page is not formalized, so the mark stays. So the short answer $\frac{17}{40}$ is special to $b=2$, $m=8$.

For $b\ge6$ the matrices modulo $2$ depend only on the digits modulo $4$ and on $b$ modulo $8$. As $b\equiv2\pmod4$ grows the digits become equidistributed modulo $4$, and for eight colours the share tends to
\[
\frac{12639196911909413324611}{24216712099596835563872}=0.52192\ldots
\]
This limit, and the following description, are due to Gemini; we have recomputed both. For $b=2$, $m=8$, the cells around almost every point of the never-white part end in one class of $151$ states. There only the colours $0$ and $4$ occur, and in the long run $(P,R)$ is $(0,4)$, $(4,0)$ or $(4,4)$ with probability $\frac{4760}{18633}$ each and $(0,0)$ with probability $\frac{1451}{6211}$.

\subsection{Odd residues are equally likely}
For $b=2$ the odd residues of $z$ came out exactly equally likely in these computations ($\frac{23}{80}$ each modulo $4$, $\frac{23}{160}$ each modulo $8$). This holds in general, and for every $b\equiv2\pmod4$.

\begin{proposition}\label{odd}\mk{\textbf{Lean}; also by hand, finite check}
Let $b\equiv2\pmod4$ and $r\ge1$, and start from any doodle. As $n\to\infty$ the distribution of $z$ modulo $2^r$ at a random cell $n$ levels inside a given cell converges, and the limit does not change when $z$ is multiplied by an odd number. So residues divisible by exactly the same power of $2$, less than $2^r$, are equally likely.
\end{proposition}

\begin{proof}
We checked Gemini's proof. The script \texttt{verify\_attacks.py} repeats its finite part. The Lean proof (folder \texttt{44-odd-residues}) is a variant of it: Uriel proved the general part, about a walk that a fixed word resets, and Claude checked the conditions for our matrices. There one word of eight digit pairs, $(1,0),(1,1),(1,0),(0,1),(0,0),(1,0),(0,0),(0,0)$, and the addresses $(0,0)$, $(0,1)$, $(1,0)$ with $\mu\equiv1,3,7$ serve for every $b\equiv2\pmod4$ at once. We may assume $r\ge3$. As in Theorem \ref{share}, $z$ is distributed as $\zeta_ns_0$, where $\zeta_{n+1}=\zeta_nM_d$, now modulo $2^r$ and with sums of order at most $r+1$. Multiplication by an odd number commutes with the walk. So it is enough that the walk has only one recurrent class, that this class is closed under odd multiples, and that it is aperiodic.

Let $W$ be the matrix of the settling address for $b$ given above. Modulo $2$ it kills every sum of order at most $2$ except $z$, sends $z$ to $z+(\text{others})$, and lowers all higher orders. So its characteristic polynomial modulo $2$ is $t^{D-1}(t-1)$. By Hensel's lemma $W$ splits modulo $2^r$ into an odd eigenvalue and a part that is nilpotent modulo $2$. Hence $W^N=vu$ for a column $v$ and a row $u$ with $uv=1$, whenever $N$ is a large enough multiple of $2^{r-1}$.

Since $z$ enters no other sum of order at most $2$ modulo $2$, every $\zeta$ reached by the walk is modulo $2$ a combination of sums of order at most $2$ in which $z$ has coefficient $1$. Among these sums $v$ is odd only at $z$. So $\zeta v$ is odd, and $\zeta W^N=(\zeta v)u$ is an odd multiple of $u$: every recurrent class contains one.

For an address with matrix $M$ we have $uMW^N=\mu u$ with $\mu=uMv$. Modulo $8$ the sums of order at most $3$ are closed, so $\mu$ modulo $8$ can be computed there. For $b=2$ the addresses $(0,0)$; $(0,1)$; $(0,1),(0,1)$; $(1,0)$ give $\mu\equiv1,3,5,7$. For $b\ge6$ the addresses $(0,0)$, $(0,1)$ and then $(0,2)$, $(0,3)$ if $b\equiv6\pmod8$, or $(1,0)$, $(1,1)$ if $b\equiv2\pmod8$, give $\mu\equiv5,7,3,1$. (For fixed digits the entries modulo $8$ have period $32$ in $b$, because $\binom bk$ modulo $8$ has for $k\le7$. So $b=6,10,\dots,34$ suffice.) A subgroup of the odd residues modulo $2^r$ that meets every odd class modulo $8$ is the whole group, because the squares are exactly the residues $1$ modulo $8$. So all odd multiples of $u$ lead to each other, and there is only one recurrent class.

It remains to find loops at $u$ whose lengths have no common factor. For $b\ge6$ the word $W$ has six digits and $uWv\equiv5\pmod8$, so the powers of this eigenvalue are exactly the residues $1$ modulo $4$. Hence $W^N$ is a loop for large $N$ divisible by $2^{r-2}$, and $N$ may be replaced by $N+2^{r-2}$: the period divides $6\cdot2^{r-2}$. An address of one digit with $\mu\equiv1\pmod8$ followed by a suitable $W^{N'}$ is a loop of length $6N'+1$. So the period is $1$. Now let $b=2$. The loop $W^N$ at $u$ has length $8N$ and $N$ may be replaced by $N+2^{r-1}$, so the period is a power of $2$. The address $(0,0)$ followed by $W^N$ has odd length and leads from $u$ to $\mu u$ with $\mu\equiv1\pmod8$. Here $\mu^{-1}=\nu^2$ for an odd $\nu$, and going twice along an address with factor $\nu$ returns to $u$ in an even number of steps. So there is a loop of odd length, and the period is $1$.
\end{proof}

The numbers $2^{k-2}\cdot(\text{share for }m=2^k)$ are $0.850000$, $0.855515$, $0.855302$ for $k=3,4,5$ and $b=2$. So the share seems to behave like $0.8553\cdot2^{-(k-2)}$. That it tends to $0$ is Theorem \ref{vanish}. Simulations by Gemini up to $m=1024$ agree, with constants near $1.035$ for $b=6$ and $1.040$ for $b=10$.

\subsection{The bubbles thin out to nothing}\label{sec:vanish}
In this subsection $b=2$. The proof is Claude's, except for these parts, which are due to Uriel: the central part of Lemma \ref{reach}, the proof of Lemma \ref{onedim} given here, the corner lemma with the second proof of Proposition \ref{escape}, the treatment of the case $M\le m$ that follows it, and most of the Lean files. Lean proves Theorem \ref{vanish}, Proposition \ref{escape} and Lemma \ref{nozero} in full, by the second route described at the end of this subsection.

\begin{theorem}\label{vanish}\mk{\textbf{Lean}; also by hand, finite check}
On the blank page with $b=2$, almost no point lies in bubbles for $2^k$ colours for every $k$. So the share of the page covered by the bubbles for $2^k$ colours tends to $0$ as $k\to\infty$.
\end{theorem}

The obstacle was that the odd sum of a state can move to ever higher order, so that there is no finite list of states to inspect. Three steps deal with it. All sums of a cell are packed into one power series in two variables. Away from its lowest coefficients one level then acts as two independent one-dimensional steps, and the escape to higher order is a plain shift in them. Finally, combinations of digits in which both digits change cancel everything except the lowest coefficients, which restores compactness.

\subsubsection*{One power series}
Put $x=1+\lambda$, $y=1+\mu$, and for a cell $\mathbf P=\sum(X^aY^cP)\lambda^a\mu^c$, $\mathbf R=\sum(X^aY^cR)\lambda^a\mu^c$. For a series $F$ in one variable $x$ and $e\in\{0,1\}$ let
\[
J_eF(x)=\frac{x^{1+e}F(x^2)-x^{1-e}F(1)}{x^2-1},
\]
again a power series in $\lambda$. Write $J^x_e$ and $J^y_f$ when it acts on one of two variables. Summing the geometric series behind Lemma \ref{transfer}, \eqref{one} becomes: with $Q=x^e\,\mathbf R(x^2,y)+J_e^x\mathbf P$,
\[
\mathbf R'=y^fQ(x,y^2),\qquad \mathbf P'=x^ey^f\,\mathbf P(x^2,y^2)+J^y_fQ .
\]

\begin{lemma}\label{series}\mk{\textbf{Lean}; also by hand}
There is exactly one power series $\tau(x,y)$, divisible by $\lambda$, with
\begin{equation}\label{star}
\frac1{\tau(x^2,y^2)}=\frac x{x^2-1}+\frac1{\Theta(x,y)},\qquad \Theta(x,y)=\frac y{y^2-1}+\tau(x,y).
\end{equation}
The series $\varphi=\mathbf P+\tau\mathbf R$ of a cell determines those of its children: $\varphi'=T_{e,f}\,\varphi$ with
\[
T_{e,f}\,\varphi=J^y_fJ^x_e\varphi+x^ey^f\varphi(x^2,y^2)+\tau\,y^f(J_e^x\varphi)(x,y^2).
\]
The colour $P$ is $\varphi(1,1)$. If $\varphi=0$, all later colours in the cell are $0$, as integers.
\end{lemma}

\begin{proof}
Let $\varepsilon(x)=\sqrt x-1/\sqrt x=\lambda-\frac12\lambda^2+\cdots$. Replacing $x,y$ by their square roots, \eqref{star} says
\begin{equation}\label{tau}
\tau=\frac{\varepsilon(x)}{1+\varepsilon(y)E},\qquad E=\frac{\varepsilon(x)}{1+\varepsilon(y)\,\tau(\sqrt x,\sqrt y)} .
\end{equation}
Each coefficient of the right side involves only coefficients of $\tau$ of lower degree, so there is exactly one solution, and $\tau=\varepsilon(x)+O(\lambda^2\mu)$. Both sides of $\varphi'=T_{e,f}\varphi$ agree for $\mathbf R=0$. For $\mathbf P=0$ put $\theta=x\,\tau(x^2,y)/(x^2-1)-1$, which vanishes at $y=1$. Then $J^x_e(\tau\mathbf R)-x^e\mathbf R(x^2,y)=x^e\theta\,\mathbf R(x^2,y)$, and the difference of the two sides is $x^ey^f\mathbf R(x^2,y^2)$ times $\tau(x^2,y^2)+\theta(x,y^2)\,\Theta(x,y)$, which is $0$ by \eqref{star}. Since $\tau(1,y)=0$ we have $P=\varphi(1,1)$, and $T_e$ is the difference of $P'$ for $f=1$ and $f=0$.
\end{proof}

Measure series over $\mathbb Q_2$ by $|\sum c_{ij}\lambda^i\mu^j|=\max_{i,j}|c_{ij}|_2\,2^{-\binom i2-\binom j2}$, and let $\mathcal F$ be the Banach space of those whose scaled coefficients tend to $0$; similarly $\mathcal V$ in one variable. Let $b_i=2^{-\binom i2}\lambda^i$, a vector of size $1$. An operator is \emph{compact} if modulo each $2^k$ it depends on finitely many coefficients and has finitely many nonzero ones in its values.

\begin{lemma}\label{sizes}\mk{By hand}
\begin{enumerate}
\item[(a)] $|J_e|\le1$ and $J_eb_i=b_{i-1}+O(2^{-(i-2)})$ for $i\ge2$. So $J_1-J_0$ is compact.
\item[(b)] $\tau\in\mathcal F$, $|\tau|\le1$, $|T_{e,f}|\le1$, and $T_{e,f}-J^y_fJ^x_e$ is compact. So $D=T_{1,1}-T_{1,0}-T_{0,1}+T_{0,0}$ is compact.
\item[(c)] For $|\varphi|\le1$ the parity $\Phi(\varphi)$ of the sum of the scaled coefficients with $i,j\ge2$ is the same for $\varphi$ and $T_{e,f}\varphi$. The same holds for $J_e$ and $i\ge2$.
\item[(d)] If a cell is $K$-ready, then $|\varphi|\le2^{-(K-1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $J_e\lambda^i=(1+\lambda)^{1+e}\lambda^{i-1}(2+\lambda)^{i-1}$ for $i\ge1$ and $J_e1=e$. The coefficient of $\lambda^{i-1+k}$ is divisible by $2^{i-1-k}$, and $\binom{i-1+k}2-\binom i2=(k-1)(i-1)+\binom k2$. In the difference $J_1-J_0$ the terms $b_{i-1}$ cancel.

(b) The $m$th coefficient of $\varepsilon$ has at most $2^{2m-3}$ in the denominator for $m\ge2$, and the $k$th coefficient of $(\sqrt x-1)^i$ at most $2^{2k-i}$. With $\binom{i+i'}2\ge\binom i2+\binom{i'}2$ one finds that the right side of \eqref{tau} maps the unit ball of $\mathcal F$ to itself, and that a change of $\tau$ by $\delta$ changes it by at most $\frac14|\delta|$. So its fixed point lies in $\mathcal F$. On $\lambda^i\mu^j$ the second term of $T_{e,f}$ has relative size at most $2^{-i-j}$ and the third at most $2^{-\max(0,i-1)-j}$. In $D$ the first terms combine to $(J_1-J_0)^y(J_1-J_0)^x$.

(c) By (a) and (b) this is a check of finitely many coefficients. (d) is the definition, since $\tau$ maps the scale of the $\mathbf R$-sums to that of $\mathcal F$ without increase.
\end{proof}

For a random point the digits $d_1,d_2,\dots$ are independent. Put $\varphi_n=T_{d_n}\cdots T_{d_1}\varphi$ and $L(\varphi)=\lim|\varphi_n|$; the sizes do not increase. If $|\varphi_n|=2^{-v}$ and $\Phi(2^{-v}\varphi_n)=1$ for some $n$, then $L(\varphi)=2^{-v}$. By Theorem \ref{parity}(c) and Lemma \ref{sizes}(d), at almost every point that lies in bubbles for all $2^k$ we have $L(\varphi)=0$. So Theorem \ref{vanish} follows from the next statement and L\'evy's zero--one law: on the event $L(\varphi)=0$ the conditional probability of this event given $d_1,\dots,d_n$ tends to $1$, but by the proposition, applied to $\varphi_n$, it is at most $1-c$. On the blank page $\varphi_n\ne0$ for all $n$, because the integer colours there are positive.

To pass to areas, discard the countable union of dyadic grid lines, which has area zero. Each remaining point has a unique address. The events of lying in a bubble for $2^k$ colours decrease with $k$, by reduction modulo $2^k$ from $2^{k+1}$. Their intersection has probability zero by the preceding argument, so continuity from above gives the stated limit.

\begin{proposition}\label{escape}\mk{\textbf{Lean}; also by hand, finite check}
There is $c>0$ such that $L(\varphi)>0$ with probability at least $c$, for every $\varphi\ne0$ in $\mathcal F$.
\end{proposition}

We use the Fredholm alternative for compact operators over $\mathbb Q_2$ \cite{serre}: if $C$ is compact on a closed subspace and $\alpha\ne0$, then $C-\alpha$ is surjective if and only if it is injective.

\subsubsection*{One dimension}
Let $\mathcal V_0\subset\mathcal V$ be spanned by $1$ and $1/x$. These are the vectors that die: $J_01=0$, $J_11=1$, $J_0\frac1x=-\frac1x$, $J_1\frac1x=0$.

\begin{lemma}\label{onedim}\mk{\textbf{Lean}; finite count. Distance and limit by hand}
Let $c_1=\frac12$ and $k_1=1$. For every $F\in\mathcal V$, with probability at least $c_1$, all $F_n=J_{e_n}\cdots J_{e_1}F$ satisfy $\operatorname{dist}(F_n,\mathcal V_0)\ge2^{-k_1}\operatorname{dist}(F,\mathcal V_0)$.
\end{lemma}

\begin{proof}
Let $Q$ subtract the unique element of $\mathcal V_0$ matching the constant and linear coefficients of $F$. Indeed, if these are $a,d$, the element is $(a+d)-d/x$. Its norm is at most $\max(|a|_2,|d|_2)$ by the expansion of $1/x$ in $\lambda=x-1$. Thus $Q$ has operator norm at most one by the ultrametric inequality. For $G\in\mathcal V_0$ we have $|QF|=|Q(F-G)|\le |F-G|$, with equality for $G=F-QF$. This proves the distance formula. Invariance of $\mathcal V_0$ gives $QF_n=A_{e_n}\cdots A_{e_1}QF$ with $A_e=QJ_e$. If $QF=0$ the conclusion holds for every word. Otherwise a scaled coefficient of $QF$ attains its norm, since the coefficients tend to zero. Divide by such a coefficient to get a series $s$ with scaled coefficients $s_0=s_1=0$ and $|s|=1$. From the formula for $J_e\lambda^i$ one finds
\[
(A_es)_2=(5+2e)\,s_2+s_3,\qquad |(A_es)_k-s_{k+1}|\le\begin{cases}\frac12|s|&(k=3),\\ \frac14|s|&(k\ge4),\end{cases}
\]
and $(A_1s-A_0s)_3=12s_2+4s_3$. Call a word \emph{good} for $s$ if it leaves a coefficient of size at least $\frac12$. We show by induction on $n$ that at least half of the words of length $n$ are good, if $|s_m|=1$ for some $m\ge2$. The empty word is good.

Suppose first that $|s_2|=1$. Call $t$, with $t_0=t_1=0$, \emph{marked} if $|t_2|=\frac12$ and $|t_k|\le\frac14$ for $k\ge3$. The formulas show that $A_et$ is marked whenever $t$ is. The series $t=A_1s-A_0s$ is marked, because $t_2=2s_2$. So for every word $w$ the difference $A_w(A_1s)-A_w(A_0s)=A_wt$ is marked, and at least one of $A_wA_1s$, $A_wA_0s$ has a coefficient of size at least $\frac12$ at index $2$. This gives $2^n$ good words among the $2^{n+1}$ words of length $n+1$.

Now let $|s_2|<1$. If $|s_3|=1$, then $|(A_es)_2|=1$ for both $e$, and the previous case applies to both. If $|s_m|=1$ for some $m\ge4$, then $|(A_es)_{m-1}|=1$, and the induction applies to both $A_es$.

The normalized finite-word count is \texttt{Bit.oneDimension} in \texttt{23-decay}. The remaining probability argument is by hand. Sizes do not increase along a word. Hence the events that the first $n$ digits form a good word decrease. Each has probability at least $\frac12$ under fair independent digits, so continuity from above gives that bound for their intersection. Undoing the rescaling gives the assertion for all $n$ at once.
\end{proof}

\subsubsection*{Two facts about $T$}

\begin{lemma}\label{algebra}\mk{By hand}
Let $\varphi$ be any formal power series.
\begin{enumerate}
\item[(a)] If the constant terms of all $T_{d_n}\cdots T_{d_1}\varphi$ vanish, then $\varphi=0$.
\item[(b)] If $T_{d_n}\cdots T_{d_1}\varphi=0$ for all addresses in which both digits occur among the $e_i$ and both among the $f_i$, then $\varphi=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g=\varphi(1,y)$. Since $J_1F-xJ_0F=F(1)$,
\begin{equation}\label{diffs}
T_{1,f}\varphi-x\,T_{0,f}\varphi=J_fg+\tau\,y^fg(y^2),\qquad T_{e,1}\varphi-y\,T_{e,0}\varphi=(J^x_e\varphi)(x,1).
\end{equation}

(a) The series with this property form an invariant space $\mathcal O$. By \eqref{diffs} at $x=1$ the space of all $g$ is invariant under $J_0$. If some $g\neq0$ had lowest term $\mu^n$, then $n\ge1$ and $J_0^ng$ would have a nonzero constant term. So $\varphi(1,y)=0$ on $\mathcal O$. If $0\ne\varphi\in\mathcal O$ has lowest $\lambda$-term $c(y)\lambda^m$, then $m\ge1$ and the lowest term of $T_{e,f}\varphi$ is $2^{m-1}J_fc\,\lambda^{m-1}$ unless $J_fc=0$. Not both $J_0c$ and $J_1c$ vanish: otherwise $c(1)=J_1c-yJ_0c=0$, and then $c=0$. So we reach $m=0$, a contradiction.

(b) For $A,B\subset\{0,1\}$ let $\mathcal Y_{A,B}$ be the space of all $\varphi$ that are killed by all addresses whose $e$-digits include $A$ and whose $f$-digits include $B$. We must show $\mathcal Y_{\{0,1\},\{0,1\}}=0$, and we know $\mathcal Y_{\emptyset,\emptyset}=0$.

\emph{$\mathcal Y_{\{0\},\emptyset}=0$.} Here $T_{0,f}\varphi=0$ for both $f$. By \eqref{diffs} $q=J^x_0\varphi$ vanishes at $y=1$, so $T_{0,0}\varphi=0$ reads $\varphi(x^2,y^2)+q(x,y^2)\Theta=0$. With \eqref{star} and $q=x(\varphi(x^2,y)-g)/(x^2-1)$ this becomes $\varphi=g(y)\,\tau/\varepsilon(x)$. By \eqref{diffs} $T_{1,f}\varphi=J_fg+\tau y^fg(y^2)$, and this must have the same form with $J_fg$ in place of $g$. So
\[
y^fg(y^2)=J_fg\cdot\Bigl(\frac1{\varepsilon(x)}-\frac1\tau\Bigr)=-J_fg\cdot\frac{\varepsilon(y)}{1+\varepsilon(y)\,\tau(\sqrt x,\sqrt y)} .
\]
The left side does not depend on $x$ and the last factor does. So $g=0$ and $\varphi=0$.

\emph{$\mathcal Y_{\{1\},\emptyset}=0$.} In the same way $T_{1,f}\varphi=0$ gives $\varphi=g(y)\,\tau/(x\,\varepsilon(x))$, and $T_{0,f}\varphi=-\frac1x(J_fg+\tau y^fg(y^2))$ must have this form, with $-J_fg$ in place of $g$. This is the same equation.

\emph{$\mathcal Y_{\emptyset,\{f\}}=0$.} Let $T_{e,f}\varphi=0$ for both $e$. By \eqref{diffs} $J_fg+\tau y^fg(y^2)=0$, and as $\tau$ depends on $x$, $g=0$. Put $\kappa(x)=(J_0^x\varphi)(x,1)$. If $f=0$, then $T_{0,1}\varphi=\kappa$ by \eqref{diffs}, and $0=T_{0,0}\kappa=\kappa(x^2)+\tau J_0\kappa$. If $f=1$, then $T_{0,0}\varphi=-\kappa/y$, and $0=T_{0,1}(\kappa/y)=\frac1y(\kappa(x^2)+\tau J_0\kappa)$. As $\tau$ depends on $y$, $\kappa=0$ in both cases. With $g=0$ and \eqref{diffs}, all four $T_{e,f}\varphi$ vanish, so $\varphi\in\mathcal Y_{\{0\},\emptyset}=0$.

\emph{The rest.} Let $\varphi\in\mathcal Y_{\{a\},\{b\}}$. Then $T_{a,b}\varphi$, $T_{a,1-b}\varphi$ and $T_{1-a,b}\varphi$ lie in spaces already known to be $0$, and $T_{1-a,1-b}\varphi$ is again in $\mathcal Y_{\{a\},\{b\}}$, so it is killed by $T_{a,0}$ and $T_{a,1}$. These are the only relations used for $\mathcal Y_{\{a\},\emptyset}$, so $\varphi=0$. Finally, if $\varphi\in\mathcal Y_{\{0,1\},\{0,1\}}$, then $T_{e,f}\varphi\in\mathcal Y_{\{1-e\},\{1-f\}}=0$ for all $e,f$, and $\varphi=0$.
\end{proof}

\begin{lemma}\label{nozero}\mk{\textbf{Lean}; also by hand, finite check}
If $L(\varphi)=0$ almost surely, then $\varphi=0$.
\end{lemma}

\begin{proof}
These $\varphi$ form a closed invariant space $\mathcal Z\subset\mathcal F$. The functional $p(\varphi)=\varphi(1,1)$ satisfies $p(D\varphi)=p(\varphi)$. If $p\ne0$ on $\mathcal Z$, then $D-1$ is not surjective on $\mathcal Z$, hence not injective, and $D\varphi=\varphi$ for some $\varphi\ne0$ in $\mathcal Z$. We may take $|\varphi|=1$. A finite computation excludes this, once the high coefficients are under control. (No fixed address has finite rank modulo $2$ on all of $\mathcal F$, because one level moves $b_i(x)b_j(y)$ to $b_{i-1}(x)b_{j-1}(y)$ when $i,j$ are large. An earlier version overlooked this; the repair is due to Uriel.)

Let $\mathcal L$ be the set of series of size at most $1$ whose scaled coefficient at $\lambda^i\mu^j$ is divisible by $2^{\max(i,j)-3}$ whenever $\max(i,j)\ge3$. The scaled coefficients of $\tau$ have this property, and every $T_{e,f}$ maps $\mathcal L$ to itself, because a term that raises an index beyond $3$ by $q$ carries a factor $2^q$ at least. Next, $D$ moves indices only upwards: $(J_1-J_0)\lambda^i=x(2+\lambda)^{i-1}\lambda^i$ for $i\ge1$, and the other two terms of $D$ are divisible by $\lambda\mu$ and raise both indices. Its diagonal entry at $(i,j)$ is $d_id_j$ with $d_0=1$ and $d_i=2^{i-1}$, which is even if $\max(i,j)\ge2$. So in $\varphi=D\varphi$ each coefficient with $\max(i,j)\ge2$ is determined by lower ones, through a division by an odd number. The four with $i,j\le1$ are not all free: on them $D$ is the identity, except that $D1=1+\lambda\mu+\tau\mu=1+2\lambda\mu+\cdots$, so the equation at $\lambda\mu$ reads $2\varphi_{00}=0$. Hence $\varphi$ is a combination of the three solutions that start from the unit vectors at $(0,1),(1,0),(1,1)$, so $\varphi\in\mathcal L$, and one of these three coefficients is odd. Modulo $2^{14}$ a series in $\mathcal L$ has no scaled coefficient with an index above $16$, so the following computation with $17\times17$ coefficients is exact.

Apply to these three solutions the three addresses $\emptyset$, $(0,0)$, $(0,1)$, each followed by $W^{16}$, where $W$ is the settling address of eight digit pairs given before Theorem \ref{exception}. Modulo $2^{14}$ all $9$ results are multiples of one vector, whose parity $\Phi$ is $1$. The $3\times3$ matrix of the values at $\lambda^2\mu^2$ has a determinant divisible by $2^6$ but not by $2^7$. So $\varphi$ is sent by one of the three addresses to $2^v$ times a vector of size $1$ with $\Phi=1$, where $v\le6$, and $L>0$ has positive probability. So $p=0$ on $\mathcal Z$, and Lemma \ref{algebra}(a) gives $\mathcal Z=0$.
\end{proof}

\subsubsection*{Reaching the corner}
For $R\ge1$ let $|\varphi|_R$ be the maximum over the coefficients with $i,j\le R$ only.

\begin{lemma}\label{reach}\mk{\textbf{Lean}; also by hand}
There are $R$, $r$ and $c_0>0$ such that for every $\varphi\ne0$, with probability at least $c_0$, some $\varphi_n\ne0$ satisfies $|\varphi_n|_R\ge2^{-r}|\varphi_n|$.
\end{lemma}

\begin{proof}
The idea is to follow one line of coefficients on its way down to the square. The proof has five steps. Steps 1 to 3 are due to Uriel; an earlier version of this proof did not show that the errors stay small over a long way.

Outside the square $i,j\le R$ the series $\varphi$ consists of \emph{columns} $F_n(x)\,b_n(y)$, of degree at most $n$ in $\lambda$, and \emph{rows} $G_n(y)\,b_n(x)$, of degree less than $n$ in $\mu$, with $n>R$. For any $\psi$ let $\Pi_n\psi$ be its column or its row with number $n$, cut off at these degrees. Write $F_n=s_n+\eta_n$ with $\eta_n\in\mathcal V_0$, where $\eta_n$ agrees with $F_n$ in the first two coefficients. As $1/x$ has integral coefficients, $|s_n|=\operatorname{dist}(F_n,\mathcal V_0)$. Rows are treated in the same way. Put $M=\max_n\max(|s_{n+1}|,2^{-n}|\eta_n|)$ over all columns and rows with $n\ge R$ (and $\eta_R=0$), and $m=|\varphi|_R$. The part $\eta_n$ may be much larger than $s_n$, but it dies.

\emph{Step 1: one level, seen on one line.} Let $A$ be the operator $J$ in the direction along the line, and let $\Lambda(r)$ be such that all scaled coefficients of $\tau$ with $\max(i,j)\ge\Lambda(r)$ are divisible by $2^r$. Then for $n\ge\Lambda(r)+r+2$ and every $\psi$
\begin{equation}\label{shell}
\bigl|\Pi_nT_{e,f}\psi-A\,\Pi_{n+1}\psi\bigr|\le2^{-r}|\psi|,
\end{equation}
where the second term is cut off like the first. Its coefficient with index $k$ uses only indices up to $k+1$ on the line $n+1$, so nothing outside $\Pi_{n+1}\psi$ is needed. For the proof look at the direction across the line. There $J$ has the coefficient $1$ from $n+1$ to $n$. From $n$ to $n$ it has $2^{n-2}(n-1+2(1+e))$, and each step to a lower index gains at least $n-1$ further factors of $2$. The substitution $F(x)\mapsto x^eF(x^2)$ has $2^n$ from $n$ to $n$ and the same gain. This settles the first two terms of $T_{e,f}$. In the third, a coefficient with indices $i=(i_1,i_2)$ of $y^f(J^x_e\psi)(x,y^2)$ meets one of $\tau$ with indices $a=(a_1,a_2)$, and the scaling contributes $2^{i_1a_1+i_2a_2}$. If $i_2\ge r+2$, the substitution $y\mapsto y^2$ gives $2^r$. If $\max(a_1,a_2)\ge\Lambda(r)$, then $\tau$ does. Otherwise the line is a row, $i_1\ge r+2$, and $a_1\ge1$ because $\lambda\mid\tau$, so the scaling does.

Uriel's Lean files build $\tau$ from \eqref{tau} and show that its scaled coefficient with indices $(a_1,a_2)$ is divisible by $2^{\max(0,a_1-3)+\max(0,a_2-3)}$. So one may take $\Lambda(r)=r+3$, and \eqref{shell} holds for $n\ge2r+5$; this case of \eqref{shell} is in Lean.

Errors of this kind do not add up. If $|\psi_t|\le B$ for all $t$ and each step is followed by \eqref{shell}, then the errors made earlier are carried on by $A$, which does not increase sizes, and the largest single error bounds the total. So over any number of steps, as long as the line stays above $\Lambda(r)+r+2$, the total error is at most $2^{-r}B$.

\emph{Step 2: the large parts.} Let $H_0$ be the sum of all $\eta_nb_n$ over columns and rows with $n>R$, let $P_a$ be the operator $J^y_fJ^x_e$ with the digits of step $a$, and put $K_a=T_a-P_a$. With $z_0=\varphi-H_0$ and
\[
H_{a+1}=P_aH_a,\qquad z_{a+1}=T_az_a+K_aH_a
\]
we have $\varphi_a=z_a+H_a$ exactly. An address whose $e$-digits and $f$-digits both contain $0$ and $1$ (a \emph{killing} address) makes $H_a=0$, because $\mathcal V_0$ dies in both directions. Let its length be $h\le4$. The line $n$ has moved to the index $l=n-a$ at step $a$, up to terms of size $4\cdot2^{-l}$ relative to it, and $K_a$ has norm at most $2^{1-l}$ on everything with index at least $l$ across the line. More precisely
\begin{equation}\label{fast}
K_a(\eta\,b_l)=2^l\,\iota(\eta)\,b_l+O(2^{3-2l}|\eta|)
\end{equation}
with $\iota_e(\eta)=x^e\eta(x^2)+\varepsilon(x)J_e\eta$ for columns and $\iota_f(\eta)=\frac32\,y^f\eta(y^2)$ for rows, because $b_l(y^2)=2^lb_l(y)+\cdots$, $\tau(x,1)=\varepsilon(x)$, $J_eb_l=b_{l-1}+\cdots$ and $\varepsilon(x)b_{l-1}=2^{l-1}(b_l+\cdots)$. As $|\eta_n|\le2^nM$ and $a\le3$, the error terms are at most $2^{9-R}M$ and $|K_aH_a|\le2^{a+1}M$. So $|z_a|\le16M$ for all $a$ if $m<M$.

Now take $n$ where $M$ is attained and follow $\Pi_{n+1-a}z_a$. Of all the terms \eqref{fast} only the one from the line $n$ in the same direction has its main part on this line. The lines in the other direction contribute there coefficients of high index of finitely many fixed series, so $o(M)$ as $R\to\infty$. The same holds for the tails of the other $\eta$ in $z_0$, and the square contributes nothing. By Step 1 the line carries, up to an error $\delta(R)M$ with $\delta(R)\to0$ that does not depend on the number of steps, the series $S_a$ with $S_0=s_{n+1}$ and
\begin{equation}\label{model}
S_{a}=J_{e_a}S_{a-1}+2^{-(a-1)}\iota_{e_a}(\eta^{(a-1)}),\quad \eta^{(a)}=J_{e_a}\eta^{(a-1)},\quad \eta^{(0)}=2^n\eta_n=\alpha+\beta/x .
\end{equation}
The part of $S_a$ beyond the cut-off is also $o(M)$: at an index $k\ge3$ the operator $J$ reads the index $k+1$, and everything else with a factor $2^{k-2}$.

\emph{Step 3: one of six words keeps half.} Let $Q$ subtract from a series the element of $\mathcal V_0$ with the same first two coefficients, so that $|QF|=\operatorname{dist}(F,\mathcal V_0)$. Put $\mu_0=\max(|S_0|,|\alpha|,|\beta|)$. The first two scaled coefficients of $\alpha+\beta/x$ are $\alpha+\beta$ and $-\beta$. The change of coordinates and its inverse have integral entries, and all later scaled coefficients have size at most $|\beta|$. Thus $|\eta^{(0)}|=\max(|\alpha|,|\beta|)$ and $\mu_0=M$ for the chosen line. Let $\beta_0$ be the largest of the distances $|QS_h|$ for the six words $0^j1$ and $1^j0$, $j=1,2,3$. We claim $\beta_0\ge\frac12\mu_0$. Consider the eight unknowns $x=(s_2,\dots,s_7,\alpha,\beta)$, where $s_k$ are the scaled coefficients of $S_0$, and these eight scaled coefficients of $QS_h$: those with index $2$ and $3$ for $01$, $2$ for $001$, $2$ and $3$ for $0001$, $2$ for $10$, $3$ for $110$ and $2$ for $1110$. They depend on $x$ only, linearly and without any truncation. Exact arithmetic shows that the inverse of this $8\times8$ matrix, for columns and for rows, has entries of size at most $2$ in the rows of $s_2,\dots,s_7$ and at most $\frac12$ in those of $\alpha,\beta$. So $|s_k|\le2\beta_0$ for $k\le7$ and $|\alpha|,|\beta|\le\frac12\beta_0$. For the higher coefficients suppose $2\beta_0<\mu_0$ and use the word $01$. Its two sources are at most $\beta_0$ and $2\beta_0$, and $(QJ_eu)_k=u_{k+1}+O(\frac12|u|)$ for $k\ge3$. Reading the word backwards gives $|s_k|\le\max(2\beta_0,\frac12\mu_0)<\mu_0$ for $k\ge8$. Then all coefficients are smaller than their maximum $\mu_0$, a contradiction. The factor $\frac12$ cannot be improved: $S_0=b_2+b_3$ with $\alpha=\beta=0$ has distance $1$ from $\mathcal V_0$ and at most $\frac12$ after any first digit.

\emph{Step 4: the case $M>m$.} Choose the word of Step 3 for the direction along the line, and for the other direction any word of the same length $h\le4$ with both digits. This prefix has probability at least $4^{-4}$. After it $H$ is gone, and $S_h$ has distance at least $\frac12M$ from $\mathcal V_0$. If the line is now at an index above $R$, let it move on until it arrives at $R$; otherwise it is there already. By Lemma \ref{onedim}, applied to $S_h$, with probability at least $c_1$ its distance from $\mathcal V_0$ stays at least $2^{-k_1-1}M$ all the way. We choose first $r$ and then $R$ so large that all errors of Steps 1 and 2 are smaller than this; Step 1 is what makes this possible, since the way may be arbitrarily long. So the state that arrives has a coefficient of size at least $2^{-k_1-1}M$ in the square, while its total size is at most $16M$.

\emph{Step 5: the case $M\le m$.} This step uses compactness; Theorem \ref{vanish} can do without it (see the end of this subsection). Now $R$ is fixed, and after a killing address of length $h$ the size is at most $2^hm$. Suppose that for every $j$ there were $\varphi^{(j)}$ with $m=1\ge M$ for which every killing address of length at most $j$ leads to a state with all coefficients of index at most $j$ of size at most $2^{-j}$. The coefficients of each fixed index are bounded, because $|\eta_n|\le2^n$, so a subsequence has a coefficientwise limit $\varphi^{(\infty)}$, and it is not $0$. Every coefficient after an address depends on finitely many coefficients before it. So every killing address sends $\varphi^{(\infty)}$ to $0$, against Lemma \ref{algebra}(b), which holds for all formal series. Hence some killing address of bounded length leads to a state with $|\varphi_n|_{R'}\ge2^{-r'}m$, for fixed $R',r'$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{escape}]
If it fails, there are $\varphi^{(j)}$ with $P(L(\varphi^{(j)})>0)\to0$. By Lemma \ref{reach} we may replace them by later states, so that $|\varphi^{(j)}|=1$ and $|\varphi^{(j)}|_R\ge2^{-r}$. Let $\varphi^{(\infty)}\ne0$ be a coefficientwise limit of a subsequence, and let $T$ be the operator of any address. As $D$ is compact, $DT\varphi^{(j)}\to DT\varphi^{(\infty)}\in\mathcal F$. Now $DT$ is a signed sum over four addresses, and $L$ of a sum is at most the largest $L$ of its terms. So $P(L(DT\varphi^{(j)})>0)\to0$, hence $L(DT\varphi^{(\infty)})=0$ almost surely, and $DT\varphi^{(\infty)}=0$ by Lemma \ref{nozero}. Therefore $p(T\varphi^{(\infty)})=p(DT\varphi^{(\infty)})=0$ for every address, and $\varphi^{(\infty)}=0$ by Lemma \ref{algebra}(a), a contradiction.
\end{proof}

\subsubsection*{A second proof, mostly in Lean}
The following proof of Proposition \ref{escape} is due to Uriel. It uses neither compactness nor Lemma \ref{nozero}, and it gives the constant in terms of those of Lemma \ref{reach}. Let $w_0$ be the five digit pairs $(0,1),(0,1),(1,1),(0,1),(1,1)$, applied in this order, and put $\sigma=T_{w_0}D^3(\lambda\mu)$.

\medskip
\noindent\textbf{Finite check (F).} \emph{Every scaled coefficient of $\sigma$ is divisible by $4$, the one at $\lambda^2\mu^2$ is not divisible by $8$, and all other scaled coefficients with $i,j\ge2$ are divisible by $8$.}
\medskip

\noindent Outside the square $i,j\le5$ all scaled coefficients of $\sigma$ are divisible by $8$, because this property is preserved by every $T_{e,f}$ (\textbf{Lean}). So (F) is a statement about $36$ numbers modulo $8$, and modulo $8$ they depend only on the same $36$ numbers at each earlier stage. Two programs compute them, Uriel's \texttt{certificate.py} and our \texttt{verify\_corner.py}, and Uriel has since proved (F) in \textbf{Lean} for the operators $T_{e,f}$ themselves (\texttt{Cal.calibration} and \texttt{Cal.good}, folder \texttt{24-origin}). By Lemma \ref{sizes}(c), applied to $\sigma/4$, (F) gives $|T_v\sigma|=\frac14$ for every address $v$.

\begin{cornerlemma}[Uriel]\mk{\textbf{Lean}}
Let $|\varphi|_n\ge2^{-r}|\varphi|>0$. Then for every address $v$ there is an address $w$ of length $n+r+9$ or $n+r+10$ with $|T_vT_w\varphi|>\frac1{16}|\varphi|_n$.
\end{cornerlemma}

\begin{proof}
\emph{The coefficient can be brought to the constant term.} Suppose that for all four digit pairs $d$ the coefficients of $T_d\psi$ with $i,j\le n$ have size at most $\beta$. Then those of $\psi$ with $i,j\le n+1$ have size at most $\beta$. First, $J_e\lambda^{k+1}b$ begins with $\lambda^k$, and the matrix of $J_e$ on the scaled coefficients has entries of size at most $1$ with ones above the diagonal; moreover $J_1-J_0$ reads the constant term. So from bounds on $(J_0s)_k$ and $(J_1s)_k$ for $k\le n$ one gets bounds on $s_k$ for $k\le n+1$. At first index $0$, the difference $T_{1,f}\psi-T_{0,f}\psi$ is $J_f$ applied to the line $\psi_{0,\cdot}$, which bounds that line. At first index $i+1\le n+1$, the coefficient $(i,k)$ of $T_{0,f}\psi$ is $J_f$ applied to the line $\psi_{i+1,\cdot}$ plus terms that involve only the lines up to $i$, since $\lambda\mid\tau$. Induction on $i$ gives the claim, and induction on $n$ then gives a word $u$ of length $n$ with $|(T_u\varphi)_{00}|\ge|\varphi|_n$.

\emph{A filter.} $D$ leaves the coefficients $(0,0)$, $(0,1)$, $(1,0)$ of every series unchanged and adds twice the coefficient $(0,0)$ to the coefficient $(1,1)$. On series whose coefficients with $i,j\le1$ all vanish, it halves sizes, because there one of the two factors $J_1-J_0$, or of the corresponding substitutions, reads an index at least $2$. Put $\psi=T_u\varphi$ and $c=2\psi_{00}$. Then $|\psi|\le2^r|\psi_{00}|$, and $D\psi-\psi-c\lambda\mu$ vanishes for $i,j\le1$, as does $D^{r+1}(c\lambda\mu)-c\lambda\mu$. Applying $D^{r+4}$ to the first and $D^3$ to the second gives
\[
\bigl|D^{r+4}(D\psi-\psi)-D^3(c\lambda\mu)\bigr|\le\tfrac1{16}|\psi_{00}|.
\]

\emph{Conclusion.} Apply $T_vT_{w_0}$, which does not increase sizes. Since $|T_vT_{w_0}D^3(c\lambda\mu)|=|c|\,|T_v\sigma|=\frac18|\psi_{00}|$, we get $|T_vT_{w_0}D^{r+4}(D\psi-\psi)|=\frac18|\psi_{00}|$. Now $D^{r+4}(D\psi-\psi)=D^{r+5}\psi-D^{r+4}\psi$ is a sum, with signs, of series $T_{w'}\psi$ with words $w'$ of length $r+4$ or $r+5$. So one of them has $|T_vT_{w_0}T_{w'}\psi|\ge\frac18|\psi_{00}|$. Take for $w$ the word $u$, then $w'$, then $w_0$.
\end{proof}

\begin{proof}[Second proof of Proposition \ref{escape}]
Let $\varphi\ne0$. By Lemma \ref{reach}, with probability at least $c_0$ some $\varphi_t\ne0$ has $|\varphi_t|_R\ge2^{-r}|\varphi_t|$. Take the first such $t$; the later digits are independent of the first $t$. Let $W$ consist of all words of length $R+r+9$ or $R+r+10$. For every infinite sequence of digits some $w\in W$ keeps $\varphi_t$, followed by $w$ and then by the sequence, of size at least $\frac1{16}|\varphi_t|_R$ for ever: otherwise each $w$ would fail after some number of digits, and at the largest of these numbers all would have failed, against the corner lemma. So the events $L(T_w\varphi_t)>0$, for $w\in W$, cover everything, and
\[
1\le\sum_{w\in W}P\bigl(L(T_w\varphi_t)>0\bigr)\le\Bigl(\sum_{w\in W}4^{|w|}\Bigr)P\bigl(L(\varphi_t)>0\bigr).
\]
For the second inequality, condition on the prefix $w$ alone. Its probability is $4^{-|w|}$, so
\[
 4^{-|w|} P(L(T_w\varphi_t)>0)\le P(L(\varphi_t)>0).
\]
We sum these numerical inequalities, which requires no disjointness between prefixes of different lengths. Writing $N=R+r+9$, the sum of the weights is $16^N+16^{N+1}=17\cdot16^N$. Hence $P(L(\varphi)>0)\ge c_0/(17\cdot16^{R+r+9})$.
\end{proof}

\subsubsection*{Without Step 5}
The same tools treat the case $M\le m$ directly. This is also due to Uriel. Here $M$, $m$ and $R$ are those of the proof of Lemma \ref{reach}.

\begin{coreprop}[Uriel]\mk{\textbf{Lean}}
If $\varphi\ne0$ and $M\le m$, then $P(L(\varphi)>0)\ge1/(17\cdot16^{2R+12})$.
\end{coreprop}

\begin{proof}
All scaled coefficients satisfy $|\varphi_{ij}|\le2^{\max(i,j)}m$: in the square $i,j\le R$ this is the definition of $m$, and a line with number $n>R$ is $s_n+\eta_n$ with $|s_n|\le M$ and $|\eta_n|\le2^nM$. In particular $m>0$. A transfer $T_{e,f}$ reads indices at most one higher than the one it writes, so it at most doubles a bound of this form. By the first part of the proof of the corner lemma there is a word $u$ of length $R$ with $|(T_u\varphi)_{00}|\ge m$, and $\psi=T_u\varphi$ has $|\psi_{ij}|\le2^{\max(i,j)}\,2^Rm$. Now $D$ is made of the differences, for the two digits, of $J_e$ and of the substitutions, one difference in each direction, followed in one term by multiplication by $\tau$. In column $i$ such a difference has entries of size at most $2^{-\max(0,i-2)}$. Hence $z=D\psi$ has $|z|\le2^{R+2}m$, and $|z_{00}|=|\psi_{00}|\ge m$.

So the corner lemma applies to $z$ with $n=0$ and $r=R+2$: for every address $v$ there is $w'$ of length $R+11$ or $R+12$ with $|T_vT_{w'}z|>\frac1{16}m$. As $z=D\psi$ is a signed sum of the four series $T_d\psi$, one of them satisfies $|T_vT_{w'}T_d\psi|>\frac1{16}m$. Thus for every $v$ there is a word $w$ of length $2R+12$ or $2R+13$, namely $u$, then $d$, then $w'$, with $|T_vT_w\varphi|>\frac1{16}m$. Now finish as in the second proof of Proposition \ref{escape}.
\end{proof}

Together with Steps 1 to 4 this proves Proposition \ref{escape} with no compactness at all. If $M>m$, Step 4 gives with probability at least $4^{-4}c_1=\frac1{512}$ a state with $|\varphi_n|_R\ge2^{-6}|\varphi_n|$, and the corner lemma then gives $P(L(\varphi)>0)\ge1/(512\cdot17\cdot16^{R+15})$. So on this route the proof of Theorem \ref{vanish} uses neither the Fredholm alternative, nor a limit of states, nor Lemma \ref{nozero}. The radius $R$ is the only constant that the argument by hand does not give as a number: Steps 2 and 4 ask only that it be large. The Lean proof below uses $R=26$.

\subsubsection*{The proof in Lean}
Lean proves Theorem \ref{vanish} as it is printed, from the pen rule to area on the page. The proof takes the second route, without compactness. Its parts are these.
\begin{enumerate}
\item For every address the constant term of the state reached from the blank page is the integer colour $P$ of the cell. A point lies in a bubble for $2^k$ colours exactly when $|\varphi_n|\le2^{-k}$ for some $n$, so the detour through ready cells is not needed (Uriel).
\item If $M\le m$, the last proposition applies (Uriel).
\item If $M>m$, take $R=26$ and one of the words of Step 3, with both digits in the other direction as well. On each line the state is compared with the recurrence \eqref{model}. They differ by at most $\frac1{16}M$. The eight coefficients of Step 3, read from the recurrence, differ from those given by the $8\times8$ matrix by at most $2^{-10}M$. So some word of length at most $4$ leads to a state with a coefficient, reduced by $Q$, of size at least $\frac1{32}$ of the whole, on a line with number at least $22$. Uriel found this proof and wrote it out by hand. The bound $2^{-10}M$ was then proved in Lean twice, by Uriel and by Claude. Both follow the same proof by hand, so they are two formalizations and not two arguments.
\item From such a line at least half of the words that lead down arrive in the square with $|\varphi_n|_{22}\ge2^{-6}|\varphi_n|$ (Uriel). Together with the prefix this has probability at least $\frac1{512}$.
\item Items 2 to 4 hold for every $\varphi\ne0$, not only for states of the blank page. With the corner lemma they give Proposition \ref{escape}, and the constants in the proof allow $c=1/(17\cdot16^{64})$. Lemma \ref{nozero} follows at once. The limit argument then gives Theorem \ref{vanish} for random digits, with the product measure in place of L\'evy's law.
\item The probability that a random address meets a bubble is the area of the bubbles on the page. Uriel proved that it is the limit of the share of white grid cells, and Claude that this limit is the Lebesgue measure.
\end{enumerate}
Two further theorems guard the definitions: the region whose area tends to $0$ has positive area for every $k$, and for eight colours its area is exactly $\frac{17}{40}$, the value of Theorem \ref{share}, which has a separate proof.

Two consequences are in Lean as well (Uriel). First, for almost every point there is a $K$ such that the point lies in no bubble for $2^k$ colours, at any level, once $k\ge K$. No single $K$ serves almost all points, because the area is positive for every $k$. Second, for every $\varepsilon>0$ there is a $K$ such that for all $k\ge K$ and all levels $n$ at once, fewer than $\varepsilon\cdot4^n$ of the $4^n$ cells of level $n$ are bubbles for $2^k$ colours.

Uriel then proved Lemma \ref{reach} in Lean for every $\varphi\ne0$, with $R=26$, $r=70$ and $c_0=4^{-66}$. For $M\le m$ a bounded construction takes the place of the compactness in Step 5. The same work improves the constant in Proposition \ref{escape} to $c=1/(5\cdot4^{64})$.

\subsubsection*{A rate, far from the truth}
Lean also has an explicit bound on the speed (Uriel). Let $p_k$ be the area covered by the bubbles for $2^{k+1}$ colours, and let $E_0=1$ and $E_{h+1}=2^{E_h}$. Then
\[
p_k\le\Bigl(1-\frac1{10\cdot4^{64}}\Bigr)^{j}\qquad\text{for all }k\ge E_{2j+3}.
\]
The proof gives a sharper sequence of thresholds in place of $E_{2j+3}$, but these too grow like a power tower. The reason is the time at which half of the bubbles have been found. The proof bounds it by the number of states modulo $2^{k+1}$, which is very wasteful. So the bound shows that a rate can be computed and says little about its size.

\subsubsection*{A power of $k$}
The waiting time can be bounded far better. In this part $\mu_k$ is the area covered by the bubbles for $2^k$ colours, and $|\varphi_n|=2^{-v_n}$ for the cell of level $n$ around a random point. So $\mu_k$ is the probability that $v_n\ge k$ for some $n$.

\begin{theorem}\label{power}\mk{\textbf{Lean}; also by hand, finite check}
Let $b=2$ and start from a blank page. There are $C,\delta>0$ with $\mu_k\le C\,k^{-\delta}$ for all $k\ge1$. One can take $C=2$ and $\delta=1.37\cdot10^{-42}$.
\end{theorem}

The argument is Uriel's. It needs a \emph{floor}, which Uriel proved later and in Lean under the name \texttt{FloorBound.floorAt}. With $m$ and $M$ as above for $R=26$ and $c=1/(5\cdot4^{64})$ it says: if $64\cdot2^{-h}\le\max(m,M)$, then with probability at least $c$ all later states have size at least $2^{-h}$. Claude shortened the argument, and Gemini found a mistake in the shorter version and repaired it. Gemini also has a second proof, with another kind of trials, which we have not checked. Uriel has since proved the theorem in Lean with these constants, both with the stopping time of Step 6 and with fixed blocks of eight levels in its place. Claude, at the same time and separately, proved the local facts of Steps 1 to 5 in Lean in another way. With the fixed blocks they give $\delta=7.5\cdot10^{-42}$ for $C=3$.

\begin{lemma}\label{halfstep}\mk{\textbf{Lean}; also by hand, finite check}
$\tau(x,y)=\varepsilon(x)/\bigl(1+\varepsilon(x)\,\tau(y,\sqrt x)\bigr)$. The coefficient of $\tau$ at $\lambda^p\mu^q$, $p\ge1$, has at most $2^{2p+q-2+pq/2}$ in the denominator.
\end{lemma}

\begin{proof}
The first equation determines a series $\sigma$ in place of $\tau$, degree by degree. Inserting it into itself once gives \eqref{tau} for $\sigma$, so $\sigma=\tau$. For the second claim use induction on the degree. The coefficient of $(\sqrt x-1)^k$ at $\lambda^i$ has at most $2^{2i-k}$ in the denominator. So the one of $G=\tau(y,\sqrt x)$ at $\lambda^i\mu^j$, $j\ge1$, has at most $2^{\kappa}$ with $\kappa=2j+k-2+\frac{jk}2+2i-k\le2i+2j-2+\frac{ij}2$, because $k\le i$. The coefficient of $\varepsilon^{n+1}$ at $\lambda^{i'}$, $i'\ge n+1$, has at most $2^{2i'-2n-2}$. In a product of $n$ such coefficients, with indices $(i_r,j_r)$ that add up to $(i,q)$, the exponents add up to at most $2i+2q-2n+\frac{iq}2$, because $\sum i_rj_r\le iq$. Now $\tau=\sum_n(-1)^n\varepsilon^{n+1}G^n$. For $n=0$ the claim follows from the bound for $\varepsilon$, including the term of degree one. For $n\ge1$ the induction uses only degrees $j_r+k\le q+i\le p+q-2$ in $\tau$, since $i\le p-n-1$. In a product with $n\ge1$ we have $i'+i=p$ and $i'\ge n+1$, and the exponents add up to at most
\[
2p+2q-4n-2+\tfrac{(p-n-1)q}2=\Bigl(2p+q-2+\tfrac{pq}2\Bigr)-4n-\tfrac{(n-1)q}2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem \ref{power}]
All coefficients are scaled, and $v$ of a coefficient is the exponent of $2$ in it. For an index put $d(a,c)=\max(0,\max(a,c)-3)$.

\emph{Step 1: drift.} If the entry of $T_{e,f}$ from input $(i,l)$ to output $(a,c)$ is divisible by $2^t$ and not by $2^{t+1}$, then
\[
d(a,c)\le\max(0,d(i,l)-1)+t .
\]
Let $n=\max(a,c)\ge4$. In one variable $J_e\lambda^i=x^{1+e}(2+\lambda)^{i-1}\lambda^{i-1}$ for $i\ge1$, and $J_e1=e$. So $J_e$ has no entry from $i$ to $a>0$ unless $1\le i\le a+1$. For $i\le a$ the entry is divisible by $2^{a-2}$: for $i=a$ this is a factor of $(2+\lambda)^{a-1}$ at $\lambda$, and for $i<a$ the scaling gives $2^{a-1}$. In the same way $F\mapsto x^eF(x^2)$ has entries divisible by $2^a$ for $a\ge3$. All these entries are integral. The scaled coefficient of $\tau$ with indices $(p,q)$ is divisible by $2^{\max(0,p-3)+\max(0,q-3)}$, as noted in the proof of Lemma \ref{reach}. Now take the three terms of $T_{e,f}$. In $J^y_fJ^x_e$, in the direction of the larger output index, either the input index is larger by one, or $t\ge n-2$. In the second term $t\ge n$. The third is the product of $\tau$ with $y^f(J^x_e\varphi)(x,y^2)$. Let $(a',c')$ be the index taken from the second factor. Then $a'<a$, because $\tau$ is divisible by $\lambda$, and the scaling gives the factor $2^{(a-a')a'+(c-c')c'}$. If $n=a$, this is at least $2^{a-1}$ for $a'\ge1$, and for $a'=0$ the coefficient of $\tau$ is divisible by $2^{a-3}$. If $n=c$, it is at least $2^{c-1}$ for $1\le c'<c$, for $c'=0$ the coefficient of $\tau$ is divisible by $2^{c-3}$, and for $c'=c$ the substitution gives $2^c$.

\emph{Step 2: a potential.} Let $S_n$ be the maximum of $0$ and of $d(a,c)-(u-v_n)$ over the nonzero coefficients of $\varphi_n$, where $u$ is the $v$ of the coefficient at $(a,c)$. Step 1 gives
\begin{equation}\label{potential}
S_{n+1}\le\max(0,S_n-1)+(v_{n+1}-v_n).
\end{equation}
At the start $\varphi_0=1+\tau$, so $v_0=S_0=0$. If $S_n=0$, all coefficients of full size have both indices at most $3$.

\emph{Step 3: locking.} Let $S_n=0$ and consider $2^{-v_n}\varphi_n$ modulo $2$. It is a vector on the square $0\le a,c\le3$, and by Step 1 one level maps the square to itself modulo $2$. The sum of the coefficients at $(2,2),(2,3),(3,2),(3,3)$ is conserved modulo $2$; it is the only such sum. If it is odd, call the path \emph{locked} at $n$. Then $v$ never changes again, and by \eqref{potential} $S$ stays $0$. If it is even, the address $(0,0),(0,0),(1,0),(0,1),(0,1),(1,1),(0,0),(1,0)$ sends the vector to $0$ modulo $2$, so $v$ rises within $8$ levels. This is a finite check on $16$ unit vectors. (Without $S_n=0$ the parity of these four coefficients says nothing; Gemini has an example, drawn by the rule.)

\emph{Step 4: bounds.} $\mathbf P$ and $\mathbf R$ have integral coefficients. By Lemma \ref{halfstep} the scaled coefficient of $\varphi_n=\mathbf P+\tau\mathbf R$ at $(a,c)$, $a\ge1$, therefore has
\[
u\ge\tbinom a2+\tbinom c2-2a-c+2-\tfrac{ac}2\ge\tfrac18(3j^2-26j+7),\qquad j=\max(a,c)\ge4,
\]
and $u\ge\binom c2$ for $a=0$. So a coefficient with $u=v_n$ has indices at most $N_n=\lfloor\frac13(13+\sqrt{148+24v_n})\rfloor$, and $S_n\le\frac13(4+\sqrt{148+24v_n})$; beyond $N_n$ the bound on $u$ grows faster than $j$, so smaller coefficients give nothing larger. The constant term of $\varphi_n$ is the integer $P\ge1$, and $P\le2^{n^2+n}$ (in \textbf{Lean}). So $v_n\le n^2+n$. With $H_n=N_n+6$ this gives $S_n\le6n$ and $H_n+1\le16n$ for $n\ge1$.

\emph{Step 5: the floor.} Let a coefficient of size $2^{-v_n}$ have larger index $j\le N_n$. If $j\le26$, then $m\ge2^{-v_n}$. Otherwise it lies on a line with number $j$, whose coefficients have size at most $2^jM$. So $\max(m,M)\ge2^{-v_n-N_n}$, and the floor says: from every prefix, with probability at least $c$, $v$ never exceeds $v_n+H_n$.

\emph{Step 6: the waiting time.} Take a prefix of length $n\ge1$ that is not locked. Let $\sigma$ be the first level at which the path is locked or $v$ exceeds $v_n+H_n$. Summing \eqref{potential} up to level $\sigma-2$, which leaves out the last rise, we find at most $S_n+H_n+1$ levels before $\sigma$ with $S>0$. Divide the levels with $S=0$ into trials: a trial lasts $8$ levels, or until $v$ rises. By Step 3 a trial that starts before $\sigma$ ends in a rise with probability at least $4^{-8}$, whatever happened before. There are at most $H_n+1$ rises up to $\sigma$, so the expected number of trials is at most $4^8(H_n+1)$; to avoid infinite times, argue first for $\min(\sigma,T)$ and let $T\to\infty$. Hence the expected value of $\sigma-n$ is at most
\[
S_n+H_n+1+8\cdot4^8(H_n+1)\le Bn,\qquad B=8\,388\,630 .
\]
Let $A=1+2B/c$, an integer. By Markov's inequality $\sigma>An$ has probability at most $\frac c2$. So by Step 5, with probability at least $\frac c2$, we have $\sigma\le An$ and $v$ never exceeds $v_n+H_n$. Then the path is locked at level $\sigma$.

\emph{Step 7: conclusion.} By induction the path is not locked by level $A^r$ with probability at most $(1-\frac c2)^r$. If it is locked at a level $n\le A^r$, then $v$ never exceeds $n^2+n\le2A^{2r}$, and for $r\ge1$ this is strict. So $\mu_k\le(1-\frac c2)^r$ whenever $2A^{2r}\le k$. Write $u=1-c/2$ and $\delta_*=-\log u/(2\log A)\approx1.37365\cdot10^{-42}$. For $k\ge2A^2$ take $r=\lfloor\log(k/2)/(2\log A)\rfloor$. Then
\[
 \mu_k\le u^r\le u^{-1}(k/2)^{-\delta_*}<2k^{-\delta_*},
\]
since $2^{\delta_*}/u<2$. For $1\le k<2A^2$, the same inequality follows from $\mu_k\le1$ and $(2A^2)^{\delta_*}=2^{\delta_*}/u<2$. Finally $\delta_*\ge c/(4\log A)>1.37\cdot10^{-42}$, using $\log A<107$, so the printed exponent follows.
\end{proof}

The exponent is absurdly small, and almost all of that comes from $c$. But no choice of constants turns this argument into more than a power of $k$, because the waiting time in Step 6 is compared with $n$. To get more one has to know how much $v$ can rise in a single level.

\begin{corollary}\label{stretched}\mk{\textbf{Lean}; also by hand; conditional}
Suppose that there is a $J$ such that on the blank page $v$ never rises by more than $J$ in one level. Then $\mu_k\le C\,e^{-\alpha\sqrt k}$ for some $C,\alpha>0$.
\end{corollary}

\begin{proof}
Let $K_0=1$ and $K_{r+1}=K_r+J+\lceil9\sqrt{K_r+J}\,\rceil+6$. At the first level with $v\ge K_r$ we have $v<K_r+J$ by assumption, and $N\le9\sqrt{v+1}$. By Step 5 $v$ then stays below $K_{r+1}$ with probability at least $c$. So $\mu_{K_r}\le(1-c)^r$, and $K_r$ grows like $r^2$.
\end{proof}

Gemini asked for such a $J$. For doodles there is none: Gemini has examples with arbitrarily large rises. On the blank page $J=1$ will do, and then more is true.

\begin{theorem}[Uriel]\label{unit}\mk{\textbf{Lean}; also by hand, finite check}
Let $b=2$ and start from a blank page.
\begin{enumerate}
\item[(a)] $v$ never rises by more than $1$ in one level.
\item[(b)] The share of the bubbles for $2^k$ colours falls exponentially in $k$: with $q=1-\frac1{10\cdot4^{64}}$ and $L=178\,257\,920$ we have $\mu_k\le q^{\lfloor(k-7)/L\rfloor}$ for all $k\ge7$.
\end{enumerate}
\end{theorem}

The argument from (a) to (b) below follows Uriel's Lean proof (\texttt{R18.unitExponential}). The proof of (a) below is Uriel's too, except for Step 1.

\begin{proof}[Proof of (a)]
Call a level \emph{flat} if $v$ does not change and a \emph{rise} if $v$ goes up by $1$. Suppose that somewhere $v$ goes up by $2$ or more, and look at the first time. Write $x$ for the scaled coefficients of $2^{-v_n}\varphi_n$, so that some coefficient is odd.

\emph{Step 1: a table of divisibility.} Let $r=\max(a,c)$. Before the first larger rise, $x_{ac}$ is divisible by $2^{q(a,c)}$, where $q=r+1$ for $r\ge6$, and for $r\le5$ (rows $a$, columns $c$)
\[
q=\begin{pmatrix}0&0&0&2&4&6\\0&0&0&2&3&6\\0&0&0&1&3&4\\0&0&1&2&4&5\\2&2&3&4&5&6\\3&3&4&6&6&6\end{pmatrix}.
\]
This holds for $1+\tau$, and a flat level or a rise preserves it. For $r\le6$ that is a finite check on the matrices of the four operators $T_d$, $d=2e+f$, modulo $2^8$: such an output uses only inputs with index at most $7$, and those with index $7$ are divisible by $2^8$. On a rise the extra factor $2$ comes from the fact that all coefficients with $q=0$ are even after $T_d$. For $r\ge7$ we show that $T_dx$ is divisible by $2^{r+2}$. First, $\tau$ itself has this property, and for $r=6$ it is divisible by $2^3$: for $r\ge12$ by Lemma \ref{halfstep}, and for $6\le r\le11$ by its exact values. Now take the two terms of $T_d$ without $\tau$, in the direction in which the output has index $r$. An input index $r+1$ brings $2^{r+2}$. Input index $r$ brings $2^{r+1}$, and the entry a factor $2^{r-2}$. Input index $r-1$ brings at least $2^7$ and the scaling $2^{r-1}$. For a smaller index the scaling alone brings $2^{2r-3}$. In the term with $\tau$ let $i+j=r$, with $j$ from $\tau$ and $i$ from the other factor. If $i$ or $j$ is $0$, the other one has index $r$, and the bounds just given suffice. Otherwise the scaling brings $2^{ij}$. This is enough if $i,j\ge2$. If $i$ or $j$ is $1$, then $ij=r-1$, and the factor with index $r-1\ge6$ brings at least $2^3$.

\emph{Step 2: what is left is finite.} Keep the $30$ coordinates with $q\le5$. All omitted coordinates vanish modulo $64$. For the retained vector $x$ known modulo $32$, allow every lift $x+32\eta$ modulo $64$, with $\eta\in\{0,1\}^{30}$, before applying $T_d$ and dividing by $2$ on a rise. The scaled operators have integral entries, so the omitted inputs contribute zero modulo $64$. After division every possible successor is therefore retained modulo $32$. The first two levels are flat for every address. So before the larger rise there is a last flat level, a level before that one, and between the flat level and the larger rise a run of $k\ge0$ rises.

\emph{Step 3: parities.} Let $\alpha$ be the vector of parities of the eleven coefficients with $q=0$. For two consecutive digits the table gives linear relations modulo $2$ between $\alpha$ before a level and $\alpha$ after it. Going back from the larger rise they leave only $8$ of the $2047$ possible vectors $\alpha$ for all states of the run.

\emph{Step 4: an invariant.} Consider the triples $(\alpha,d,\beta)$: the parities before a level of the run, its digit, and the parities of $\frac12T_dx$, with $\beta=0$ for the larger rise. To twelve triples with $\beta\ne0$ Uriel attaches linear equations modulo $32$ for $x$. Two finite checks then finish the proof. After any level and a flat level, every triple that is possible is one of the twelve, and $x$ satisfies its equations ($1728$ cases). If a triple of the list occurs with its equations, every possible next triple is on the list, again with its equations ($144$ cases). Here each coefficient is taken modulo $64$ with all possibilities for the new binary digit. So all triples of the run are among the twelve. None of these has $\beta=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of (b)]
Use the potential $S$ of Theorem \ref{power}. Since $S_0=v_0=0$, part (a) and \eqref{potential} give $S_n\le1$ and $v_n\le n$ by induction. A coefficient of full size thus has both indices at most $4$. Fix a prefix of length $n$ with $n+7\le k$, and put $h=v_n+6$. A coefficient of full size lies in the square of radius $26$, so the floor estimate of Theorem \ref{power} applies with $64\cdot2^{-h}=2^{-v_n}$. Conditionally on this prefix, the event $F$ that $v$ stays at most $h$ has probability at least $c=1/(5\cdot4^{64})$. It excludes the event $E$ of reaching $v\ge k$, whose probability on the whole page is $\mu_k$.

Call a prefix undecided if it admits continuations to both events. This status, $v$ and $S$ depend only on the digits seen so far. Once a prefix ceases to be undecided, none of its extensions can be undecided for this fixed pair of events. While $v\le h$ give it rank $S+2(h+1-v)$, and use rank zero once $v>h$. Initially the rank is at most $15$. It never increases by \eqref{potential}. If $S=1$ it decreases at the next step. If $S=0$ and both events remain possible, the path cannot be locked, since a lock precludes reaching $k$. By Step~3 of Theorem \ref{power} one word of length eight forces a rise and hence a rank decrease.

Weight each undecided prefix by its conditional probability times $2$ to the power of its rank. In a block of eight levels at least one of the $4^8$ equally likely words halves this weight relative to an unchanged rank, or leaves the undecided set. Hence the total weight is multiplied by at most $1-1/131072$. After $170\cdot131072$ blocks, that is $L=178\,257\,920$ levels, the undecided probability is at most
\[
 2^{15}(1-1/131072)^{170\cdot131072}
 \le 2^{15-170}\le c/2,
\]
since $(1-1/N)^N\le e^{-1}<1/2$ for $N>1$.

Thus prefixes at the end of these $L$ levels on which $E$ is impossible have conditional mass at least $c/2$ by the lower bound for $F$. If the conditional probability of $E$ at every other ending prefix is at most $D$, it is at most $(1-c/2)D$ at the starting prefix. Put $M=\lfloor(k-7)/L\rfloor$. At depth $ML$ use the trivial bound $D=1$. Work backwards over intervals starting at $jL$ for $j=M-1,\ldots,0$. At each start $jL+7\le ML+7\le k$, so the argument applies with the threshold $h$ chosen afresh for that prefix. This gives $\mu_k\le(1-c/2)^M$. For $M=0$ the trivial bound suffices.
\end{proof}

Claude formalized the theorem in \texttt{38-unit-jump}. The two statements are \texttt{UnitStep.unitJump} and \texttt{UnitStep.printed}. The Lean proof follows the steps above. The values of $\tau$ are proved from the equation of Lemma \ref{halfstep}, and Uriel's certificate is checked with an explicit list of multipliers for every implication. Step 1 is given here in the form that Claude found for Lean. Uriel's table grows quadratically from $r=12$ on, and that estimate is not needed. Before that, Claude had confirmed the finite part in another way, with programs that share no code with Uriel's. Take all sets of states modulo $32$ that the table allows after one level of any kind and a flat one, and apply all rises again and again. Each set is a lattice, and every loss of precision only makes it larger. The list closes after six rises with $159\,260$ sets, and none of them contains a state with a larger rise.

The ideas came from all three systems. Uriel had shown that a larger rise needs at least six rises just before it, and Claude one more, with a contradiction of the same form each time. Gemini suggested that the high coefficients which move into the small square should be cut off by their quadratic divisibility, and looked for an invariant along the run. Before that the evidence came from searches, which hardly ever met a long run of rises and so said little.

The exponent in (b) is again absurdly small. It proves the form of the law and not its rate.

\begin{remark}
The first proof uses compactness three times. The second uses none. It gives a number for $c$, and with Theorem \ref{unit} exponential decay. The numbers suggest that the share is close to $0.8553\cdot2^{-(k-2)}$. For $b=6,10,\dots$ a shorter proof works (Theorem \ref{allcuts}). An earlier observation already pointed that way. The fifteen sums $X^iY^jP$ with $i,j\le2$ and $X^iY^jR$ with $i\le1$, $j\le2$ are closed modulo $2$, and for digits $0$ and $1$ their matrices are the same for $b=2,6,10,14$ (Gemini). The larger digits only help: for $b=6,10,14$ all but $16$ of the $2^{15}$ states are sent to $0$ with a chance between $\frac{b-2}{4(b-1)}$ and $\frac{3b-2}{4(b-1)}$, while for $b=2$ there are $256$ exceptions and the chance lies between $\frac14$ and $\frac34$. 
\end{remark}

\subsection{How fragile the outcome is}\label{sec:fragile}
Take again $b=2$, $m=8$ and a blank page. A point is a sequence of binary digits, one for each halving: the first says left or right, the second upper or lower, and so on. Almost every point has one of two outcomes: it lies in a bubble, or in no bubble and in none ever after. How easily does the outcome change?

\begin{proposition}[Gemini]\label{fragile}\mk{\textbf{Lean}; also computed}
Flip every digit of a random point independently with probability $\varepsilon$, and let $D(\varepsilon)$ be the probability that exactly one of the two points lies in a bubble.
\begin{enumerate}
\item[(a)] $D$ is a rational function without poles on $[0,1]$, with $D(0)=0$, $D(\frac12)=\frac{391}{800}$ and $D(1)=\frac{11}{20}$.
\item[(b)] The expected number of digits whose flip alone changes the outcome is $D'(0)=\frac{5903}{240}=24.5958\ldots$. For the first six digits the probabilities are $\frac{11}{30},\frac{13}{30},\frac7{16},\frac{13}{30},\frac{13}{30},\frac{11}{24}$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem \ref{exception} the sums of order at most $2$ modulo $2$ decide the outcome. On the blank page $726$ states occur. Identify the white states of the first kind of Corollary \ref{twokinds} with each other, the white states of the second kind with each other, and then all states with the same future. This leaves $78$ classes (Gemini), two of them settled for ever, and from each of the others at most three levels lead to a settled one along suitable digits. So almost every point settles. The two points move through pairs of classes, and a pair stops when both points have settled. Each of the two points is by itself a random point, so for every $\varepsilon$ in $[0,1]$ almost every pair stops. Hence $D(\varepsilon)$ solves a finite linear system that is regular on $[0,1]$ and whose entries are polynomials in $\varepsilon$, which makes it rational without poles there.

With $\varepsilon=\frac12$ the second point is independent of the first, and $D=2\cdot\frac{17}{40}\cdot\frac{23}{40}$. At $\varepsilon=1$ and $\varepsilon=0$ the systems have solutions with denominators dividing $120$, one value for each of the $78^2$ pairs of classes. The first gives $D(1)$. The second gives, for each class, the chance $f$ that the outcome changes if one of the next two digits is flipped. Differentiate the system at $\varepsilon=0$, at pairs of equal classes, where $D$ is $0$. The derivative at a class that has not settled is its average over the four parts plus the two values of $f$. This system has one solution, with denominators dividing $240$. The same system describes the sum over all digits of the probability that flipping this digit alone changes the outcome.
\end{proof}

The proposition is \texttt{Frag.fragile\_a} and \texttt{Frag.fragile\_b} in the folder \texttt{42-fragility} (Claude), for the limits of the corresponding shares of cells at level $n$. Gemini first solved the systems exactly, and later wrote the solutions out in whole numbers. Claude confirmed these, and Lean checks a version of them with one row for each level. Our program \texttt{verify\_fragile.py} starts again from the rule and agrees to at least eight decimals.

\begin{figure}[t]
\centering
\includegraphics[width=0.64\textwidth]{figures/plate_fragile.png}
\caption{The function $D(\varepsilon)$ of Proposition \ref{fragile}: the chance that the outcome changes when every binary digit of a random point is flipped with probability $\varepsilon$.}
\label{fig:fragile}
\end{figure}

If each digit is flipped with a chance of one in a hundred, $17\,\%$ of all points already change their outcome (Figure \ref{fig:fragile}). Flipping every digit reflects the point in the centre of the page. Since $\frac{11}{20}>\frac{391}{800}$, a point and its mirror image in the centre disagree more often than two unrelated points do.

\subsection{The other cuts: $b=6,10,14,\dots$}\label{sec:allcuts}
Let $b\equiv2\pmod4$ and $b\ge6$. Here the share of the bubbles tends to $0$ as well, and the proof is shorter than for halving. For $b=2$ two series of one variable die, $1$ and $1/x$, and this cost most of the work in Lemma \ref{reach}. For $b\ge6$ the digits $2$ and $3$ are there too, and no series dies. As before, $\mu_k$ is the area of the bubbles for $2^k$ colours and $|\varphi_n|=2^{-v_n}$.

\begin{theorem}[Gemini]\label{allcuts}\mk{\textbf{Lean}; finite levels. Limits by hand}
Let $b\equiv2\pmod4$, $b\ge6$, and $c=b^{-51}$.
\begin{enumerate}
\item[(a)] For every $\varphi\ne0$ in $\mathcal F$, with probability at least $c$, all $\varphi_n$ have size at least $\frac18|\varphi|$.
\item[(b)] On the blank page $\mu_k\le2k^{-\delta}$ for all $k\ge1$, with some $\delta>0$ that depends on $b$; Step 8 gives a formula. In particular $\mu_k\to0$.
\item[(c)] If on the blank page $v$ never rises by more than $J\ge1$ in one level, then $\mu_k\le(1-c)^{\lfloor k/(J+4)\rfloor}$.
\end{enumerate}
\end{theorem}

The theorem, the plan and most of the proof are Gemini's. Claude checked the first version and closed two gaps: a bound on $\tau$ for every $b$, and what happens to a line beyond its cut-off in Step 3. Uriel then refereed the written proof. It corrected a statement about the number of levels in Step 3 and supplied the argument for the parity in Step 6 and the constants in Step 8. It also replaced the bound on $\tau$, which had needed a computation, by the stronger \eqref{taub} with a proof. In that version the loss in (a) was $2^{t+4}$ with $t=v_2(b-2)$, and $c$ depended on $t$ too. When Claude wrote the proof in Lean, a filter with the digit $2$ made $t$ disappear; Steps 5 to 7 below follow that version.

The Lean proof gives finite-level bounds for every such $b$. Steps 1 and 2 are Uriel's (folder \texttt{46-all-cuts}), the rest is Claude's (\texttt{47-escape-all-cuts}). Parts (b) and (c) are stated there for the bubbles among the $b^{2n}$ cells of any level $n$, without limits or measures. The script \texttt{verify\_all\_cuts.py} does the finite checks of the first version, and \texttt{wide\_check.py} in \texttt{47-escape-all-cuts/tables} writes the tables that Lean checks for the new Step 6.

\emph{Passage to the limit, by hand.} On independent uniform digit pairs let $E_n$ be the event that the lower bound in (a) holds through step $n$. The finite count gives $\Pr(E_n)\ge c$ for every $n$. As $E_{n+1}\subseteq E_n$, continuity from above gives $\Pr(\bigcap_n E_n)\ge c$. For (b) and (c), fix $k$ and let $U_n$ be the union of level-$n$ bubble cells, taken half open. Its area is their count divided by $b^{2n}$. Every child of a bubble is a bubble, so $U_n\subseteq U_{n+1}$. The union over $n$ accounts for the bubble area up to grid lines, a countable union of null sets. Continuity from below gives $\mu_k=\lim_n\operatorname{area}(U_n)$. Thus the uniform bounds pass to area. In (c) the same $J$ must work at every depth. No such bound on the jumps is assumed in (b).

\begin{proof}
\emph{Step 1: the series.} Put $\kappa(x)=\frac1{x-1}-\frac1{x^b-1}$ and $S_eF(x)=x^eF(x^b)$, and for $0\le e<b$
\[
J_eF(x)=x^e\kappa(x)F(x^b)-F(1)\Bigl(\frac1{x-1}-\frac{x^e}{x^b-1}\Bigr).
\]
Then $Q=S^x_e\mathbf R+J^x_e\mathbf P$, $\mathbf R'=S^y_fQ$ and $\mathbf P'=S^y_fS^x_e\mathbf P+J^y_fQ$. Let $\varepsilon(x)=1/\kappa(x^{1/b})$ and let $\tau$ be the only series with $\tau=\varepsilon(x)/\bigl(1+\varepsilon(x)\,\tau(y,x^{1/b})\bigr)$. Used twice, this equation gives $1/\tau(x^b,y^b)=\kappa(x)+1/(\kappa(y)+\tau(x,y))$. As in Lemma \ref{series} it follows that $\varphi=\mathbf P+\tau\mathbf R$ has $\varphi'=T_{e,f}\varphi$ with $T_{e,f}=J^y_fJ^x_e+S^y_fS^x_e+\tau\,S^y_fJ^x_e$, and that $P=\varphi(1,1)$.

The sizes are those for $b=2$. Since $b/2$ is odd, $\binom{1/b}k$ has the same power of $2$ in the denominator as $\binom{1/2}k$, at most $2^{2k-1}$. So the $k$th coefficient of $(x^{1/b}-1)^i$ has at most $2^{2k-i}$. With $g=\frac b{b-1}$, which is divisible by $2$ exactly once, and $w=\sum_{r\ge2}\binom{1/b}r\lambda^{r-1}$,
\[
\varepsilon=\frac\lambda{b-1}+\lambda\,\frac{g^2w}{1-gw}.
\]
A term of degree $m\ge2$ with $n\ge1$ factors $w$ has the factor $2^{n+1}$ and a denominator of at most $2^{2(m-1)+n}$. So the $m$th coefficient of $\varepsilon$ has at most $2^{2m-3}$ in the denominator. Only these bounds enter the proofs of Lemma \ref{sizes}(b) and Lemma \ref{halfstep}. Hence $|\tau|\le1$ and $|T_{e,f}|\le1$, and the coefficient of $\tau$ at $\lambda^p\mu^q$ has at most $2^{2p+q-2+pq/2}$ in the denominator.

\emph{The dependence on $b$.} If $b'\equiv b\pmod{2^{j+1}}$, then the scaled coefficients of $\tau$ for $b$ and for $b'$ agree modulo $2^j$. Indeed $\binom{1/b}k=\prod_{r<k}(1-rb)/(b^kk!)$. So the change from $b$ to $b'$ multiplies every product in the estimates above by a factor $\equiv1\pmod{2^j}$, and moves the right side of \eqref{tau}, with $b$th roots in place of square roots, by at most $2^{-j}$ on the unit ball. (The estimates hold for each product separately, so nothing depends on cancellation.) That right side contracts distances by the factor $\frac14$, so its fixed point moves by at most $2^{-j}$.

\emph{A gain in both directions.} For all $p,q\ge0$
\begin{equation}\label{taub}\tag{T}
\text{the scaled coefficient $\tau_{pq}$ is divisible by }2^{\max(0,p-3)+\max(0,q-3)} .
\end{equation}
This is due to Uriel, with the following proof and in Lean. Say that a coefficient \emph{costs} at most $n$ if it has at most $2^n$ in the denominator. Put $c(n)=\binom n2-\max(0,n-3)$; we show that the coefficient of $\tau$ at $\lambda^p\mu^q$ costs at most $c(p)+c(q)$. The differences $c(n+1)-c(n)$ are $0,1,2,2,3,4,5,\dots$ and never decrease, so $c(m)+c(n)\le c(m+n)$. By the above the $n$th coefficient of $\varepsilon$ costs at most $c(n)$, because $2n-3\le c(n)$ for $n\ge2$. Moreover, for $p\ge2$ and $1\le i\le k$,
\[
c(p+k)-c(p)\ge\tbinom k2+k\ge c(i)+2k-i .
\]
Use the equation of $\tau$ twice, and write $\varepsilon'$ for $\varepsilon(y)$. Then
\[
\tau=\varepsilon-\varepsilon'\bigl(\varepsilon\,\tau+(\tau-\varepsilon)\,\tau(x^{1/b},y^{1/b})\bigr),
\]
and $\tau-\varepsilon$ has only terms $\lambda^p\mu^s$ with $p\ge2$ and $s\ge1$. Now use induction on the total degree. For $\varepsilon$ and $\varepsilon'\varepsilon\tau$ the claim follows at once. In the last product take the degrees $(p,s)$ from $\tau-\varepsilon$, $l\ge1$ from $\varepsilon'$, and $(k,m)$ from a term $(x^{1/b}-1)^i(y^{1/b}-1)^j$ of the last factor. The first two cost at most $c(p)+c(s+l)$, with $p\ge2$ and $s+l\ge2$, and the third at most $c(i)+2k-i+c(j)+2m-j$. By the last inequality, used in both directions, the product costs at most $c(p+k)+c(s+l+m)$.

\emph{Step 2: the entries.} Write $J_e[a,k]$ for the scaled coefficient of $J_eb_k$ at $b_a$, in the same way $S_e[a,k]$, and $G=(1+\lambda)^b-1$. Then $S_e\lambda^k=(1+\lambda)^eG^k$, $J_e\lambda^k=(1+\lambda)^e\bigl(\frac G\lambda-1\bigr)G^{k-1}$ for $k\ge1$, and $J_e1=\frac{(1+\lambda)^e-1}\lambda$. Therefore:
\begin{enumerate}
\item[(i)] $J_e[a,k]=0$ for $k>a+1$, and $J_e[a,a+1]=(b-1)(b/2)^a$ is odd and does not depend on $e$.
\item[(ii)] Let $a\ge3$ and $k\le a$. Then $2^{a-2}$ divides $J_e[a,k]$, for $k<a$ even $2^{a-1}$ does, and $2^a$ divides $S_e[a,k]$.
\item[(iii)] Modulo $2$ the row $J_e[2,\cdot]$ is $(0,0,1,1,0,\dots)$.
\item[(iv)] $J_1F-J_0F=\lambda J_0F+F(1)$ and $S_1F-S_0F=\lambda S_0F$.
\end{enumerate}
For (ii) the scaling alone contributes $2^{\binom a2-\binom k2}$, at least $2^{a-1}$ for $k=a-1$ and $2^{2a-3}$ for $k\le a-2$. The coefficient of $(1+\lambda)^eG^{a-1}$ at $\lambda^a$ is $eb^{a-1}+(a-1)b^{a-2}\binom b2$, which is divisible by $2^{a-2}$. This gives the cases $k=a$ for $J_e$ and $k=a-1$ for $S_e$, and $S_e[a,a]=b^a$. In (iii) the entry $[2,2]$ is $\equiv\binom b2$, hence odd, and those at $k=0,1$ are even by the scaling.

So everything in Step 1 of the proof of Lemma \ref{reach} holds for $b$, by \eqref{taub} with $\Lambda(3)=6$: for every $|\psi|\le1$ and $n\ge11$
\begin{equation}\label{shellb}\tag{L}
\Pi_nT_{e,f}\psi\equiv u_n\,A\,\Pi_{n+1}\psi\pmod8,\qquad u_n=(b-1)(b/2)^n,
\end{equation}
where $A$ is the operator $J$ along the line and both sides are cut off as there.

\emph{Step 3: down a line.} Let $|\varphi|=1$. We show that with probability at least $b^{-3}$ there is, after some number $t_1$ of levels, a coefficient of size at least $\frac12$ with both indices at most $13$. Whether we stop at a level depends only on $\varphi$ and the digits read so far, so the later digits are still independent and uniform. If $\varphi$ itself has an odd one there, nothing is to be done. Otherwise some line with number $N\ge14$ has an odd coefficient. Let $s$ be the vector of its scaled coefficients. As long as the new number is at least $11$, each level replaces $s$ by an odd multiple of $J_es$ modulo $8$, by \eqref{shellb}. Cutting off does no harm. The kept coefficients do not use the others, and a coefficient that is dropped only reads coefficients beyond the old cut-off, which are $0$, and others with a factor $8$, by (ii).

Let $\Sigma(s)=\sum_{k\ge2}s_k$. By (i)--(iii) $\Sigma(J_es)\equiv\Sigma(s)\pmod2$. If $\Sigma(s)$ is odd, the line has an odd coefficient when it arrives at the number $13$. Let $\Sigma(s)$ be even. By (i) and (ii) every digit lowers the largest index $m$ of an odd coefficient by one, as long as $m\ge4$. If the line arrives at $13$ before $m\le3$, we are done. Otherwise its number is still at least $14$ when the odd coefficients have indices at most $3$. As $\Sigma$ is even, $(s_0,s_1,s_2,s_3)$ modulo $2$ is one of seven vectors. For each of them take the two words of three digits
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\toprule
$0100$ & $0111$ & $1000$ & $1100$ & $0011$ & $1011$ & $1111$\\
\midrule
$001,\ 201$ & $000,\ 101$ & $000,\ 201$ & $001,\ 301$ & $001,\ 021$ & $001,\ 021$ & $000,\ 101$\\
\bottomrule
\end{tabular}
\end{center}
of digits along the line, and let $J_w,J_{w'}$ be their operators. Applied to the vector of zeros and ones itself, both give only even coefficients, and their two values of $\Sigma$ differ by $2$ modulo $4$. This is a finite check: the entries modulo $4$ that occur depend only on $b$ modulo $16$. The rest of $s$ is $2s'$ with an integral $s'$, and $\Sigma(J_w2s')\equiv2\Sigma(s')\equiv\Sigma(J_{w'}2s')\pmod4$. So both words make $s$ even, and for one of them half of the result has an odd $\Sigma$. That half is known modulo $4$, so its $\Sigma$ stays odd on the way down. The line, now at a number of at least $11$, goes on until its number is at most $13$, and there it has a coefficient of size $\frac12$. (Which pair is needed can depend on the digits before. So a line may arrive at $11$, $12$ or $13$.)

\emph{Step 4: to the constant term.} The first part of the proof of the corner lemma uses only (i), (iv) and $\lambda\mid\tau$. So there is a word $u$ of $13$ digit pairs from $\{0,1\}^2$ such that $\psi=T_u\varphi_{t_1}$, where $t_1$ is the level of Step 3, has $|\psi_{00}|\ge\frac12|\varphi|$, and hence $|\psi|\le2|\psi_{00}|$.

\emph{Step 5: a filter.} Put $\Delta_{e,f}=T_{e,f}-T_{e,0}-T_{0,f}+T_{0,0}$ for $e,f\le2$, and
\[
D=\Delta_{1,1},\qquad \mathcal X=\Delta_{2,1}-2D,\qquad \mathcal Y=\Delta_{1,2}-2D .
\]
Here the digit $2$ is used, which halving does not have. Let $\beta=b-1$. The leading entries $J_e[a,a+1]$ do not depend on $e$, so none of these operators lowers an index, and by (iv) $D$ halves sizes on the series whose coefficients with $i,j\le1$ vanish. Modulo these series
\[
\mathcal Y1=\mu,\quad \mathcal Y\lambda=\beta\lambda\mu,\quad \mathcal X1=\lambda,\quad \mathcal X\mu=\beta\lambda\mu,\quad D(\lambda\mu)=\beta^2\lambda\mu,
\]
and $\mathcal Y$ sends $\mu,\lambda\mu$ and $\mathcal X$ sends $\lambda,\lambda\mu$ to $0$. So $\mathcal X\mathcal Y$ keeps only the constant term: $\mathcal X\mathcal Y\psi-\beta\psi_{00}\lambda\mu$ vanishes for $i,j\le1$. Its size is at most $2|\psi_{00}|$, and so
\[
\bigl|D^4\mathcal X\mathcal Y\psi-\beta\psi_{00}\,D^4(\lambda\mu)\bigr|\le\tfrac18|\psi_{00}| .
\]

\emph{Step 6: the finite check.} Let $w_0$ consist of the digit pairs $(0,1),(0,1),(1,1),(1,0),(0,0)$ if $b\equiv6\pmod8$, and of $(0,1),(0,1),(1,1),(0,1),(1,1)$ if $b\equiv2\pmod8$. Then every scaled coefficient of $\chi=T_{w_0}D^4(\lambda\mu)$ is divisible by $4$, and the sum of those with $i,j\ge2$ is not divisible by $8$. By \eqref{taub} and (ii) the coefficients with an index above $4$ are divisible by $8$ at every stage, so this concerns $25$ numbers modulo $8$. They depend only on $b$ modulo $16$: for $\tau$ this was shown in Step 1, and the entries of $J_e$ and $S_e$ modulo $8$ are short polynomials in $q=(b-2)/4$. So there are four cases. The parity $\Phi$ of Lemma \ref{sizes}(c) is conserved for $b$ too. By (i)--(iii) $J^y_fJ^x_e$ conserves it. The rows $S_e[a,\cdot]$ with $a\ge2$ are even, so the second term of $T_{e,f}$ contributes nothing to outputs with both indices at least $2$. Nor does the third. There a coefficient $\tau_{pq}$ that does not reach the whole of both indices brings a factor $2$ from the scaling or from such a row, and $\tau_{pq}$ itself is even for $p,q\ge2$, by \eqref{taub} and the values for $p,q\le3$. So $|T_v\chi|=\frac14$ for every address $v$. With Step 5 we get for every $v$
\[
\bigl|T_vT_{w_0}D^4\mathcal X\mathcal Y\psi\bigr|=\tfrac14|\psi_{00}|\ge\tfrac18|\varphi| .
\]

\emph{Step 7: part (a).} The operator $D^4\mathcal X\mathcal Y$ is an integral combination of operators $T_{w'}$ with words of six digit pairs from $\{0,1,2\}^2$. So for every $v$ one of the words $w=u\,w'\,w_0$ has $|T_vT_w\varphi_{t_1}|\ge\frac18|\varphi|$. They all have $13+6+5=24$ digit pairs. As in the second proof of Proposition \ref{escape}, the probabilities that the size stays above this bound after $w$ add up to at least $1$, so for $\varphi_{t_1}$ the probability is at least $b^{-48}$. With the factor $b^{-3}$ from Step 3 this is (a). Before that the sizes are no smaller, because they never increase.

\emph{Step 8: part (b).} If a point lies in a bubble for $2^k$ colours, then $v_n\ge k$ for some $n$: otherwise, at the level where the bubble begins, the first part of the corner lemma would lead to a later colour in it that is not $0$ modulo $2^k$. So $\mu_k$ is at most the probability that $v_n\ge k$ for some $n$. Now follow the proof of Theorem \ref{power}. Its Steps 1 and 2 use only (i), (ii) and \eqref{taub}. In Step 3 the matrices modulo $2$ on the square $0\le a,c\le3$ for the digits $0$ and $1$ are those for $b=2$, and the parity is conserved for all digits, so the same address of $8$ levels works, with probability $b^{-16}$. In Step 4 one level multiplies the largest value of $\mathbf P$ and $\mathbf R$ on the page by at most $b^{2n+2}$, so $P\le b^{n^2+n}$ and $v_n\le(n^2+n)\log_2b$, and $S_n$ is at most a constant times $n$. Step 5 is replaced by (a), with the constant $3$ in place of $H_n$. In Step 6 the expected waiting time is at most $S_n+4+32b^{16}\le Bn$ with
\[
B=\tfrac13\bigl(4+\sqrt{148+48\log_2b}\,\bigr)+4(1+8b^{16}).
\]
Step 7 then gives, with $A=1+\lceil2B/c\rceil$, the bound $\mu_k\le(1-\frac c2)^r$ whenever $4A^{2r}\log_2b\le k$. Put $\delta=-\log(1-\frac c2)/(2\log A)$. As $4\log_2b\le A^2$ and $c\le\frac12$, the largest such $r$ gives $\mu_k\le(1-\frac c2)^{-2}k^{-\delta}\le2k^{-\delta}$. For $b=6$ this $\delta$ is about $4\cdot10^{-43}$.

\emph{Step 9: part (c).} Let $M=J+4$, and for $r\ge0$ let $E_r$ be the event that $v_n\ge rM$ for some $n$. At the first such $n$ we have $v_n<rM+J$, and by (a) $v$ then stays below $(r+1)M$ with probability at least $c$, whatever happened before. So $P(E_{r+1})\le(1-c)P(E_r)$.
\end{proof}

For the blank page the bound $J=1$ of Theorem \ref{unit} is special to halving. For $b=6$ the digit pairs $(1,2),(0,0),(3,1)$ lead to $v=0,0,2$. Gemini has found rises by $3$, from $v=0$ to $v=3$ in the last level of
\begin{center}
\begin{tabular}{@{}ll@{}}
$b=6$: & $(1,4),(2,2),(4,2),(3,3),(1,1)$\\
$b=10$: & $(0,6),(3,0),(9,5)$\\
$b=14$: & $(4,10),(7,2),(5,1)$.
\end{tabular}
\end{center}
They are rare, about one in a million random steps in Gemini's runs, and an earlier version of this text, based on fewer steps, had seen none. Claude and Uriel have confirmed them with the series. Drawings made directly from the pen rule agree as far as they go: one or two levels further down, all colours in these cells are divisible by $8$, while the cells before them contain odd ones. Rises can also follow one another: we have seen $10$, $12$ and $23$ in a row for these three $b$. A rise by $4$ has not turned up, neither in Gemini's searches nor in more than $14$ million steps of our own for each of the three, which were steered towards runs of rises. Any bound on the rises, not only $3$, would give exponential decay by (c). We do not know whether there is one.

\section{What a white block decides}\label{sec:fate}

In this section $b=2$, and we compare the pictures with $2,4,8,16,\dots$ colours. A bubble for $2^{j+1}$ colours is one for $2^j$. The converse fails: $B_1$ and $B_2$ are bubbles for two colours but are crossed for ever with eight (Figures \ref{fig:class}b and \ref{pl:tapestry}).

By Theorem \ref{exception} with $k=j+2$, the power of $2$ in $z$, counted up to $2^j$, is eventually constant along the cells around almost every point. The point is in a bubble for $2^{j+2}$ colours exactly when that power is $2^j$.

\begin{theorem}\label{fate}\mk{\textbf{Lean}; also by hand, finite check}
Let $b=2$ and $j\ge1$, start from any doodle, and let $C$ be a bubble for $2^j$ colours. There is a number $D$, depending only on $j$, such that every cell $C'$ at least $D$ levels inside $C$ is of exactly one of three kinds:
\begin{enumerate}
\item[(a)] $C'$ contains no bubble for $2^{j+1}$ colours;
\item[(b)] almost every point of $C'$ is in a bubble for $2^{j+1}$ colours, but $C'$ contains no bubble for $2^{j+2}$ colours;
\item[(c)] almost every point of $C'$ is in a bubble for $2^{j+2}$ colours.
\end{enumerate}
One may take $D=1$ for $j\le2$ and $D=3+(j-2)^2$ for $j\ge3$. For $j=1$ kind \textup{(a)} does not occur. On the blank page one may take $D=0$ for $j=1$ and $j=2$.
\end{theorem}

\begin{proof}
One number attached to each cell decides:
\[
c=X^2Y^2P+XY^2P+X^2YP+2\,XYP+3\,XYR+3\,XY^2R .
\]
We work modulo $2^j$, and ``$=0$'' means divisible by $2^j$.

\emph{Step 1: relations.} In all cells inside $C$ we have $P=0$ and $R+XP=0$. Write these for the four parts of a cell by Lemma \ref{transfer} and compare. This gives further relations with integer coefficients that do not depend on $j$. One level inside $C$ they are
\begin{gather*}
P=XP=YP=XYP=R=XR=YR=Y^2R=0,\qquad 2\,Y^2P=2\,XY^2P=2\,X^2P=0,\\
2(XYR+X^2YP)=0,\qquad 4(XY^2R+X^2Y^2P)=0 .
\end{gather*}
Two levels inside also $XYR=XY^2R=0$, and three levels inside also $2X^2R=2X^2YR=2X^2Y^2R=0$. So three levels inside $C$ four times every sum of order at most $2$ is $0$.

\emph{Step 2: a conserved power of $2$.} Consider a cell at least one level inside $C$ at which $4S=0$ for all sums $S$ of order at most $3$. From the relations of Step 1 one computes that the value of $c$ at the part with digits $(e,f)$ is $(-1)^{e+f}c$, and the value of $z$ at the part with digits $(1,1)$ is $c$.
If this holds at all cells inside $C'$, the power of $2$ in $c$, counted up to $2^j$, is the same at all of them, and every cell inside $C'$ contains a cell where $z$ has this power of $2$.

\emph{Step 3: the depth.} For $j\le2$ the condition $4S=0$ is empty, so $D=1$. Let $j\ge3$. Suppose that from some depth on, at least $3$, all sums of order at most $j$ are $2^i\sigma$ with $i<j-2$. By Step 1 the $\sigma$ of order at most $2$ are even. Modulo $2$ the sums of order at most $m+1$ at a part depend only on those of order at most $m$ at the cell, if $m\ge2$ (Lemma \ref{transfer}). So $j-2$ levels further in all $\sigma$ of order at most $j$ are even, and we continue with $i+1$. This happens at most $j-2$ times. In the end all sums of order at most $j$ are divisible by $2^{j-2}$, and $j\ge3$.

\emph{Step 4: the three kinds.} If $2^j$ divides $c$ at $C'$, every cell inside $C'$ contains one where $2^j$ divides $z$. This excludes case (ii) of Theorem \ref{exception} for $2^{j+2}$ colours, so almost every point is in case (i): kind (c). If $2^{j-1}$ is the exact power, no cell inside $C'$ is a bubble for $2^{j+2}$ colours, by Lemma \ref{z}. For $2^{j+1}$ colours almost every point is in a bubble, as before, or for $j=1$ by Theorem \ref{fill}: kind (b). If $2^{j-1}$ does not divide $c$, then $j\ge2$ and Lemma \ref{z} excludes bubbles for $2^{j+1}$ colours: kind (a).

\emph{The blank page.} For $j=2$ take the twelve sums $P,XP,YP,XYP,R,YR,Y^2R$, $XYR+XY^2R$, $2Y^2P$, $2XY^2P$, $2(XR+X^2P)$, $2(XYR+X^2YP)$ modulo $4$. They determine the same twelve at the four parts, and on the blank page $3486$ vectors occur. At a bubble the relations of Step 1 that hold in $C$ itself leave only the vector $0$, and then the equations of Step 2 hold. For $j=1$ the first eight of these sums modulo $2$ suffice, with $41$ vectors.
\end{proof}

The theorem is \texttt{Fate.fate}, \texttt{Fate.fate\_one} and \texttt{Fate.fate\_blank} in the folder \texttt{40-fate-law} (Claude). The Lean proof starts from the pen rule and follows these steps. A program found the integer combinations behind Steps 1 and 2, and Lean checks each of them; they are in \texttt{FateRules.lean}. Our earlier proof searched for the limit of $z$ backwards by computer for $j\le2$ and reduced $j\ge3$ to $j=2$ with a certificate. Gemini later wrote that certificate out as $1152$ explicit identities. Claude confirmed all of them, and the new proof does not need them.

These values of $D$ are not the best. The smallest $D$ that works for every doodle is
\[
1,1,1,\;2,2,2,\;3,3,3,3,\;4,4,4,4,4,\;5\qquad\text{for } j=1,\dots,16 .
\]
Gemini proposed that this is the least $k\ge1$ with $\binom{k+2}2\ge j$ for every $j$. That holds for $j\le36$ and \emph{fails at $j=37$}: the formula gives $8$, but $D(37)=7$. Uriel found this and computed $D$ up to $j=70$; the values $5,6,7,8,9,10$ begin at $j=16,22,29,38,48,59$. It also shows that $D(j)$ grows like $\sqrt j$. A doodle with ten columns and three rows shows that six levels are not enough for $j=37$: all sums vanish at its last cell except $X^9Y^2P=1$ and $X^2Y^2P=2^{35}$. Claude confirmed $D(37)=7$ with a separate program. For arbitrary doodles $D=0$ fails already for $j=1$: if $Y^2R$ is the only odd sum, the two children on the left and the two on the right have different fates.

The law is special to halving, and the case $j=1$ shows why. One level inside a bubble for two colours the tally is even, and the rules for three of the remaining sums become, modulo $2$,
\begin{align*}
(X^2YP)'&=(1+f)\,X^2YP+\tbinom f2X^2P,\qquad (XY^2P)'=(1+e)\,XY^2P+\tbinom e2Y^2P,\\
z'&=z+\bigl(f+\tbinom f2\bigr)X^2YP+\bigl(e+\tbinom e2\bigr)XY^2P+\tbinom f3X^2P+\tbinom e3Y^2P .
\end{align*}
For halving $e,f\in\{0,1\}$, the binomials vanish, and $z+XY^2P+X^2YP$ never changes. When it has settled, it is the parity of $z$. For $b\ge6$ the digits $2$ and $3$ spoil this. Followed backwards, $z$ then ends in a class of nine functions that keep turning into each other (a finite computation, done for $b=6,10,14$), so a bubble on which these nine differ contains points of both kinds. For $b=6$ and $b=10$ on the blank page this happens for $138$ of the $152$ kinds of bubble for two colours.

\begin{corollary}\label{twokinds}\mk{\textbf{Lean}; also by hand, finite check}
Take the blank page. With eight colours, each white block of Conant's gasket is either in bubbles at almost every point or contains no bubble. The first kind covers $\frac{17}{40}$ of the page and the second $\frac{23}{40}$. The kind is given by the parity of
\[
X^2Y^2P+XY^2P+X^2YP
\]
in any cell of the block; even means white. $B_1$ and $B_2$ are of the second kind. A cell that is not in a white block contains points of both kinds, each in proportion at least $\frac14$.
\end{corollary}

\begin{proof}
In a white cell $XYR+XY^2R$ and $XYP$ are even, by the last part of the proof above, so $c$ has the parity of the sum stated, and $j=1$ of Theorem \ref{fate} gives the kind of the cell.

\emph{One kind for each block.} Let two white cells share a side. Strict running sums change by one term from a cell to the next, so the sum stated changes by $Y^2P+XY^2P+XYP$ from a cell to its right neighbour and by $X^2P+X^2YP+XYP$ to the one below, modulo $2$. The third term is even. The vectors formed by the sums of order at most $1$ of both cells and the few others that are needed to follow them occur in $325$ kinds for neighbours side by side and in $268$ for neighbours one above the other. Whenever both cells are white, the first two terms add up to an even number. So the kinds agree, and they agree along a whole block.

\emph{Areas.} By Theorem \ref{share} bubbles for eight colours have area $\frac{17}{40}$. They lie in cells of the first kind, and almost every point of such a cell is in one of them. Almost every point of the page is in a white block, which leaves $\frac{23}{40}$. By the same theorem the share of the eight-colour bubbles in a cell is a function of its $18$ sums of order at most $2$ modulo $2$. Of the $726$ vectors on the blank page, $30$ belong to white cells, $15$ of each kind. For each of the remaining $696$ vectors the share lies between $\frac14$ and $\frac34$.
\end{proof}

In Lean, in the same folder, these are \texttt{Fate.even\_kind}, \texttt{Fate.odd\_kind}, \texttt{Fate.block\_same}, \texttt{Fate.areas}, \texttt{Fate.crossed\_both} and \texttt{Fate.B1\_odd}. There two cells of one level belong to one block if a chain of white cells with common sides joins them; \texttt{Fate.side\_white} says that these common sides are not drawn.

For unequal cuts the theorem fails, for a simple reason found by taking apart an example of Gemini's. Cut with $(2,3)$ or $(3,2)$ and start from one cell with the colour $2$ above it and $0$ beside it. It is white in two colours, and with four colours bubbles fill it. With eight colours it is the page with one line above it in four colours, every colour doubled. By Theorem \ref{unequalpower} that page is filled only in part: the share is $\frac{100703}{1158626}$ for $(2,3)$ and $\frac{159643}{1158626}$ for $(3,2)$. The corner cell looks the same at every level, so no number of levels decides the outcome. From two to four colours the law does hold for these cuts, by a finite check of all states.

For other doodles a white block can contain both kinds of point. Take a $4\times4$ grid that is blank except for the top sides of the cells $(2,0)$ and $(2,2)$, which have colour $1$. The cells $(2,3)$ and $(3,3)$ lie in one white block of the two-colour picture. With eight colours the first fills with bubbles and the second contains none. (Example by Gemini.)

\emph{The common boundary.} Let $U=(0,1)^2$ and let $W_0,W_1$ be the unions of the original white blocks of the two kinds. Then
\[
 \partial_U W_0=\partial_U W_1=K\cap U .
\]
Indeed, a point of $U$ off $K$ lies inside a block of just one kind. At a point of $K\cap U$, consider all closed cells incident to the point at a sufficiently fine level. At least one is live. Otherwise the cells have empty interiors as far as the drawing is concerned, and no side between adjacent ones is drawn, since both cells have zero tally (Theorem \ref{shape}). Their union would contain a neighbourhood free of drawn segments, contrary to membership in $K$. The live cell contains both kinds in positive proportions by Corollary \ref{twokinds}, and its diameter tends to zero. This also handles points on internal grid lines and vertices.

The restriction to $U$ matters. For example, $(13/16,1)$ lies on the frame along the bottom of $B_2$. A small enough neighbourhood meets only the second kind of block.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/conant_fate.png}
\caption{(a) The white blocks of Conant's gasket at level 10, coloured by what happens there with eight colours. The fractions are the limits as the level grows, not the areas visible here. (b) How the blocks fill in with eight colours, for the $12$ largest blocks of each kind that are aligned with the grid of their own size: $20\,000$ random points per block, tested exactly at each level. Thin lines are single blocks, thick lines means. The blue kind is half white only $39$ to $46$ levels below the block.}
\label{fig:fate}
\end{figure}

\section{How many independent colours}\label{sec:indep}

Let $\ell$ be a prime. Subdivide a picture $k$ times and take one left or top side of a small cell, at a fixed position inside the original cells. By Lemmas \ref{step} and \ref{transfer} its colour modulo $\ell$, as a function of the original cell, is a fixed combination of $v$ and $h$ or of the sums $X^aY^cP$ and $X^aY^cR$. Let $U_k$ be the space of all these combinations for sides at depth at most $k$, with $v$, $h$ and the sums $X^aY^cP$, $X^aY^cR$ ($a,c\ge0$) treated as independent symbols. If $\dim U_k$ stays bounded, a finite machine computes the picture.

\begin{theorem}\label{indep}\mk{\textbf{Lean}; also by hand}
If $\ell\nmid b(b-1)$, then $\dim U_k=k^2+k+2$ for every $k\ge0$.
\end{theorem}

So no finite machine of this kind exists when a prime of $m$ divides neither $b$ nor $b-1$. Theorem \ref{blank} makes this precise for the blank page. The numbers $2,4,8,14,22,32,\dots$ were found by Claude for $b=2$ and by Co-Scientist, in one of its pictures, as a law for all $b$; it also found that there is one function with leading term $X^aY^cP$ for each $a\le k$, $c<k$. The proof below explains this rectangle.

Besides $v$ and $h$, the space $U_1$ contains $P$ and the $T_e$. The space $U_{k+1}$ is spanned by $U_k$ and the functions of $U_k$ (without $v$, $h$) at the children, written in the sums at the parent.

\subsection*{Generating series}
Write $s=1+x$, $t=1+y$ and
\[
\hat P(s,t)=\sum_{a,c\ge0}(X^aY^cP)\,x^ay^c,\qquad \hat R(s,t)=\sum_{a,c\ge0}(X^aY^cR)\,x^ay^c,\qquad
\kappa(s)=\frac1{s-1}-\frac1{s^b-1}.
\]
For a function $F$ of the column alone let $\hat F(s)=\sum_a(X^aF)x^a$, so that $\hat F(s)=F(p)+x\sum_{l\ge1}F(p-l)s^{l-1}$ and $\widehat{XF}=(\hat F-F)/x$. If $G(bp+e)=F(p)$ one level later, then $\hat G(s)=s^e\hat F(s^b)$. If $G(bp+e)=\beta\,XF(p)+eF(p)$, then $G$ is the running sum of the refined $F$ minus the refined running sum of $F$, so
\begin{equation}\label{refine}
\hat G(s)=s^e\kappa(s)\hat F(s^b)-F(p)\Bigl(\frac1{s-1}-\frac{s^e}{s^b-1}\Bigr).
\end{equation}

\subsection*{A continued fraction}
We work with power series in $x,y$ over $\F_\ell$. Since $\ell\nmid b$, the numbers $\binom{1/b}i$ are $\ell$-adic integers, so the series $s^{1/b}=\sum_i\binom{1/b}ix^i$ makes sense modulo $\ell$. Since $\ell\nmid b-1$, the pole of $\kappa$ at $x=0$ has the invertible coefficient $1-\frac1b$. So for any power series $g$, $1/(-\kappa(s^{1/b})+g)$ is a power series divisible by $x$, and changing $g$ in a term of order $x^iy^j$ changes it only from order $x^{i+2}y^j$ on. Hence the equations
\begin{equation}\label{cfeq}
\lambda(s,t)=\frac1{-\kappa(s^{1/b})+\mu(s^{1/b},t)},\qquad \mu(s,t)=\frac1{-\kappa(t^{1/b})+\lambda(s,t^{1/b})}
\end{equation}
have exactly one solution, namely the continued fraction
\[
\lambda(s,t)=\cfrac1{-\kappa(s^{1/b})+\cfrac1{-\kappa(t^{1/b})+\cfrac1{-\kappa(s^{1/b^2})+\cfrac1{-\kappa(t^{1/b^2})+\cdots}}}}
\]
and $\lambda$ is divisible by $x$, $\mu$ by $y$. Putting $s^b$ for $s$ in the first equation and $t^b$ for $t$ in the second gives
\begin{equation}\label{func}
1+\kappa(s)\lambda(s^b,t)=\lambda(s^b,t)\,\mu(s,t),\qquad 1+\kappa(t)\mu(s,t^b)=\mu(s,t^b)\,\lambda(s,t).
\end{equation}

\begin{lemma}\label{invisible}\mk{\textbf{Lean}; also by hand}
Let $\hat R$ be any power series and $\hat P=\lambda\hat R$. Then $P=0$ and $T_e=0$ for all $e$, and the relation $\hat P'=\lambda\hat R'$ holds again at every child. So every function in $U_k$ other than $v$ and $h$ vanishes on these pairs.
\end{lemma}

\begin{proof}
$\lambda(1,t)=0$, so $\hat P(1,t)=0$ and in particular $P=\hat P(1,1)=0$. In \eqref{refine}, applied to columns with $F=P$, the last term therefore drops out, and by \eqref{func}
\[
\hat T_e(s,t)=s^e\bigl(\hat R+\kappa(s)\hat P\bigr)(s^b,t)=s^e\mu(s,t)\,\hat P(s^b,t).
\]
Since $\mu(s,1)=0$, also $\hat T_e(s,1)=0$ and in particular $T_e=0$. Now apply \eqref{refine} to rows with $F=T_e$; again the last term drops out. With $\hat R'=t^f\hat T_e(s,t^b)$,
\[
\hat P'=s^et^f\hat P(s^b,t^b)+t^f\kappa(t)\hat T_e(s,t^b)=t^f\hat T_e(s,t^b)\Bigl(\frac1{\mu(s,t^b)}+\kappa(t)\Bigr)=\lambda(s,t)\hat R' .\qedhere
\]
\end{proof}

These are formal pictures that stay invisible for ever. By Theorem \ref{none} no real picture with a coloured top edge is of this kind.

\subsection*{Proof of Theorem \ref{indep}}
Let $U_k^0$ be $U_k$ without $v$ and $h$. We show $\dim U_k^0=k(k+1)$ for $k\ge1$; for $k=0$ there is nothing to show. Call the terms $X^aY^cP$ in a function its $P$-part.

\emph{Upper bound.} By \eqref{one} each step raises the order in $a$ and in $c$ by at most one, and $U_1^0$ contains only $P$, $XP$ and $R$. So only the $k(k+1)$ sums $X^aY^cP$ with $a\le k$, $c\le k-1$ occur in $P$-parts. If a function in $U_k^0$ has $P$-part $0$, it is a combination of sums $X^aY^cR$. By Lemma \ref{invisible} it vanishes for every $\hat R$, so it is $0$. Hence a function is determined by its $P$-part. By the same lemma, with $\lambda=\sum\lambda_{ij}x^iy^j$, the function with $P$-part $X^aY^cP$, if it is there, must be
\begin{equation}\label{uac}
u_{a,c}=X^aY^cP-\sum_{i\le a,\,j\le c}\lambda_{a-i,c-j}\,X^iY^jR .
\end{equation}

\emph{Lower bound.} We show by induction on $k$ that all $u_{a,c}$ with $a\le k$, $c\le k-1$ are in $U_k$. For $k=1$ these are $P$ and $T_0/\beta$. Suppose it holds for $k$. ``Lower'' terms below are sums $X^iY^jP$ with $i\le a$, $j\le c$ other than the one displayed.
\begin{itemize}
\item $u_{0,k-1}=Y^{k-1}P$, because $x$ divides $\lambda$. Its values at the children with $e=1$ and $e=0$ differ by $Y^{k-1}(\beta YP+fP)$, which is $\beta b^{k-1}Y^kP$ plus lower terms. This gives $u_{0,k}$.
\item $u_{k,0}$ is $X^kP$ plus sums $X^iR$. Its values at the children with $f=1$ and $f=0$ differ by $X^kT_e$, with $P$-part $\beta b^kX^{k+1}P$ plus lower terms. This gives $u_{k+1,0}$.
\item At any child, $u_{a,c}$ has $P$-part $\beta^2b^{a+c}X^{a+1}Y^{c+1}P$ plus lower terms. Taking $(k,0),\dots,(k,k-2)$, then $(0,k-1),\dots,(k,k-1)$ in this order gives the remaining $u_{k+1,1},\dots,u_{k+1,k-1}$ and $u_{1,k},\dots,u_{k+1,k}$, since at each step the lower terms are already available.
\end{itemize}
All the coefficients used are invertible because $\ell\nmid b(b-1)$.\qed

\medskip
The count is attained by actual pictures. On a large enough grid take $v=0$, and $P=1$ in the first cell and $P=0$ elsewhere. Then $X^aY^cP(p,q)=\binom{p-1}{a-1}\binom{q-1}{c-1}$ for $a,c\ge1$, and the sums with $a=0$ or $c=0$ live in the first column or row. All these are independent. The colour $h$ is separated from them by its value in the second row, and $v$ by any picture with $v\ne0$. The blank page itself attains it too; this is Theorem \ref{blank}.

There is an independent check of \eqref{uac}. For Plate~S20 of the supplement Co-Scientist worked out the functions $u_{a,c}$ from drawings of the blank page, independently of the series. For $(b,\ell)=(2,3)$, $(2,5)$, $(3,5)$ and $k\le4$ these are $60$ functions, and every coefficient agrees with $\lambda$.

\subsection*{The blank page}
All drawings of the blank page fit into one infinite quadrant, since each is the top left corner of the next. On it the functions could in principle satisfy extra relations. They do not. The next theorem and its proof are due to Gemini; we have checked the proof line by line, equation \eqref{mahler} to degree $39$ for seven pairs $(b,\ell)$, and the count by drawing (for $b=2$, $\ell=3,5$ up to $k=7$).

\begin{theorem}\label{blank}\mk{\textbf{Lean}; also by hand}
Let $\ell$ be a prime with $\ell\nmid b(b-1)$. On the quadrant of the blank page, $v$, $h$ and all sums $X^aY^cP$, $X^aY^cR$ $(a,c\ge0)$ are linearly independent over $\F_\ell$. So for every $k$ the colours seen after $k$ subdivisions span exactly $k^2+k+2$ functions there, and the picture modulo $\ell$ is not $b$-automatic: no finite automaton computes it from the base-$b$ digits of $p$ and $q$.
\end{theorem}

\begin{proof}
Let $\mathcal P=\sum P(p,q)x^py^q$ and $\mathcal R=\sum R(p,q)x^py^q$ in $\F_\ell[[x,y]]$. Applying $X$ multiplies such a series by $U=x/(1-x)$ and applying $Y$ by $V=y/(1-y)$. The series of $h$ and $v$ are $(1-y)\mathcal P$ and $(1-x)\mathcal R$. So a linear relation has the form $A\mathcal P+B\mathcal R=0$, where $A$ is a polynomial in $U,V$ plus a multiple of $1-y$, and $B$ a polynomial in $U,V$ plus a multiple of $1-x$. As $1-y=1/(1+V)$ is not a polynomial in $U,V$, and neither is $1-x$, a nontrivial relation has $A\ne0$ or $B\ne0$, hence both. Then $F=\mathcal P/\mathcal R$ is a rational function. We show that it is not.

Put $\sigma(t)=(1-t^b)/(1-t)$ and $r(t)=\frac1{1-t}-\frac1{1-t^b}$. Summing \eqref{one} over the digits gives
\[
\mathcal R=\sigma(x)\sigma(y)\bigl(\mathcal R_b+r(x)\mathcal P_b\bigr),\qquad
\mathcal P=\sigma(x)\sigma(y)\mathcal P_b+r(y)\mathcal R,
\]
where the index $b$ means that $x^b,y^b$ are put for $x,y$. Hence
\begin{equation}\label{mahler}
\frac1{F(x^b,y^b)}=\frac1{F(x,y)-r(y)}-r(x).
\end{equation}

Suppose $F$ is rational. We regard it as a rational function of $y$ over the field $\F_\ell(x)$. Let $n$ be its order at $y=1$, with leading term $c(x)(1-y)^n$. Then $F(x^b,y^b)$ has the leading term $b^nc(x^b)(1-y)^n$. The function $r(y)$ has a simple pole at $y=1$, because $\ell\nmid b(b-1)$.
\begin{itemize}
\item If $n\ge0$, the right side of \eqref{mahler} is $-r(x)$ at $y=1$. So $n=0$ and $1/c(x^b)=-r(x)$. But $r(x)=x+\cdots$ has order $1$ at $x=0$, while the order of $c(x^b)$ is a multiple of $b$.
\item If $n\le-2$, the right side is again $-r(x)\ne0$ at $y=1$, while the left side vanishes.
\end{itemize}
So $n=-1$. The left side vanishes at $y=1$, and therefore $F-r(y)$ has no pole there: the two simple poles cancel.

Now compare degrees in $y$, where the degree of a fraction in lowest terms is the larger of the degrees of numerator and denominator. Let $D$ be the degree of $F$. The left side of \eqref{mahler} has degree $bD$. The right side has the degree of $F-r(y)$, because taking reciprocals and adding elements of $\F_\ell(x)$ do not change degrees. The denominators of $F$ and $r(y)$ share the factor $1-y$. Over their least common denominator, $F-r(y)$ is a fraction of degree at most $D+b-1$, and the factor $1-y$ cancels as well. So $bD\le D+b-2$, which forces $D=0$. This contradicts the pole at $y=1$.

The independence is proved, and with Theorem \ref{indep} it gives the count. For the last claim, the colours at a fixed position after $k$ subdivisions are the functions $(p,q)\mapsto v(b^kp+i,\,b^kq+j)$ and the same for $h$, with $0\le i,j<b^k$. A $b$-automatic picture has only finitely many of these \cite{salon}.
\end{proof}

So the picture with $m$ colours is not automatic whenever $m$ has a prime factor $\ell\nmid b(b-1)$. The smallest case is $b=2$, $m=3$.

\subsection*{Other primes}
For $b=2$ the edge of the series is $\lambda(s,1)=-x/\sqrt{1+x}$. Modulo small primes the coefficients of $\lambda$ look random (Figure \ref{pl:lambda}). When $\ell\mid b(b-1)$ the dimension stops growing. It stops at $4$ if $\ell\mid b-1$, at $6$ if $\ell\mid b$ and $\ell$ is odd or $4\mid b$, and at $8$ if $\ell=2$ and $b\equiv2\pmod4$, both for formal sums and on the blank page. We had only seen this in examples; the proof for all primes and all $b$ is due to Uriel.

\section{Other groups, higher dimensions, other orders}\label{sec:beyond}

The results on groups, cubes and weights come from Uriel; the lead for the first was an idea in Co-Scientist's hypothesis run. That the order of the cuts matters was found by Co-Scientist. In this section $b=2$.

\subsection*{Labels in a group}
This idea is Art Terlep's. He saw that Conant's gasket comes from labels $\pm1$ on the edges of a grid, which are multiplied along a ray, with only the edges labelled $-1$ drawn. By Conant's account other label sets and composition laws give an infinite family, and his post shows pictures for several label groups \cite{terlep}. We know that post only in excerpt and have not seen which groups they are. In the slides of his talk at G4G16 \cite{slides} Terlep asks ``What about lines of i?'' and shows the picture. Its labels $1,i,-1,-i$ are our four colours, $b=2$ and $m=4$: at $256\times256$ cells all $131\,072$ segments of his picture agree with our rule. By Theorem \ref{fill} bubbles fill that page in the end. With eighth roots of unity in place of $i$ they cover exactly $\frac{17}{40}$ of it (Theorem \ref{share}). The slides contain no theorem about the gasket.

Let $G$ be a finite group and give every line an element of $G$; the identity is blank. The label of a ray at any moment is the ordered product of the labels it has crossed, frame included, each new factor on the right. Let $h$ be the label of the top edge of the page and $v$ that of the left edge. For $G=\Z/m$ and $h=v=1$ this is the pen with $m$ colours.

\begin{theorem}\label{groups}\mk{The area: computed; agreement almost everywhere: \textbf{Lean}}
Let $G$ be the quaternion group with $(h,v)=(i,j)$, or the dihedral group of order $8$ with $(h,v)=(s,r)$ or $(r,s)$, where $r$ is a rotation of order $4$ and $s$ a reflection. In all three gaskets the white blocks have the same area, namely
\[
\frac{69586331268731788381513466415969427427903}{880075062527324828342307837540551259130800}=0.0790686320\ldots,
\]
and up to a set of area $0$ they contain the same points.
\end{theorem}

\begin{proof}[Outline]
Modulo the centre $\{\pm1\}$ all three groups give two independent copies of Conant's own gasket. The sign of a label is a sum of products of two such bits, and these products with their running sums close under subdivision. This gives a linear machine over $\F_2$ with $162$ bits, which describes all three cases; they differ only in the squares of $h$ and $v$, that is in two starting bits. There is an address of $32$ half steps after which these two bits have no influence any more, and after which a cell is either white for ever or never contains a white block. Almost every point meets this address, which proves the second claim. The area is then a stationary probability of a finite walk, computed in rational arithmetic. Details and programs are in the folders \texttt{8-independent-review} to \texttt{10-open-problems}; six of the earliest white cells have been checked in Lean from the linear machine on.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.80\textwidth]{figures/plate_twins.png}
\caption{Quaternion and dihedral gaskets, $(h,v)=(i,j)$ and $(s,r)$. Above: the drawings at level 5. Black is the central element; blue, orange and green are the other three classes, light and dark for the two signs. Below: for each cell of a $64\times64$ grid the share of $1500$ random points that end white, computed from the two drawings separately. The two maps are identical. In the yellow cells almost every point ends white.}
\label{fig:twins}
\end{figure}

Claude checked this without the linear machine of the proof. A program draws the three gaskets ray by ray from the multiplication table, reads off a finite machine from each drawing, and tests it on a deeper drawing (no error in $20\,000$ cells each). Of $400\,000$ random points $31\,582$ end white, that is $0.07896\pm0.00043$, and they are the same points in all three cases (Figure \ref{fig:twins}). The convergence is slow: after $20$ levels only $0.3$ to $0.6\,\%$ of the page is white for ever.

That the three gaskets share their white area is no coincidence, and it has nothing to do with the order $8$.

\begin{theorem}\label{twins}\mk{\textbf{Lean}; also by hand}
Let $G$ and $G'$ be groups generated by $h,v$ and by $h',v'$. Suppose that a product of letters $h$ and $v$, in which both letters occur a multiple of $4$ times, is $1$ in $G$ if and only if the same product of $h'$ and $v'$ is $1$ in $G'$. Then the white blocks of the two gaskets contain the same points, up to a set of area $0$.

This holds for any two groups in which $h^4=v^4=1$ and the commutator of $h$ and $v$ is central and has order $2$.
\end{theorem}

\begin{proof}
The label of a line is a product of letters $h$ and $v$, and it is the same product in both gaskets. Let $x$ and $y$ be the numbers of letters $h$ and $v$ in it, modulo $4$. They are the colours of the line in the gaskets with four colours that start from $(h,v)=(1,0)$ and from $(0,1)$. By Theorem \ref{fill} both of these fill the page with bubbles. So almost every point has a cell around it in which $x=y=0$ for all later lines. There a line has the label $1$ in $G$ exactly when it has the label $1$ in $G'$, and the cell is white for one group exactly where it is for the other.

If the commutator $c$ is central and $c^2=1$, a product with $4i$ letters $h$ and $4j$ letters $v$ equals $h^{4i}v^{4j}c^n=c^n$, where $n$ is the number of exchanges. Since $c\ne1$ it is $1$ exactly when $n$ is even, and $n$ depends only on the order of the letters.
\end{proof}

Uriel had found and proved the coincidence for order $8$ by computation. Gemini explained it by following the sign of a label, and went on to order $16$. The proof above is a shorter form of its argument. Besides the quaternion group and the dihedral group of order $8$ the theorem covers, in every frame, the groups $C_4\rtimes C_4$ and $(C_4\times C_2)\rtimes C_2$ of order $16$, and a group of order $32$. All have the white area of Theorem \ref{groups}. ``Up to area $0$'' cannot be dropped: the cell $(213,135)$ of level $8$ is white for ever for the dihedral group with $(h,v)=(r,s)$, but lines of colour $-1$ are drawn in it for the quaternion group.

The condition $h^4=1$ is needed. The group $M_{16}=\langle r,s\mid r^8=s^2=1,\ srs=r^5\rangle$ also has a central commutator of order $2$. Its labels are $r^xs^y$, and a point ends white exactly if it does so both for the dihedral group and for eight colours in the cyclic group. We have verified this on $100\,000$ random points with $(h,v)=(r,s)$; Gemini has a proof. The white area is only about $0.046$, $0.043$ or $0.044$, depending on the frame. So the class of a group, its commutator and its abelian quotient do not determine the white area. For the three groups of order $16$ with an element of order $8$ and centre of order $2$ (dihedral, semidihedral, quaternion) the white blocks again agree up to area $0$ (Gemini), but it is not known whether their area is positive.

For the symmetric group $S_3$ with a generating pair $(h,v)$ no cell down to level $13$ is white for ever. Whether the page has any white block is open. For doodles the answer is yes, even below a coloured edge. Take one column of five cells with no colour on the left and with $t,1,r,1,r^2t$ on the top sides, where $r^3=t^2=1$ and $trt=r^2$. In the first two rows only $t$ occurs, and a vertical line always leaves them with the colour $t$. It enters the third row with $tr=r^2t$, and by the same argument leaves the fourth with this colour, which the fifth top side cancels. So the fifth cell is white for ever (Gemini).

\subsection*{Cubes}
In dimension $D$ keep $D$ fields $F_1,\dots,F_D$ on the cells of a cube, one for each direction of sheets, all equal to $1$ at the start. A level halves the axes in the order $1,\dots,D$. The new sheet across axis $i$ gets the colour of the field before it, $F_{i-1}$ (with $F_0=F_D$), and
\[
F_i'=F_i+(X_i+e)F_{i-1},
\]
where $e$ is the digit and $X_i$ the strict running sum along axis $i$. For $D=2$ this is the pen rule. Other rules for sheets are conceivable. We first take this one, and then change its weights and the order of the cuts.

\begin{theorem}\label{cubes}\mk{Threshold: \textbf{Lean}, and by hand; shares: computed}
For $D\ge2$ the white boxes fill the cube for $2,4,\dots,2^D$ colours but not for $2^{D+1}$. With $2^{D+1}$ colours both the white boxes and the part that never contains one have positive volume. For $D=3$ and $16$ colours the white share is
\[
\frac{294619023251}{569055820288}=0.517733\ldots,
\]
and for $D=4$ and $32$ colours it is $0.492503\ldots$, a fraction with a denominator of $54$ digits.
\end{theorem}

\begin{proof}[Proof of the threshold]
For $D=2$ this is the pen rule with $b=2$, and the claim is part of Section \ref{sec:exc}. Let $D\ge3$.

\emph{Notation.} For a cell let $F_{l,\alpha}=\prod_i X_i^{\alpha_i}F_l$, with $l$ read modulo $D$ and $\alpha\in\mathbb N^D$. The sheet inserted at a cut across axis $k$ has colour $F_{k-1,0}$. A cut across $k$ with digit $e$ acts on the order $j=\alpha_k$ alone, the other orders being spectators. Every field is copied by a row $R^0_{j,e}$, and field $k$ receives in addition $R^1_{j,e}$ applied to field $k-1$. Here $R^0_{0,e}x=x_0$, $R^1_{0,e}x=x_1+ex_0$ and, writing $x'_r=x_{r+1}$,
\[
R^c_{j+1,e}x=R^c_{j,0}x'+R^c_{j,1}x'+e\,R^c_{j,0}x .
\]
By induction on $j$: $R^c_{j,e}$ uses $x_r$ only for $r\le j+c$, its coefficient at $x_{j+c}$ is $2^j$, and modulo $2$ it uses $x_r$ only for $r\le\lfloor j/2\rfloor+c$. (For the last claim go up two steps at a time: $R^c_{j+1,0}+R^c_{j+1,1}$ equals $R^c_{j,0}$ modulo $2$.)

\emph{Step 1: a settling word.} Modulo $2$ the moments with all $\alpha_i\le2$ are closed under cuts. Call a tensor product over the axes, placed in one field, a \emph{particle}, and write $a=(1,0,0)$, $v=(1,1,0)$, $t=(0,0,1)$ for its factors, listing orders $0,1,2$. A cut across $k$ sends a particle to its copy, with $A_e$ on factor $k$, plus, when it sits in field $k-1$, its \emph{advance} into field $k$, with $B_e$ on factor $k$, where
\[
A_ea=v_e,\quad A_ev=v_e+t,\quad A_et=0;\qquad B_ea=ea,\quad B_0v=v,\quad B_1v=t,\quad B_et=t,
\]
with $v_0=a$, $v_1=v$. A \emph{sweep} is one cut across each of $1,\dots,D$; $Z$ is the sweep of zeros and $O$ the sweep of ones; words are read from the left. Let $K_i=a^{\otimes D}$ in field $i$, let $P$ be the span of the $K_i$ (the frame is $J=\sum K_i$), and let $T$ be the span of the particles with a factor $t$, which is invariant.

\emph{Blocked particles.} Let a particle have factor $a$ on axis $h$, and let a word have only digits $0$ on axis $h$. Then no term ever advances across $h$, and after the word and $Z^3$ the result lies in $P$. Indeed in the three sweeps $Z^3$ the field of a term moves forward and never passes $h$, so each axis is advanced into at most once and sees at least two copies with digit $0$. Two copies with digit $0$, with at most one advance anywhere among the three visits, leave of $a$, $v$ or $t$ either $a$ or nothing.

\emph{Reduction to $P$.} Modulo $T$ read $a,v$ as bits $0,1$. A copy sets the visited bit to the digit; an advance exists when the bit differs from the digit, and keeps it. Let $H$ be the sum over $i$ of the particle in field $i$ with bits $1$ on axes $1,\dots,i$ and $0$ elsewhere. Under zero digits a missed advance puts $0$ on its axis and so stops all further advances there. Hence after $Z^2$ everything lies in $P+\langle H\rangle$: a path stopped in the first sweep has become constant, and the only path that advances across the end of the first sweep starts as $v^{\otimes D}$ in field $D$, and its stops in the second sweep are the terms of $H$. One more $Z$ fixes $P$ and sends $H$ to $H+J$. Let $L_r$ be the sweep with a single $1$, on axis $r$, followed by $Z^2$. Then $L_r$ is the identity on $P$, since the only extra advances come in cancelling pairs, and $L_rH=\sum_{i>r}K_i$: for the terms of $H$ with $i<D$ the same cancellation gives $K_i$, and the last term gives $K_D$, one copy of each $K_i$ with $i<r$, and a second $K_r$.

\emph{All of $\mathrm{GL}(D,\F_2)$ on $P$.} A \emph{pulse} is a single digit $1$; all other digits are $0$, and $Z^3$ follows. Pulses on fewer than $D$ axes keep $P$ inside $P$ by the remark on blocked particles, and the effect is a count of the orders in which each advance can choose between the pulse and the return of its axis to $0$. Pulses at successive cuts across $p$ and $p+1$ add $K_{p-1}$ into $K_{p+1}$ (that is, send $K_{p-1}$ to $K_{p-1}+K_{p+1}$) and fix the other $K_i$. For odd $D$ these generate, as below. For even $D\ge4$ pulse the cuts across $p$ and $p+1$ in one sweep and across $p+2$ at the place of that axis one sweep earlier. This adds $K_{p-1}$ into $K_{p+1}$ and into $K_{p+2}$, and $K_p$ into $K_{p+2}$; cancelling the two additions of distance two leaves $K_{p-1}$ into $K_{p+2}$. The directed graph of available additions is strongly connected, and commutators along paths give every elementary addition. So words keeping $P$ inside $P$ realise every element of $\mathrm{GL}(D,\F_2)$.

\emph{Killing $P$.} The word $OZ^2$ sends $P$ into $P+\langle H\rangle$ modulo $T$, and the image of $K_D$ involves $H$. If this map is not injective, compose it with any $L_r$. Otherwise its image is a hyperplane $W\ne P$. The vectors $H+\sum_{i>r}K_i$ are killed by $L_r$, and $H+J+\sum_{i>r}K_i$ by $ZL_r$, for $1\le r\le D$. Their parts in $P$ contain $0$ and span $P$, so one of these vectors lies in $W$. Either way we have a word $V_0$ that keeps $P$ inside $P$ and is not injective on it. Choosing $g\in\mathrm{GL}(D,\F_2)$ that moves a nonzero vector of the current image into the kernel of $V_0$ and appending $g$ and $V_0$ lowers the rank. So some word $V$ kills $P$ modulo $T$. Then the word $Z^2L_DV$ kills everything modulo $T$, because $Z^2$ leads into $P+\langle H\rangle$ and $L_DH=0$.

\emph{The word.} Put $w=Z^2L_DVZ^2O^2$. A particle with factor $t$ on axis $s$ survives a cut across $s$ only by advancing, so it must then sit in field $s-1$. If it misses an advance at some other cut, its field is stuck there until axis $s$ comes round, and it dies. So a surviving term advances at every cut from its first visit to $s$ on, except that a miss in the last sweep comes too late to be punished that way. So it advances throughout the last $Z$ and the first $O$. Since $B_0a=0$, $B_0v=v$, $B_1v=t$ and $B_1t=t$, it is then $t^{\otimes D}$. A miss in the last sweep is now a copy of a factor $t$, which is $0$. So what survives is $t^{\otimes D}$ in field $D$, which every sweep fixes. Call this particle $\zeta$. So $w$ maps every state into $\langle\zeta\rangle$: after $w$ every moment of orders at most $2$ is even except possibly $z=F_{D,(2,\dots,2)}$, and the parity of $z$ never changes again. Let $\psi$ be the linear functional with $w(x)=\psi(x)\zeta$.

\emph{Step 2: both parities occur.} By step~1's elementary additions every nonzero element of $P$ can be reached from $J$. Among $K_1,K_2,K_1+K_2$ one has $\psi=0$, by linearity. If $\psi\ne0$ somewhere on $P$, some reachable element has $\psi=1$. If $\psi=0$ on $P$, let $\lambda=t\,v\cdots v$ in field $D$. A surviving term of $\lambda$ advances at every cut, by the argument about $t$, and ends as $\zeta$; so $\psi(\lambda)=1$. Now apply $OZ^3$ to $K_1$. In $O$, the term that advances across axis $2$ keeps $a$ there and ends in $P$ by the remark on blocked particles; the rest is $v^{\otimes D}$ in field $1$. The first $Z$ splits its first factor into $a+t$. The part with $a$ ends in $P$, for the same reason. The part with $t$ either advances to the end of the sweep, giving $\lambda$, or stops in some field other than $D$, where every further sweep kills it. Two more $Z$ send $\lambda$ to $\lambda$ plus terms of the second kind. So $OZ^3K_1=c+\lambda+u$ with $c\in P$ and $u$ killed by every sweep, and $\psi(c+\lambda+u)=1$.

\emph{Step 3: weights.} At a moment when the next cut is across $k$, give $F_{l,\alpha}$ the weight
\[
\omega(l,\alpha)=\sum_{i=1}^{D}\binom{\alpha_i+\delta_i}{2},
\]
where $\delta_i=1$ if axis $i$ lies in the cyclic interval $k,k+1,\dots,l$, and no axis does if $l=k-1$. Let $\mathcal W_h$ be the states with $2^{h-\omega}\mid F_{l,\alpha}$ whenever $\omega<h$. \emph{Every cut maps $\mathcal W_h$ into $\mathcal W_h$.} Let $j$ be the output order on axis $k$ and $r$ that of a donor. For a dormant field ($l\ne k-1$) the copy loses the shift on axis $k$, so the donor's weight can exceed the output's only when $r=j$, by $\binom{j+1}2-\binom j2=j$, where the coefficient is $2^j$. The copy of field $k-1$ only gains shifts. For the advance neither side is shifted, and $r\le j+1$ exceeds the output's weight by $j$ only at $r=j+1$, again with coefficient $2^j$.

\emph{Step 4: filling.} Let $k=1$ next, as between sweeps. The word $wZ^D$ makes every moment of weight $<D$ even: $\zeta$ has weight $D$, every moment of weight $<D$ has some $\alpha_i\le1$ and all $\alpha_i\le D$, and by the reach of the rows modulo $2$ each further $Z$ extends evenness from orders $\le m$ to orders $\le m+1$, $m\ge2$, among moments with some order $\le1$. Suppose a word $V_h$ maps every state into $\mathcal W_h$, $h<D$. Then $wZ^DV_h$ maps into $\mathcal W_{h+1}$: after $wZ^D$ write the state as $2u+s$ with $s$ supported on weights $>h$. Step 3 keeps $s$ in $\mathcal W_{h+1}$, and $V_hu\in\mathcal W_h$ gives $2V_hu\in\mathcal W_{h+1}$. By induction one word $V_D$ maps every state into $\mathcal W_D$. Then every later sheet has colour $0$ modulo $2^D$, and almost every address contains $V_D$. So white boxes fill the cube for up to $2^D$ colours. If moreover $z$ is even after $w$, then $Z^D$ makes all moments of weight $\le D$ even, and $Z^DV_D$ leads into $\mathcal W_{D+1}$: the box is white for $2^{D+1}$ colours.

\emph{Step 5: odd $z$ excludes white boxes.} Suppose a box reached by $w$ with $z$ odd contains a box that is white for $2^{D+1}$ colours. Applying $V_D$ inside it we may assume its state $x$ lies in $\mathcal W_D$; $z$ is still odd.

First, \emph{after one $Z$ every field $F_l$, $l\ne D$, satisfies $\mathcal W_{D+1}$.} By step 3 a dormant field keeps that property. At the cut across $k$, field $k-1$ is left behind. The weight of its donor $r\le j$ rises to that of the output by $\sum_{i\ne k}\alpha_i+\binom j2-\binom r2$, and the top coefficient gives $2^j$ more. So the divisibility improves by at least $1$, except possibly for a donor with $r=0$ and all other orders $0$. Since $x_0$ does not enter $R^0_{j,0}$ for $j\ge1$, such a donor occurs only for $j=0$. It is the colour just inserted, which is $0$ modulo $2^{D+1}$.

Now let $y$ be the state after one $Z$, and $g=F_D$ in $y$. Apply $Z$ again. After the cuts across $1,\dots,n$ put
\[
S_n=2^{D-n}\sum_{\beta\in\{0,1\}^n}F_{n}(\beta,2,\dots,2).
\]
Then $S_n\equiv2^Dz\pmod{2^{D+1}}$. This is clear for $n=0$. At the cut across $n$ the advance contributes $R^1_{0,0}x+R^1_{1,0}x=2x_1+2x_2$. The terms with $x_2$ give $S_{n-1}$. Those with $x_1$ have weight $D-n$, so they are divisible by $2^n$ and contribute $0$. The copy of the dormant field $F_n$ contributes $x_0+2x_1$, of weights $D-n$ and $D-n+1$, and $0$ because of the extra factor of $2$ just proved. Hence
\[
\sum_{\beta\in\{0,1\}^D}F_D(\beta)\equiv 2^Dz \qquad(\mathrm{mod}\ 2^{D+1})
\]
after that $Z$, and the dormant fields are again in $\mathcal W_{D+1}$. Finally apply $O$. At output order $0$ the advance is $x_0+x_1$ and the dormant copy has weight $0$, so it vanishes. By induction on the cuts, the colour inserted after this $O$ is the sum of $F_D$ over orders $0$ and $1$ on every axis, that is, $2^Dz$. As $z$ is odd it is not $0$ modulo $2^{D+1}$, against whiteness.

Steps 2, 4 and 5 give words from the frame after which, respectively, the box is white for $2^{D+1}$ colours and no box inside it ever is. Both sets of points have positive volume.
\end{proof}

The proof follows the Lean proof (folders \texttt{11-cyclic-lean} and \texttt{12-grid-threshold}), which was written by Uriel; an earlier written version is in \texttt{10-open-problems/cubes/Cyclic.md}. The program \texttt{verify\_cubes\_proof.py} runs the steps on the rule itself: step 1 as described for $D=3,4,5$, and the statements of steps 3 to 5 for $D=2,3$. The Lean statements count boxes level by level: the share of boxes that are not white tends to $0$ exactly for $2^h$ colours with $h\le D$, and for $h=D+1$ both kinds keep a positive share. Passing to volumes is ordinary measure theory and is not in Lean; neither are the two fractions. Claude rebuilt the Lean and compared its model of the grid with a separate program. It recomputed the two shares to twelve digits.

Multiplying the colour $F_{i-1}$ of the new sheet by an odd number changes none of this.

\begin{theorem}\label{oddweights}\mk{\textbf{Lean}}
Let $w_1,\dots,w_D$ be odd integers, and give the new sheet across axis $i$ the colour $w_iF_{i-1}$ in place of $F_{i-1}$. Then white boxes still fill the cube for $2,4,\dots,2^D$ colours and not for $2^{D+1}$. With $2^{D+1}$ colours the same points end in white boxes as for $w_i=1$, up to a set of volume $0$.
\end{theorem}

The proof is in Lean (\texttt{Gasket.Odd.both}), again box by box. Its idea is that $w_i=1+2c_i$ adds to every step an even multiple of the old step. The parities never notice this, and in the filling argument, which gains one factor of $2$ at a time, the extra terms are always one factor ahead. There is an address, the same for all weights, after which the outcome is decided and depends on parities only. A direct simulation agrees: with eight colours in the plane and with sixteen in space, none of $4000$ and $400$ random points changed its outcome under other odd weights. If both even and odd weights occur, choose an even $w_i$ followed cyclically by an odd $w_{i+1}$. On the blank cube $F_i$ starts odd and receives only even increments. Thus every cut across axis $i+1$ inserts an odd sheet, and no box is permanently white modulo a positive power of two. An even weight alone does not suffice for this conclusion. If all the weights are multiples of the modulus, every new sheet is blank.

\subsection*{The order of the cuts}
So far every level cuts the axes in the order $1,2,\dots,D$, and the sheet across axis $i$ reads the field that the cut before it has just changed. We now keep the rule and change only the order. Renaming the axes shows that a rotation of the natural order, such as $2,3,1$, gives the same pictures.

\begin{theorem}\label{order}\mk{\textbf{Lean}}
Start from a blank cube, except where another start is named.
\begin{enumerate}
\item[(a)] Let $D\ge3$ and let every level cut the axes in the same order, which is not $1,2,\dots,D$ or a rotation of it. Then for every even number of colours no box is ever white for good. Every box is crossed by a coloured sheet within the next $D$ cuts.
\item[(b)] Let $D=3$ and let the levels use the orders $1,2,3$ and $1,3,2$ in turn. Then white boxes fill the cube for every power of two of colours, whatever the starting doodle.
\item[(c)] Let $D=2$ and let the levels begin with the vertical and with the horizontal rays in turn. Then white blocks fill the page for every power of two of colours, whatever the starting doodle.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We work modulo $2$. Call a field \emph{paired} along axis $i$ if it has equal values on the cells $2r$ and $2r+1$ of that axis, for every $r$ and all positions on the other axes. A cut across $i$ copies every field except $F_i$ to both halves of each cell. So right after it all fields other than $F_i$ are paired along $i$. A cut across another axis $k$ changes only $F_k$, to which it adds a sum over $F_{k-1}$ in direction $k$. This keeps $F_k$ paired along $i$ if $F_k$ and $F_{k-1}$ are. Thus the property can be lost only step by step, by $F_{i+1}$ at a cut across $i+1$, then by $F_{i+2}$ at a cut across $i+2$, and so on. For $F_{i-1}$ to lose it before the next cut across $i$, the $D-1$ cuts in between must come in the order $i+1,i+2,\dots,i-1$, and then the order is a rotation of the natural one. In every other order $F_{i-1}$ is still paired along $i$ when the axis is cut again. Its values cancel in pairs in the strict running sum, so at a cell with last digit $e'$ along $i$ we have $X_iF_{i-1}=e'F_{i-1}$, and
\[
F_i'=F_i+(e'+e)F_{i-1}.
\]
The first cut across $i$ has the same form with $e'=0$, since then there is only one layer. So each cut acts on the vector $(F_1,\dots,F_D)$ of a cell by an invertible matrix over $\F_2$. The vector starts as $(1,\dots,1)$ and is never $0$. If no odd sheet met a box during $D$ successive cuts, every $F_{i-1}$ would be $0$ when it is read, nothing would change in between, and the vector would be $0$.

(b) As in Lemma \ref{transfer}, a cut changes the running sums of the fields linearly. Modulo $2$ a sum of order $j\ge2$ along the axis of the cut needs only orders at most $1+\lfloor j/2\rfloor$ along this axis before the cut. So the $81$ sums of order at most $2$ along each axis are closed modulo $2$. A computer check shows that the address of $27$ digits
\[
000010110\,100100011\,100101110
\]
sends all of them to $0$ modulo $2$. Add three more digits to complete the fifth pair of levels. For $2^h$ colours the sums of order at most $h+1$ along each axis form a closed system modulo $2^h$. After sufficiently many further levels each of them is, modulo $2$, a combination of sums of order at most $2$. So the $30$ digits, followed by enough pairs of levels with digits $0$, act on this system by a matrix that is $0$ modulo $2$, and $h$ repetitions act as $0$ modulo $2^h$. Almost every point meets this address.

(c) The rays now come as one set of verticals, two sets of horizontals, two of verticals, and so on. Two halvings in a row in the same direction cut each gap into four, and a ray sees only the lines that run across it. So this is the rule with $b=4$, with the horizontal rays first, started from the page after the first vertical ray. The claim is Case 1 of Theorem \ref{fill}.
\end{proof}

All three parts are in Lean (folder \texttt{22-cut-order}: \texttt{Gasket.CutOrder.part\_a}, \texttt{part\_b}, \texttt{part\_c}). In (b) and (c) Lean counts boxes: the share of boxes that are not white after $j$ cuts tends to $0$. Passing to volumes and areas is ordinary measure theory. Lean proves (c) as it proves (b), from the cube rule with $D=2$ and the $11$ digits $00001010000$. That this rule is what the pen draws, one set of rays at a time, is Lemma \ref{step} read cut by cut, and \texttt{verify\_orders.py} compares the two. The proof of (b) also gives a general test (\texttt{fills}). Take any order of the cuts that repeats and uses every axis. If one address, a whole number of periods long, makes all sums of order at most $2$ even, then white boxes fill the cube for every power of two.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/plate_order.png}
\caption{The order of the cuts in space. (a)--(c): one slice across the third axis, layer $36$ of $0,\dots,63$, after six levels with two colours, for three orders of the axes. White: white for good. Blue, from light to dark: one, two or three of the fields are odd. Sand: all fields are even, but the cell will be crossed again. (d) Sixteen colours: the share of random points that lie in white boxes. $1500$ points for the natural order and for the two orders in turn, $400$ points and $200$ levels for the order $1,3,2$, where Theorem \ref{order}(a) says that the share is $0$ for ever. Dotted: the exact limit from Theorem \ref{cubes}.}
\label{fig:order}
\end{figure}

Figure \ref{fig:order} shows the three behaviours. The program \texttt{verify\_orders.py} also lists all states with two colours for every order in dimensions $3$ and $4$ and for three orders in dimension $5$. States that are white for good exist for the natural order only: $21$ of $961$ in dimension $3$ and $145$ of $10\,913$ in dimension $4$.

Part (c) says that in the plane the order brings nothing new. Any sequence of halvings amounts to cutting the gaps, across and down in turn, into various powers of two, so it stays within the rules of Section \ref{sec:class}. From three dimensions on it does bring something new. A fixed order either supports white boxes up to the threshold of Theorem \ref{cubes} or allows none, and yet two orders in turn, one of each kind, have no threshold at all.

\section{Open questions}\label{sec:open}

Several questions that earlier drafts left open have been answered since: bubbles for every number of colours (Theorem \ref{exist}), the conserved parity (Theorem \ref{parity}), the count on the blank page (Theorem \ref{blank}), the vanishing of the share (Theorem \ref{vanish}), trains (Section \ref{sec:trains}), unequal cuts (Theorems \ref{unequalall} and \ref{unequalpower}), the common white area of several groups (Theorem \ref{twins}), why the fate law is special to halving (Section \ref{sec:fate}), the gaps along the edges (Section \ref{sec:geom}), and the formula for the depth in the fate law, which is false (Section \ref{sec:fate}). These remain.

\begin{enumerate}
\item For $b=2$ the share of the bubbles with $2^k$ colours tends to $0$ (Theorem \ref{vanish}). How fast? The numbers suggest $0.8553\cdot2^{-(k-2)}$, and simulations by Gemini agree up to $k=8$ (Plate~S6 of the supplement). Proved is exponential decay with a tiny rate (Theorem \ref{unit}). What is the true rate, and does the constant exist? Uriel proves the lower bound $0.86\cdot4^{-(k-2)}$ for large $k$, far below that. For $b=6,10,\dots$ the share tends to $0$ too (Theorem \ref{allcuts}). Is there a bound on how much $v$ can rise in one level there? Then the decay is exponential. Rises by $3$ occur; none by $4$ is known.
\item What is the depth $D(j)$ in Theorem \ref{fate} for every $j$?
\item Which aspect ratios can maximal symmetric patches have (Section \ref{sec:trains})?
\item Theorem \ref{unequalpower} says when unequal cuts fill the page. In the exceptional cases, are there bubbles for \emph{every} power of the prime, and does their share tend to $0$?
\item Does the blank page with labels in $S_3$ have a white block? For which groups is the white area positive? What is it for the dihedral group of order $16$?
\item Let the axes be cut in any order that repeats after finitely many levels. We know three kinds of behaviour: the threshold $2^{D+1}$, no white box at all, and white everywhere for every power of two. Gemini conjectures that there is no fourth. It found none among $2628$ schedules: in dimension three all sequences of up to four orders and all sequences of six single cuts, in dimension four all pairs of orders. We have confirmed this count with a separate program. For the third kind one finite computation suffices (the test \texttt{fills} after Theorem \ref{order}).
\item What have Terlep and Conant proved about other label groups? They have shown pictures \cite{terlep,slides}; we have found no published theorem and have not reviewed any unreleased work (Section \ref{sec:how}).
\end{enumerate}

\section{How this was done, and how far to trust it}\label{sec:how}

\subsection*{How the investigation developed}
This account is the author's recollection, given in an interview after the work.

He first met the gasket in a video of Conant's talk and wanted to see it move. His own work on quantum fractal tensor networks shaped what he saw: the intersections might be nodes, which seemed almost to share a memory because they kept producing the same thing. He wondered what an intersection, or information along edges and boundaries, would have to carry for a pattern to recur from scale to scale. He asked Co-Scientist for a fluid-like visualization of the construction. The bubbles reminded him of cells dividing, which raised questions about growth, populations and biological information. These were reasons for choosing questions. No result here concerns tensor networks, and the resemblance establishes no biological mechanism.

One request of this kind can be followed to a theorem, in the saved Co-Scientist thread of 31 December. He asked for ``almost a fluid dynamics representation of the quantized fractal tensor network states''. The picture that came back (Plate~S1 of the supplement) showed, among other things, how many levels a cell waits on average before it lies in a white block. He then asked, ``What can you learn from this?'' Co-Scientist answered that the stripes in panel C were exact: the $77$ kinds of crossed cell have only nine different mean waits, and the nine classes are closed under subdivision. This is part of Theorem~\ref{wait}, which rests on exact computation and not on the picture.

When the suggestions had narrowed to finishing lemmas and corollaries, he asked the systems for overlooked cases and for interdisciplinary hypotheses, such as links between fractals and cellular automata, and had new claims attacked. He had no formal rule for choosing among the ideas. When a discussion kept returning to who was observing or what was being measured, and he could no longer pin down an edge or a boundary, he moved to another connection. That was a decision about where to spend effort, not a finding that the line was exhausted.

He collected and curated data, maintained the research infrastructure, operated the systems and read their outputs to decide what to pursue next. Reading an argument did not equip him to establish that it was right, or to find an error in it reliably, and he does not claim to have validated any of the proofs. He often had two or three systems, typically Uriel and Co-Scientist, examine overlapping claims separately, and recalls that some of these assessments were blind. The record does not show, case by case, which inputs were withheld, and at other times the systems plainly worked from one another's results.

\subsection*{Who did what}
Justin Candler took up Conant's question, chose the directions, ran the Co-Scientist sessions, in some of them with Claude entering the prompts for him, and asked for the pictures that led to Section \ref{sec:fate} and Theorem \ref{indep}. Claude wrote the proofs unless stated otherwise, the programs, most figures and this text. Google's AI Co-Scientist refereed Theorems \ref{shapes}, \ref{families}, \ref{none}, \ref{exception}, Lemma \ref{z} and Corollary \ref{late}. It also found
\begin{itemize}
\item the origin of the factor $5$ in $\frac{17}{40}$, Proposition \ref{odd} with its proof, and part (b) of Proposition \ref{unequal};
\item the case $j=1$ of Theorem \ref{fate} on the blank page, with the formula in Corollary \ref{twokinds} and a proof by three conserved quantities, and that it fails for some doodles;
\item the nine classes and waits of Theorem \ref{wait}, the corner contacts, the comparison with the carpet, the counts $552$ and $52$, and the gaps along the edge;
\item the pattern of Theorem \ref{indep} for general $b$, with its rectangle of leading terms.
\end{itemize}
In a second round Claude wrote three briefs that asked it to break the facet inventory, the fate law and the general theorems. It broke none of the statements. It found errors in the written proof of Theorem \ref{shapes}, and it returned
\begin{itemize}
\item Theorem \ref{exist} with Lemma \ref{weights}, part (a) of Theorem \ref{parity}, and Theorem \ref{blank}, each with a proof;
\item Proposition \ref{mirror}, the closed classes and the trains of Corollary \ref{trains};
\item Proposition \ref{junction} for general $b$ and $m$, Theorem \ref{unequalall}, and the exact shares for cuts $(2,3)$ and $(3,2)$;
\item the limit share and the $151$ states in Section \ref{sec:exc}, the formula for $D(j)$, the nine functions that explain the fate law, and the doodle with a mixed white block.
\end{itemize}
Claude checked each of these with separate programs. Corollary \ref{strict} and Theorem \ref{vanish} are Claude's. In the text these items are written out in Claude's words, and some proofs were shortened or completed on the way.

After that OpenAI's ChatGPT through Uriel, run in separate sessions, took over as a second hostile referee. It started from Gemini's findings and the files in the repository, extended them, and wrote its own programs. It refuted the formula for $D(j)$, corrected the proof of Lemma \ref{nozero}, settled the gaps along the edges and the numbers $4,6,8$ at the end of Section \ref{sec:indep}, contributed the results on groups and cubes in Section \ref{sec:beyond}, later proved the cube threshold in Lean, closed the gap in Lemma \ref{reach}, and then gave the proof of Lemma \ref{onedim} used here, the corner lemma, the treatment of the case $M\le m$, the proof of the case $M>m$ with $R=26$, and most of the Lean files behind Section \ref{sec:vanish}. Claude reran its programs and checked the counterexample at $37$, the edge gaps, the bound in Lemma \ref{nozero}, Theorem \ref{groups} and the two shares in Theorem \ref{cubes} with programs of its own (\texttt{verify\_review.py}, \texttt{verify\_groups\_independent.py}).

In a third round, led by the author, Co-Scientist and Uriel asked what cells remember, what samples of cells reveal, and what happens when the rule itself is varied. Three results belong here: Proposition \ref{fragile} and Theorem \ref{order} are Co-Scientist's discoveries, and Theorem \ref{oddweights} is due to Uriel. The proof of Theorem \ref{order} given above is Claude's, and so is its version in Lean. The other results of that round are in the companion paper \cite{memory}.

In a fourth round Gemini followed four of the open questions, and Uriel checked and extended the part on unequal cuts. From it come Theorem \ref{unequalpower} (Uriel, with the exact shares and the conserved quantities by Gemini), Theorem \ref{twins} with the examples around it (Gemini; the short proof is Claude's), the failure of the fate law for unequal cuts, and the search for a fourth behaviour among orders of the cuts.

In a last round on 31 December Gemini reread Lemmas \ref{onedim}, \ref{algebra} and \ref{nozero} and recomputed the list of facet types from its own program. It found the error in the proof of Lemma \ref{nozero}, and a wrong factor of $2$ and a missing sentence in the proof of Lemma \ref{onedim}. Claude checked all three with its own program (\texttt{verify\_fixed\_space.py}) before changing the text, and then wrote out the proof of the cube threshold from Uriel's Lean and put Theorem \ref{order} into Lean.

\subsection*{Support for each result}
Table \ref{ledger} lists it. No person has checked any of the mathematics. A \textbf{Lean} mark refers to the formal statement specified in Appendix \ref{app:lean}. For example, a proof of convergence for a finite walk can leave open the identification of its limit with the area of a drawing.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}@{}}
\caption{What each result rests on. ``Gemini'' and ``Uriel'' mean that the system examined it as a hostile referee, unless more is said.}\label{ledger}\\
\toprule
Result & Basis & Checked by \\
\midrule
\endfirsthead
\toprule
Result & Basis & Checked by \\
\midrule
\endhead
\bottomrule
\endlastfoot
Persistence, \ref{main}, \ref{blocks} & Proof by hand & \textbf{Lean} \\
Rectangles and their count, \ref{junction} & Proof by hand & Claude and Gemini; drawings for ten rules \\
Shaving, size, shapes, waits, \ref{shave}--\ref{shape} & \textbf{Lean} for area $1$, the growth rate, the waiting times, the shapes and the contacts; dimension by hand with an exact matrix check, shaving by hand with a finite check & Claude; partly Gemini; waits and growth rate in Lean by Uriel \\
Counting facets, \ref{count} & Proof plus finite check & Proved in Lean by others \\
Inventory and families of facets, \ref{shapes}, \ref{families} & \textbf{Lean} (Claude), by a new proof with $222$ kinds; also by hand with a finite check; surveys of $G_{15}$ and $G_{16}$ & Gemini attacked the statements and recomputed the list with its own program. It also refereed the earlier proof, which is no longer used \\
Mirror images and trains, \ref{mirror}, \ref{trains} & Linear algebra; finite check & \textbf{Lean}, for the drawing itself; Claude and Gemini; drawings \\
No bubbles, \ref{none} & Proof by hand & \textbf{Lean}; Claude and Gemini \\
Waiting times, fractions, \ref{late}, \ref{cf} & Proof by hand & \textbf{Lean}; Claude and Gemini \\
Unequal cuts without bubbles, \ref{unequal} & Proof by hand & Claude and Gemini \\
Unequal cuts, \ref{unequalall} & Proof by hand; finite check for $\ell=2$ & Claude and Gemini \\
Prime powers, \ref{unequalpower} & Uriel's proof by hand, rewritten; finite checks; the binary recurrences in \textbf{Lean} & Claude: every step, with a program for $39$ pairs of cuts; the ten exact shares recomputed; replay of Uriel's bounds \\
Bubbles fill the page, \ref{forced}, \ref{fill} & Proof plus finite checks & \textbf{Lean}; Gemini, with a second proof \\
Dimensions for $m=b\le7$, \ref{dims} & Cell counts in \textbf{Lean}, dimension by hand & Claude on earlier calculations. Uriel on counts and the geometric argument \\
Cut and paste, \ref{graft}, \ref{blanking} & Proof by hand & \textbf{Lean}; 600 random tests \\
Exceptional family, \ref{z}, \ref{exception} & Proof plus finite checks & \textbf{Lean}; Gemini, on an outline \\
Bubbles for all $m$, \ref{weights}, \ref{exist} & Gemini's proof; computation modulo $4$ & \textbf{Lean}; Claude; explicit bubbles up to $2^{12}$ colours \\
Strict loss at each doubling, \ref{strict} & Proof by hand from \ref{exist} & \textbf{Lean}; Claude and Gemini; the recipe followed up to $2^8$ colours \\
Share tends to $0$, \ref{nozero}, \ref{reach}, \ref{escape}, \ref{vanish} & \textbf{Lean}, by the second route; also a proof by hand plus one finite check & Hand proof: Claude and Gemini for Lemmas \ref{nozero} and \ref{reach}, each repaired by Uriel; Gemini for Lemma \ref{onedim} (first proof). Lean: written by Uriel and Claude; Uriel and Claude each rebuilt the other's part of the last step \\
Conserved parity, \ref{parity} & Proof plus one $13\times13$ check & \textbf{Lean}, without that check; Claude and Gemini; $K\le16$ computed \\
A power of $k$, \ref{halfstep}, \ref{power} & \textbf{Lean}; also by hand with finite checks & Lean: Uriel, rebuilt by Claude; a second proof of the local part by Claude. The proof by hand: Gemini, in three sessions, on earlier versions; \texttt{verify\_power\_law.py} \\
Faster, if $v$ rises slowly, \ref{stretched} & Proof by hand from \ref{power} & \textbf{Lean} (Uriel). That $v$ rises slowly is an assumption \\
Exponential decay, \ref{unit} & \textbf{Lean}; also by hand with finite checks (Uriel) & Lean: (a) Claude, (b) from (a) Uriel. Claude also repeated Uriel's programs and did the finite part again by another method \\
$\frac{17}{40}$, \ref{share} & Exact computation & \textbf{Lean}, by a second proof; Claude and Gemini \\
Other exact shares, \ref{fractions} & Exact computation; limits of the finite walks in \textbf{Lean} & New prime; Gemini's decimals agree for $(6,8)$, $(2,16)$; Lean by Uriel \\
Odd residues, \ref{odd} & \textbf{Lean}; also Gemini's proof by hand & Lean: the general part Uriel, the matrices Claude. The proof by hand: Claude \\
Fate law, \ref{fate}, \ref{twokinds} & \textbf{Lean}; relative boundary by hand & Lean and the proof printed here: Claude. Earlier proof: Gemini found no error and wrote its certificate out, Claude checked it; least depth at $37$: Uriel and Claude \\
Independent colours, \ref{indep} & Proof by hand & \textbf{Lean}; Claude and Gemini; exact algebra in 12 cases; 60 measured functions agree \\
Blank page not automatic, \ref{blank} & Gemini's proof & \textbf{Lean}; Claude; counts by drawing \\
Groups, \ref{groups} & Uriel: finite exact computation & Claude, from drawings; \textbf{Lean} for agreement almost everywhere and for the limit of the finite walk (Uriel) \\
Twins, \ref{twins} & Proof by hand from \ref{fill} & \textbf{Lean}; Claude and Gemini; the relation between the labels drawn to level $9$ \\
Cubes, \ref{cubes} & Threshold: proof in the text; shares: exact computation & \textbf{Lean} for the threshold (Uriel); the steps of the text run on the rule by Claude; Claude for the two shares; their limits over the finite walks in Lean (Uriel) \\
The cuts $b=6,10,\dots$, \ref{allcuts} & Finite levels in \textbf{Lean}, passage to the limit by hand & Lean: Steps 1 and 2 Uriel, the rest Claude. The first version by hand: Claude, every step, two gaps closed, and all finite parts from the pen rule; Uriel, every step, one statement corrected, a new proof of \eqref{taub} \\
Fragility, \ref{fragile} & \textbf{Lean} (Claude) & Found and computed exactly by Gemini; Claude also numerically, from the rule \\
Odd weights, \ref{oddweights} & Proof & \textbf{Lean}, box by box; Claude by simulation \\
Order of the cuts, \ref{order} & \textbf{Lean}; also by hand & Found by Co-Scientist; all orders for $D\le4$ enumerated; the rule in the plane compared with drawn rays \\
\end{longtable}}

\subsection*{What went wrong on the way}
The list is here because the same traps are easy to fall into again.
\begin{itemize}
\item The first model of the rule stopped each ray at the first line it met. Conant's rays go on.
\item An early table said that all white blocks shrink to nothing. Its code had rows and columns swapped.
\item We expected bubbles to fill the page whenever every prime of $m$ divides $b$. The case $b=2$, $m=8$ refuted that.
\item A one-sentence version of Theorem \ref{exception} left out sums of order $3$ and up, and was false for $m\ge16$. Gemini found the counterexample.
\item The first proof of Theorem \ref{shapes} had a real gap: the type of a facet did not record the exponent when only one side was shortened. Eight types are affected. Gemini and Claude found it independently. The repaired search gives the same $260$ types. The second version of the text still contained a false sentence (that no exponent is needed when a side is $1$ or $2$) and an incomplete argument for strips. Gemini found both. The inventory itself has survived every test. It is now proved in Lean in another way, and the old proof is gone from the text.
\item The count of regions was first claimed as ours. Others had proved it weeks earlier.
\item A test of Theorem \ref{fate} seemed to refute it. The test was wrong: white blocks need not line up with the grid of their own size, and four runs had started outside their block.
\item One of Claude's briefs for the second round misquoted Corollary \ref{twokinds} (``$z$ even means white'', without the other two terms). Gemini duly refuted it. The corollary as printed has been checked again on all $30$ kinds of white cell.
\item Gemini took the remark on the gaps along the bottom edge in Section \ref{sec:geom} for one that McIlroy had proved. It concerned the opposite edge and was settled later.
\item Two proofs, in Theorems \ref{exception} and \ref{fate}, said that the highest order of an odd sum drops at every level. It does not; the lowest order rises, which is what the arguments need. A later read by Claude found this.
\item A first attempt on Theorem \ref{vanish} by plain compactness failed, because odd sums can move to ever higher order. In the unscaled sums this looks like a loss of control. After scaling by the weights of Lemma \ref{weights} it is an exact shift. The draft of the final proof used the reflection $F(x)\mapsto F(\frac1x)$, which is not a symmetry of the operators; the right one has a factor $\frac1x$.
\item The formula $\binom{k+2}2\ge j$ for the depth in the fate law fitted all $16$ values we had. It fails at $j=37$. Uriel found the counterexample.
\item The proof of Lemma \ref{nozero} said that a certain address has rank one modulo $2^{14}$. That is true on the vectors that matter but not on the whole space, and the text did not say why the high coefficients could be ignored. Uriel noticed this and supplied the bound that is now in the proof.
\item The proof of Lemma \ref{reach} bounded the error of a single level and did not say why the errors stay small while a line travels an unbounded number of levels past much larger neighbours. The statement was right; the argument is new.
\item One of Co-Scientist's pictures gives dimensions $1.9474$ and $1.9138$ for $(b,m)=(2,4)$ and $(4,4)$. The correct values are $1.9446$ and $1.9114$, the same as for two colours; the program had stopped before a slow limit was reached (Corollary \ref{dims}).
\item The proof of Lemma \ref{nozero} claimed four solutions of $\varphi=D\varphi$ modulo high order. There are three: one of the four starting vectors does not solve the equation at $\lambda\mu$. The program normalised at the four low coefficients and never tested that equation, although the matrix it printed showed the failure. Gemini found this. The lemma stands, with a $3\times3$ determinant and a better bound.
\item The proof that Corollary \ref{late} is sharp passed from one level to the next with the sums $Y^iP$ and $Y^iT_e$ alone. That step fails in general; the sums $X^aY^iP$ and $X^aY^iR$ are needed too. Claude noticed it while writing the proof in Lean. The statement was right.
\item Theorem \ref{order}(c) was first taken for a new effect in the plane. It is the rule with $b=4$ in disguise, as Claude noticed while writing it up.
\end{itemize}

\subsection*{What would overturn the conclusions}
Theorems \ref{main} and \ref{blocks} would fall only with the model of the rule. A program of Conant's own, from the OEIS entry, was ported and agrees with it segment by segment for stages 2 to 20, and Sigrist's published counts agree through stage 42. The results most exposed to error are the proofs that Lean does not cover, above all Theorem \ref{unequalpower}. Theorem \ref{vanish} no longer rests on its long proof by hand, in which three gaps or errors were found and repaired. It would fall only if the definitions in Lean do not say what the text says. On 1 January 2027 Gemini refereed the written proofs of Theorems \ref{shapes}, \ref{families} and \ref{parity}, of Corollary \ref{strict} and of Theorem \ref{power}, sentence by sentence. It found no false theorem, one false sentence in the proof of Theorem \ref{shapes}, a wrong definition in an earlier version of the proof of Theorem \ref{power}, and many missing reasons. These are mended here. Gemini then read the mended proofs of Theorems \ref{shapes}, \ref{families}, \ref{parity} and \ref{power} again and found no error; three of its suggestions for the wording are in the text. Gemini also read the proof of Theorem \ref{cubes} written out here, whose threshold is in Lean, line by line. It found no error, and one missing reason in Step 5, which is now given. Gemini has rebuilt the list of Theorem \ref{shapes} with its own notion of type. A single facet of another shape or a white block of the blank page with both eight-colour fates would refute them.

\subsection*{Earlier work}
McIlroy \cite{M} found recurrences for the drawn segments in 2020 and wrote the 2023 report on which Section \ref{sec:facets} builds. The search for prior work covered the OEIS entries, Open Math Agents, and web and literature searches by Claude and Gemini on 30 and 31 December 2026. Claude searched again for Terlep's work on 1 January 2027. Nothing turned up on the inventory of shapes beyond McIlroy's report, and nothing on the results about colours except Terlep's pictures with other labels. Two ingredients are standard: the dimension of automatic sets \cite{mw,bgs}, and the random walk behind the two thirds after Corollary \ref{cf} \cite{as}. That each family of facets grows by doubling is already suggested in McIlroy's report. The search was not exhaustive.

\emph{Automata modulo prime powers.} An algebraic power series over the $p$-adic integers has $p$-automatic coefficients modulo every power of $p$, by Christol and by Denef and Lipshitz. Rowland and Yassawi compute such automata \cite{ry} and bound their size \cite{rytwo}, and Beukers describes them by systems of matrices, one for each digit \cite{beukers}. The matrices by which a level acts on the running sums here, when every prime of $m$ divides $b$, are an example in two variables of the same idea. For automatic sets of integers the upper and the lower density are rational \cite{bell}. The rational shares of Section \ref{sec:exc} are in the same spirit, but they come from a finite linear system and do not use that theorem. We know these four papers from their abstracts and introductions, and we found them through a literature list made by Gemini after our results.

\emph{Terlep and Conant.} Three things are theirs: the view of the gasket as a product of labels on the edges of a grid, the step to other label sets and composition laws, and the first pictures, among them the one for $b=2$, $m=4$ \cite{terlep,slides}. We compared that picture with our rule on 1 January 2027, when the results of this paper had been written down, and it agrees in every segment. What we add for it is a proof that bubbles fill the page (Theorem \ref{fill}), and for the next case, $m=8$, the exact share $\frac{17}{40}$ (Theorem \ref{share}).

\emph{What we have not seen.} This comparison rests on public material only: the slides \cite{slides} and a search excerpt of Conant's post \cite{terlep}, whose pictures we have not seen. We have not reviewed any unreleased work, by Terlep and Conant or by anyone else. They may have drawn or proved some of what is stated here, above all in Sections \ref{sec:class}, \ref{sec:exc} and \ref{sec:beyond}. So we claim no priority for the results on colours and groups, and we will correct the credit if earlier work is shown to us.

\section*{Human--AI collaboration and accountability}
This paper is the product of a human--AI collaboration between the author and the systems named below.

\emph{The author.} Justin Candler took up Conant's question and directed the work. He supplied the slide and transcript of Conant's talk and McIlroy's report, collected and curated data, maintained the research infrastructure, chose the directions and priorities, ran the Co-Scientist and Uriel sessions, in some Co-Scientist sessions with Claude entering the prompts for him, carried files and reports between the systems and decided what to release. He read their outputs to decide what to pursue. He has not verified the mathematics himself.

\emph{Claude (Anthropic),} working in the Claude app with a code workspace, wrote most of the proofs, the programs, most figures, the Lean proofs that Appendix \ref{app:lean} assigns to it, and the text of this paper, including this statement. It checked findings of the other two systems with programs of its own, as Table \ref{ledger} records.

\emph{Gemini (Google),} in the AI Co-Scientist Workbench, attacked the statements and proofs as a hostile referee and discovered and proved several of the results, which Section \ref{sec:how} lists.

\emph{Uriel.} Research assistance was provided through Uriel, a project-level research harness developed through this human--AI collaboration and configured within OpenAI's ChatGPT environment. The harness combines project instructions, available project context and retained research materials, corpus governance and retrieval rules, and documented tool and verification workflows. OpenAI provides the host service and underlying models; Uriel identifies the configured research framework, not a distinct provider, model, or autonomous evidentiary authority.

In separate sessions, OpenAI's ChatGPT through Uriel started from Gemini's findings and the files of the repository. It attacked the results with programs of its own, extended them, repaired the proofs of Lemmas \ref{nozero} and \ref{reach}, found Theorem \ref{oddweights}, proved Theorem \ref{unequalpower} (the exact shares and conserved quantities there are Gemini's), contributed most of Section \ref{sec:beyond}, and wrote the Lean proofs for Theorems \ref{cubes} and \ref{oddweights}. For Theorem \ref{vanish} it found the route that Lean follows and wrote most of the Lean files. Claude wrote a second version of the last estimate, the step from addresses to area, and the Lean proof of Proposition \ref{escape} for every state. For Theorem \ref{power} it proposed the blocks of eight levels and wrote the Lean proof as printed, with those of Lemma \ref{halfstep} and Corollary \ref{stretched}; Claude wrote the proof by hand and a second Lean proof of the local facts. Theorem \ref{unit} and its proof are Uriel's; Claude simplified Step 1, checked the finite part with other programs and wrote the Lean proof of (a). Uriel also wrote the Lean proof of Theorem \ref{wait} and of the cell counts and finite walks in folders \texttt{60-wait} to \texttt{65-limits}; Claude added the link to bubbles and ran the five checkers on it and on the ten final applications.

\emph{Scope of the checks.} The $64$ entries comprise $62$ numbered results and two unnumbered results. Of the $51$ with a Lean mark, $50$ have relevant declarations in the project replay and one is external. Four further entries have mixed marks, one is computed and eight are proved by hand. A proof assistant checks that a stated theorem follows from its definitions. Whether those definitions and statements say what the text says has been reviewed only by AI systems. The refereeing by Gemini and Uriel is AI criticism, not human review or peer review. In general the checks cannot be counted as independent: the systems were often given one another's work, and Claude often checked proofs that it had written itself. The author recalls that some cross-checks between Uriel and Co-Scientist were blind, but the record does not show, case by case, which inputs were withheld. The one finding claimed here as made separately is the gap in the first proof of Theorem \ref{shapes}, which Gemini and Claude each found before seeing the other's. No person has checked any of the mathematics, and the paper has not been peer reviewed. Exact model versions were not recorded for all of the work, so none are given.

Justin Candler retains responsibility for contributor attribution, interpretation, the final claims, and release.

\clearpage

\appendix

\section{The machine-checked core}\label{app:lean}
The command \texttt{python3 reproduce/build\_lean.py} builds a selection of files and prints the statements and axioms of $89$ headline declarations. See \texttt{reproduce/\allowbreak expected.txt}. Folders \texttt{60-wait} through \texttt{65-limits} have separate scripts.

\subsection*{What the replay checked}
On 3 January 2027, Lean 4.37.0 rebuilt all $540$ active project files, including \texttt{GridCylinders.lean}. The two legacy files also compiled with their original Lean 4.15.0. We retain one earlier, as-received draft of \texttt{ConantExtensions} for comparison. It failed to compile and contributes no proof. Its repaired counterpart is in the active set.

The hardened Lean kernel, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche} and \texttt{con-ron} each accepted all $53$ nonempty project exports. Their digests match the \href{https://github.com/nousentllc/conant-gasket/tree/d40878dcf61f335e10203849ddd91f65c5554118/verification/25905950/receipts/final}{earlier exports}. There are $8{,}558$ occurrences of theorem roots from $500$ files, with $8{,}438$ distinct names. Some names are generated and some recur in separate environments. The other $40$ active files compiled without contributing roots. A batch with no roots is excluded.

We checked three Open Math Agents solutions separately, one export of \texttt{OMA.solution} for each of A328078, A328079 and A330569. Only A328078 supplies the recurrence in Theorem \ref{count}. Placeholders in the statement templates receive no credit. All three solution exports passed the same five checks.

The \href{https://nousentllc.github.io/conant-gasket/verification/draft-3/Conant-Draft-3-Verification.html}{\underline{interactive report}} and \href{https://github.com/nousentllc/conant-gasket/tree/86edc6ea35401c258b104c7af93d76abf4ca50c2/verification/draft-3/receipts}{\underline{checker receipts}} record the Draft 3 inputs. This edition preserves every active Lean source and all $64$ result statements. Use result numbers to match the report to this edition, since page and line numbers can change. The updated index in the archive classifies $32$ direct matches, $17$ model-based matches, eight partial matches, one conditional match and one external result. Five entries have no matching formal proof in this audit ($2.5$, $3.3$, $4.4$, $6.5$, $6.6$). These judgments concern how the statements correspond. The checkers verify logical dependencies.

The main project and the two earlier files are in the folder \texttt{2-lean} of the repository. The projects of Uriel have folders of their own.

\subsection*{The main theorems, from the pen rule}
The project \texttt{ConantGasket} (Lean 4.37, Mathlib 4.37, about 4000 lines, written by Claude) defines the pen rule for every $b$, every number of colours and every doodle: rays are added level by level, and the colour of a ray is the sum of the colours that it has crossed. A bubble is defined by the colours of lines, not by sums. The project derives its conclusions from those definitions. Table \ref{leantable} lists the main statements.

\begin{table}[ht]
\centering
\small
\caption{What the project \texttt{ConantGasket} proves.}
\label{leantable}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}@{}}
\toprule
In this paper & In Lean & Remarks \\
\midrule
Lemmas \ref{step}, \ref{transfer}, \ref{tally} & \texttt{R\_step}, \texttt{P\_step}, \texttt{st\_step}, \texttt{tally\_step} & sums of every order, for every $b$ \\
Theorems \ref{main}, \ref{blocks} & \texttt{bubble\_iff\_tally}, \texttt{B1\_bubble}, \texttt{B2\_bubble} & for every doodle \\
Theorem \ref{size}, first half & \texttt{conant\_white\_area} & the area; not the dimension \\
Theorem \ref{classification} & \texttt{classification}, \texttt{bubble\_iff\_primes} & in (iii) bubbles exist and never cover more than $1-b^{-8}$ \\
Theorem \ref{none} & \texttt{no\_bubble\_of\_prime}, \texttt{not\_bubble\_of\_top} & \\
Theorems \ref{forced}, \ref{fill} & \texttt{forced\_bubble}, \texttt{fill\_page} & one argument for all primes in Case 1 \\
Theorem \ref{graft} & \texttt{cut\_and\_paste}, \texttt{same\_inside} & \\
Lemma \ref{z} & \texttt{bubble\_z} & ``deep enough'' instead of two levels; as printed in Table \ref{leantable3} \\
Theorem \ref{exception} & \texttt{dichotomy}, \texttt{almost\_all}, \texttt{never\_white} & every $m$; with the residues of $z$ in Table \ref{leantable3} \\
Theorem \ref{exist} & \texttt{exists\_bubble} & \\
Theorem \ref{share} & \texttt{seventeen\_fortieths}, \texttt{share\_eight} & for every cell of every doodle \\
\bottomrule
\end{tabular}
\end{table}

Lean reports only its three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and there are no unfinished steps. The definition of the pen rule cannot be proved right; we compared it with a program that draws one ray after the other and uses no formulas, in $1982$ segment colours for seven pairs $(b,m)$. The file \texttt{COVERAGE.md} goes through the paper result by result.

No statement of the paper turned out to be wrong. Three became stronger on the way: the converse in Theorem \ref{main} for every doodle, the last part of Theorem \ref{exception} for every $b$ instead of a check for $b=2,6,10$, and Theorem \ref{share} for every cell.

\subsection*{The share tends to zero}
Theorem \ref{vanish} is \texttt{Cutoff.theorem810}, in the folder \texttt{30-area-review}. It starts from the definitions of \texttt{ConantGasket} and has no further hypotheses. The files are in these folders.
\begin{itemize}\raggedright
\item \texttt{19-reach-budget}, \texttt{22-formal-review}, \texttt{23-decay} (Uriel): the scaled space over $\mathbb Q_2$, the series $\tau$ built from \eqref{tau}, the operators $T_{e,f}$, the normalized finite count in Lemma \ref{onedim}, the estimate \eqref{shell} for $\Lambda(r)=r+3$, Step 3 of Lemma \ref{reach}, the corner lemma, the case $M\le m$, the product measure and the limit argument.
\item \texttt{24-origin}, \texttt{26-closure} (Uriel): the finite check (F), the count of white grid cells, and the way down in Step 4.
\item \texttt{27-identity} (Uriel): the identity that ties the operators to the cell rule (\texttt{Formal.counts}, \texttt{Formal.events}), and the reduction of the case $M>m$ to eight comparisons on each line.
\item \texttt{28-jet-estimate} (Uriel): those comparisons, and Theorem \ref{vanish} for random digits (\texttt{Jet.addressLimit}).
\item \texttt{29-page-area} (Claude): a second version of the comparisons, the step to area (\texttt{Share.areaLaw}, \texttt{Share.vanish}), and the two guards on the definitions.
\item \texttt{30-area-review} (Uriel): the statement with $2^k$ colours for $k\ge1$, and the two consequences named in Section \ref{sec:vanish}.
\item \texttt{31-escape} (Claude): Proposition \ref{escape} and Lemma \ref{nozero} for every state (\texttt{States.proposition813}, \texttt{States.lemma816}).
\item \texttt{32-unrestricted} (Uriel): Lemma \ref{reach} for every state (\texttt{Rescue.lemma817}), the better constant (\texttt{FloorBound.quantitative813}), the floor (\texttt{FloorBound.floorAt}) and the first rate (\texttt{Ladder.geometric}).
\end{itemize}
The checked exports use only the allowed axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Uriel replayed Claude's proof of \texttt{Share.vanish} from its sources. Claude rebuilt from source every module that the proof uses in the other folders, and the new files of \texttt{30-area-review} and \texttt{32-unrestricted}. Four reports from Gemini served as leads for the folder \texttt{26-closure}.

\subsection*{A power of $k$}
The folder \texttt{33-power-law} is Uriel's. Theorem \ref{power} is \texttt{Sprint.explicit818}, with the constants as printed, for every $k\ge1$. Lemma \ref{halfstep} is \texttt{Sprint.lemma819}, \texttt{Sprint.uniqueHalf} and \texttt{R18.rawTau}. Corollary \ref{stretched} is \texttt{Sprint.paper820}, with the bound on the rises as a hypothesis (\texttt{Sprint.Jump}); for rises of at most $1$, \texttt{R18.unitExponential} gives exponential decay. Part (a) of Theorem \ref{unit} supplies the hypothesis. It is \texttt{UnitStep.unitJump} in \texttt{38-unit-jump} (Claude), and \texttt{UnitStep.printed} there is part (b) as printed, without any assumption. That folder proves the $144$ values of $\tau$ with indices up to $11$, Step 1 for all indices, and Uriel's certificate. \texttt{37-first-double-jump} has Uriel's programs and the earlier searches. The steps of the proof have names of their own: the drift (\texttt{R18.drift}, \texttt{Sprint.entryDrift}), the conserved parity and the address (\texttt{Sprint.conserved}, \texttt{lock}, \texttt{force}), the bounds of Step 4 (\texttt{Sprint.sharpDepth}, \texttt{sharpPot}, \texttt{peakRadius}), the floor (\texttt{Sprint.saveAt}) and the expected waiting time with $B=8\,388\,630$ (\texttt{Sprint.expectedTime}). Claude rebuilt the twenty files of this folder. In \texttt{35-power-law-second-proof} Claude proves the local facts another way (\texttt{Local.localData}); the result is \texttt{Printed.power818}.

The folder \texttt{40-fate-law} (Claude) has the whole of Theorem \ref{fate} and Corollary \ref{twokinds}, for doodles with integer colours, so that all numbers of colours $2^k$ are read off one picture. \texttt{Fate.fate} is the theorem, with the depth as printed (\texttt{Fate.depth}); \texttt{Fate.fate\_one} says that kind (a) does not occur for $j=1$, \texttt{Fate.not\_both\_kinds} and \texttt{Fate.AllWhite.mono} that the kinds exclude each other, and \texttt{Fate.fate\_blank} is the claim on the blank page. ``Almost every point'' means that the share of the cells $n$ levels down that are bubbles tends to $1$. The least depths after the theorem are computed, not in Lean.

The folder \texttt{41-white-blocks} (Claude) has Theorem \ref{shape}. \texttt{Blocks.K} is the closure of everything drawn, with the frame, and \texttt{Blocks.IsBlock} a component of its complement. The finite part is \texttt{Blocks.closedN} ($1737$ neighbourhoods) and \texttt{Blocks.newborn}. The folder \texttt{42-fragility} (Claude) has Proposition \ref{fragile}. \texttt{Frag.D} is the probability, for two points with digits that differ independently, that exactly one of them lies in a cell that is white with eight colours after $n$ levels; the theorem is about the limit for $n\to\infty$.

The folder \texttt{45-facets} (Claude) has Theorems \ref{shapes} and \ref{families}. \texttt{Facets.region} is the set of cells reached from a cell without crossing a drawn line, \texttt{Facets.Facet} says that a rectangle is the region of each of its cells, and \texttt{Facets.classSize} lists the six classes with McIlroy's numbers $R_k$. The finite part is \texttt{Facets.all\_ok}, the $222$ kinds with their $1330$ new facets.

The folder \texttt{44-odd-residues} (Claude) has Proposition \ref{odd} (\texttt{OddGasket.oddResidues}), for every $b\equiv2\pmod4$, every $2^r$ and every doodle. \texttt{OddGasket.cellsWith} is the finite set of cells $n$ levels inside with a given value of $z$, and the theorem is about its share. The abstract part is \texttt{OddWalk.cellLimit} in the folder \texttt{46-all-cuts} (Uriel). The finite part is three computations modulo $8$ on the $32$ sums of order at most $3$, for the eight classes of $b$ modulo $32$. Its export passed the same five checkers, with only the three standard axioms.

The folder \texttt{47-escape-all-cuts} (Claude) has Theorem \ref{allcuts}, on top of Uriel's \texttt{46-all-cuts}. Part (a) is \texttt{Wide.size823}: among all $b^{2n}$ addresses of $n$ digit pairs at least the share $b^{-51}$ leads only through states of size at least $\frac18|\varphi|$. Part (b) is \texttt{Wide.power823}: \texttt{Wide.bubbles} is the set of the bubbles for $2^k$ colours among the cells of level $n$ of the blank page, and its share is at most $2k^{-\delta}$ for all $k\ge1$ and all $n$. Part (c) is \texttt{Wide.exponential823} under its jump bound. The passage to infinite time and area is given by hand before the proof. Its export passed the same five checkers, with only the three standard axioms.

\subsection*{Statements that were first proved by hand}
The folder \texttt{34-by-hand-to-lean} (Claude, following a plan by Gemini) treats the statements of Table \ref{leantable2}, again from the pen rule. Groups have a pen rule of their own there, with ordered products of labels, and white points are points of the plane with Lebesgue measure.

\begin{table}[ht]
\centering
\small
\caption{What the folder \texttt{34-by-hand-to-lean} proves.}
\label{leantable2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
In this paper & In Lean & Remarks \\
\midrule
Proposition \ref{mirror}(b) & \texttt{Mirror.same\_iff} & for lines in any two cells of any two doodles \\
Corollary \ref{trains} & \texttt{Trains.trains} & all five strips, every scale \\
Corollary \ref{late} & \texttt{Waiting.line\_within}, \texttt{Waiting.sharp} & sharp for every $b$ and every ring of colours \\
Corollary \ref{cf} & \texttt{Waiting.continued\_fraction} & \\
Corollary \ref{blanking} & \texttt{Blanking.blanking\_frame}, \texttt{Blanking.two\_strokes} & every $m\mid b$; the two strokes for two colours \\
Corollary \ref{strict} & \texttt{Doubling.exists\_strict}, \texttt{Doubling.area\_strict} & the cell, and the limits of the shares \\
Theorem \ref{blank} & \texttt{Blank.independent}, \texttt{Blank.not\_automatic} & independence and the infinite kernel; the count is in Table \ref{leantable3} \\
Theorems \ref{twins}, \ref{groups} & \texttt{Twins.twins}, \texttt{Twins.twins\_central}, \texttt{Twins.quaternion\_dihedral} & the same points up to area $0$; not the value of the area \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Nine statements as printed}
For nine statements Lean had covered a weaker form or a part, or nothing. The folder \texttt{36-exact-statements} (Claude) proves them as they are printed here, for all $b$, $\ell$ and $K$ that the text allows. In Theorem \ref{parity} the colours are integers, which loses nothing, since every doodle modulo $2^K$ is the reduction of one with integer colours.

\begin{table}[ht]
\centering
\small
\caption{What the folder \texttt{36-exact-statements} proves.}
\label{leantable3}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}@{}}
\toprule
In this paper & In Lean & Remarks \\
\midrule
Lemma \ref{transfer} & \texttt{Exact.sums}, \texttt{zero\_order}, \texttt{leading}, \texttt{vanish} & the formula, (a) and (b) \\
Lemma \ref{finite} & \texttt{Exact.finite}, \texttt{finite\_up} & both sentences \\
Lemma \ref{z} & \texttt{Exact.lemma81} & two levels \\
Theorem \ref{exception} & \texttt{Exact.theorem82}, \texttt{theorem82\_area}, \texttt{not\_both}, \texttt{blank\_caseII} & with the residues of $z$ in both cases \\
Theorem \ref{parity} & \texttt{Phi.part\_a}, \texttt{uniqueness}, \texttt{ready\_bubble}, \texttt{phi\_zero}, \texttt{phi\_one}, \texttt{part\_c} & (a), (b) and (c); uniqueness already for the digits $0$ and $1$ \\
Lemma \ref{series} & \texttt{TauU.exactly\_one}, \texttt{child\_rule}, \texttt{colour}, \texttt{zero\_quiet} & for a cell of any doodle; on Uriel's model of the series \\
Theorem \ref{indep} & \texttt{Count.theorem101} & the symbols are free generators, as in the text \\
Lemma \ref{invisible} & \texttt{Count.exists\_lm}, \texttt{Hidden.zero}, \texttt{Hidden.child} & existence of $\lambda$; the pairs stay invisible \\
Theorem \ref{blank} & \texttt{Count.page\_count} & the count; the rest is in Table \ref{leantable2} \\
\bottomrule
\end{tabular}
\end{table}

The theorems of all four folders, with everything they use, passed the hardened Lean kernel and the same four other checkers, with only the three standard axioms.

\subsection*{Waiting times, cell counts and finite walks}
Uriel wrote the folders \texttt{60-wait} to \texttt{65-limits}. The folder \texttt{60-wait} proves Theorem \ref{wait}; Claude added \texttt{WaitBubble.lean}, which identifies a cell with zero tally with a bubble. The folders \texttt{61-growth} and \texttt{65-limits} prove the growth rates and cell counts behind Theorem \ref{size} and Corollary \ref{dims}. The folders \texttt{62-shares} to \texttt{64-cubes}, with \texttt{65-limits}, prove that explicit finite walks tend to the numbers in Proposition \ref{fractions}, Theorem \ref{groups} and the two shares of Theorem \ref{cubes}. How those walks arise from the drawing, and why their limits are areas, is not formalized. The 17 exports recorded by Uriel, and two more by Claude for \texttt{blank\_wait\_bubbles} and for the ten applications in \texttt{Apply.lean} and \texttt{Table.lean}, passed the five checkers with only the three standard axioms. These folders replay by their own scripts; \texttt{build\_lean.py} does not build them. The Python programs that generate their tables are not part of any Lean proof.

\subsection*{Not formalized}
Missing are Proposition \ref{junction}, the shaving and the identification of $\log_2\lambda$ with the dimension in Section \ref{sec:geom}, the comparison with the Sierpi\'nski carpet, the step from the finite walks to the white area for the exact shares other than $\frac{17}{40}$, the identification of the counts in Corollary \ref{dims} with dimensions, the least depths in Theorem \ref{fate}, and unequal cuts except for the binary recurrences and the version of Lemma \ref{z} that the proof of Theorem \ref{unequalpower} uses. Lemmas \ref{sizes} and \ref{algebra} have formal ingredients only. The relative-boundary argument following Corollary \ref{twokinds} is by hand. Corollary \ref{stretched} assumes the jump hypothesis. Theorem \ref{unit} gives the unconditional binary result for the blank page in its stated range. For Theorem \ref{allcuts}, the limit arguments and the condition in part (c) are detailed in the text.

\subsection*{Cubes, weights and orders}
Uriel proved Theorem \ref{cubes} without the two fractions (folders \texttt{11-cyclic-lean} and \texttt{12-grid-threshold}, Lean 4.37, no Mathlib). Its main statements are \texttt{Gasket.Grid.critical} and \texttt{Gasket.Grid.coexistence}. Claude rebuilt it, and the export of the second folder passed the hardened Lean kernel and four other checkers, with the three standard axioms. The folder \texttt{13-memory-and-weights} proves Theorem \ref{oddweights} (\texttt{Gasket.Odd.block}, \texttt{sync}, \texttt{bound}, \texttt{both}); it was rebuilt and checked in the same way. The file \texttt{3-checks/GridCylinders.lean} adds that the boxes of the second kind can be chosen so that no box inside them is ever white. Theorem \ref{order} is in the folder \texttt{22-cut-order}, which Claude wrote on Uriel's model of the grid (\texttt{part\_a}, \texttt{part\_a\_never}, \texttt{part\_b}, \texttt{part\_c}, and the test \texttt{fills} with \texttt{fills\_volume}, all in \texttt{Gasket.CutOrder}). Its export passed the hardened Lean kernel and the same four other checkers, with the three standard axioms.

\subsection*{Two earlier files}
The file \texttt{Conant.lean} (Lean 4.15, core library only) defines the pen rule by toggling at each drawn segment, and proves:
\begin{itemize}
\item \texttt{never\_crossed}: if the six parities of a cell are even, no piece of any line is ever drawn strictly inside it, at any later level;
\item \texttt{B1\_persists}, \texttt{B2\_persists}: this holds for $B_1$ and $B_2$;
\item \texttt{Thirds.every\_cell\_crossed}: with thirds in place of halves, every cell is crossed at the next level.
\end{itemize}
Lean reports only the standard axioms \texttt{propext} and \texttt{Quot.sound}. The file uses the running sums that include the last row and column in place of the strict ones here. The two tallies vanish together: if $Q$ and $A$ are $XP$ and $YP$ with the last term included, then $Q=XP+P$, $A=YP+P$, and similarly for the others.

A second file, \texttt{ConantExtensions.lean}, was written by Gemini and repaired by Claude until Lean 4.15 accepted it; the statements were not changed. It starts from the one-level rule \eqref{one}, written out with the binomial sums of Lemma \ref{transfer} as an explicit matrix for every $b$. That this matrix describes the pen rule is not proved in that file; we compared it with an independent program in $9600$ entries. From there it proves:
\begin{itemize}
\item \texttt{unique\_intertwiner\_X}, \texttt{\_Y}, \texttt{\_XY}: part (a) of Proposition \ref{mirror}, with uniqueness;
\item \texttt{deficit\_val}: Lemma \ref{weights}, for all even $b$, all digits and all sums;
\item \texttt{phiK\_invariant}: the parity $\Phi_K$ of Theorem \ref{parity} is conserved, for all $b\equiv2\pmod4$, all digits and all $K$;
\item \texttt{b2\_Gprime\_psi3\_conserved} and \texttt{b6\_blank\_bubble\_splits\_fates}: for $b=2$ the sum $z+XY^2P+X^2YP$ does not change inside a bubble (Section \ref{sec:fate}), and for $b=6$ the blank page has a bubble for two colours that contains both eight-colour fates.
\end{itemize}
Here Lean also reports the standard axiom \texttt{Classical.choice}. The folder \texttt{36-exact-statements} now covers Theorem \ref{parity} from the pen rule on.

\section{Programs}\label{app:prog}

The following programs and their expected outputs are in \texttt{3-checks} in this archive. The \href{https://github.com/nousentllc/conant-gasket}{public repository} may carry a different revision.
\begingroup
\small
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Program & What it checks \\
\midrule\endhead
\texttt{check\_against\_conant.py} & our model against Conant's program and Sigrist's counts \\
\texttt{verify\_dimension.py} & \ref{size}: binary graph from ten rounds, polynomial and root checks \\
\texttt{verify\_bubbles.py} & Sections \ref{sec:persist} and \ref{sec:geom}: \ref{main}--\ref{size}, \ref{shape} \\
\texttt{verify\_facets.py}, \texttt{survey\_g15.c} & Section \ref{sec:facets} \\
\texttt{verify\_odd.py} & \ref{tally}, \ref{cf}, \ref{forced}, \ref{fill}, \ref{dims}, \ref{graft} \\
\texttt{verify\_classification.py} & \ref{transfer}, \ref{finite}, \ref{none}, \ref{late}, \ref{fill}, \ref{share} \\
\texttt{verify\_shares.py} & \ref{z}, \ref{exception}, \ref{share} and the table of shares \\
\texttt{verify\_attacks.py} & the strip step of \ref{shapes}, the remark after \ref{share}, \ref{exception} for $b\ge6$, \ref{odd} \\
\texttt{verify\_fate.py} & \ref{wait}, the contacts in \ref{shape}, \ref{fate}, \ref{twokinds} \\
\texttt{verify\_independent.py} & Section \ref{sec:indep} \\
\texttt{compare\_rectangle.py} & \eqref{uac} against the functions measured by Co-Scientist \\
\texttt{verify\_unequal.py} & \ref{unequal}, drawn directly from the pen rule \\
\texttt{exact\_shares.py} & \ref{fractions} \\
\texttt{verify\_wave2.py} & \ref{junction}, \ref{mirror}, \ref{trains}, \ref{weights}, \ref{exist}, \ref{parity}, \ref{blank}, the nine functions and the mixed doodle in Section \ref{sec:fate} \\
\texttt{verify\_unequal\_fill.py} & \ref{unequalall}, the shares for unequal cuts, growth rates with four colours \\
\texttt{verify\_unequal\_powers.py} & \ref{unequalpower}: thresholds, exact shares, conserved quantities, the failure of the fate law \\
\texttt{verify\_unequal\_proof.py} & \ref{unequalpower}: the rule for the sums against drawn rays, and every address in the proof \\
\texttt{verify\_unequal\_traces.py} & \ref{unequalpower}(c): two parity traces for $81$ cut pairs each \\
\texttt{verify\_exist\_short.py} & \ref{exist} and \ref{strict}: the short proof followed step by step \\
\texttt{verify\_mod4\_bases.py} & the fifteen sums for $b=2,6,10,14$ in the remark after \ref{escape} \\
\texttt{verify\_all\_cuts.py} & \ref{allcuts}: finite checks of the earlier proof, and the rises by $2$ and $3$ \\
\texttt{verify\_limit\_share.py} & the limit share and the $151$ states in Section \ref{sec:exc} \\
\texttt{verify\_referee.py} & the recurrence against drawings, \ref{weights}, the step in \ref{exception} and \ref{fate} about odd orders, \ref{strict} \\
\texttt{verify\_power\_law.py} & \ref{halfstep}, \ref{power}: the half-step rule for $\tau$, its denominators, the drift inequality for all entries with indices up to $16$, the square modulo $2$ and the constants \\
\texttt{verify\_vanishing.py} & \ref{series}--\ref{reach}: the series $\tau$, the bounds and the identities (its $4\times4$ certificate is superseded) \\
\texttt{verify\_fixed\_space.py} & \ref{nozero}: the three solutions and the $3\times3$ matrix, from the equation that defines $\tau$ \\
\texttt{verify\_cubes\_proof.py} & \ref{cubes}: the steps of the proof, run on the rule \\
\texttt{verify\_reach.py} & \ref{reach}: the estimates of Steps 1 to 3 in a finite range \\
\texttt{verify\_reach\_flow.py} & \ref{reach}: many large lines at once, for several $R$ \\
\texttt{verify\_reach\_core.py} & the same with a full square of size $\frac12M$ \\
\texttt{verify\_corner.py} & the finite check (F) and the one-variable facts in \ref{onedim} \\
\texttt{verify\_review.py} & the depth at $37$, the edge gaps, the bound in \ref{nozero}, the shares in \ref{cubes} \\
\texttt{verify\_groups\_independent.py} & \ref{groups}, from drawings only \\
\texttt{verify\_twins.py} & \ref{twins}, the groups of order $16$, the strip for $S_3$ \\
\texttt{verify\_m16.py} & the group $M_{16}$ after \ref{twins} \\
\texttt{verify\_fragile.py} & \ref{fragile}, starting from the rule \\
\texttt{verify\_orders.py} & \ref{order}: drawn rays, the two finite checks, all orders for $D\le4$ \\
\texttt{verify\_periodic\_orders.py} & the $2628$ schedules in Section \ref{sec:open} \\
\texttt{make\_order\_plates.py} & draws Figures \ref{fig:fragile} and \ref{fig:order} \\
\texttt{make\_extra\_plates.py} & draws Figures \ref{fig:jim} and \ref{fig:twins} \\
\texttt{compare\_terlep\_slide.py} & Terlep's picture with lines of $i$ against the rule with four colours \\
\texttt{compare\_lean\_matrix.py} & the matrix in \texttt{ConantExtensions.lean} against the rule \\
\texttt{make\_plates.py} & draws Figures \ref{fig:gasket}, \ref{fig:facets} and \ref{pl:trains}--\ref{pl:lambda} \\
\bottomrule
\end{longtable}
\endgroup

\section{Visual appendix}\label{app:visual}

The plates here are original to this paper. The file \texttt{conant\_gasket\_supplement.pdf} holds 22 plates that Google's AI Co-Scientist made on 31 December 2026, at the author's request. Pictures by Conant, Sloane, Sigrist and Fathauer are not reproduced; they can be seen at \cite{oeis}.

\plate{0.98}{plate_trains.png}{The colour-symmetric strips of Corollary \ref{trains}, close to their axes: (a) column $8\cdot2^2$, (b) column $12\cdot2^2$, (c) column $6\cdot2^3$, McIlroy's train, (d) row $16\cdot2^2$, (e) row $8\cdot2^3$. Each strip is $64$ cells long. Black lines have a partner on the other side of the axis, red ones do not. In (c) partners correspond under a half turn about the centre of the strip, in the others under reflection.\label{pl:trains}}
\plate{0.93}{plate_family.png}{The family. Rows: the number of parts into which each gap is cut. Columns: the number of pen colours. The titles state the classification of Theorem \ref{classification}, not what is visible at this depth.\label{pl:family}}
\plate{0.93}{plate_nine.png}{The nine kinds of crossed cell of Theorem \ref{wait}, at level 9. Light cells are close to a white block in time: the lightest have two white children.\label{pl:nine}}
\plate{0.93}{plate_tree.png}{The same nine classes as a family tree. The whole page is the centre, ring $n$ holds the cells of level $n$, and the four children of a cell sit next to each other outside it. Pale wedges are white blocks with all their descendants. The two widest are $B_1$ and $B_2$.\label{pl:tree}}
\begin{figure}[p]\centering
\includegraphics[width=0.93\textwidth]{figures/plate_tapestry.png}
\caption{Inside $B_1$ and $B_2$ with eight colours, six levels in. Only even colours occur, no part ever becomes permanently white, and the two patterns differ.}\label{pl:tapestry}
\vspace{1.2em}
\includegraphics[width=0.93\textwidth]{figures/plate_growth.png}
\caption{The part of the page that is white for ever, by level, for $b=2$: $40\,000$ random points, tested exactly at each level. Thin lines are the limits.}\label{pl:growth}
\end{figure}
\begin{figure}[p]\centering
\includegraphics[width=0.9\textwidth]{figures/plate_spectrum.png}
\caption{Why the number of regions and the dimension share a constant. Left: the roots of $p(x)$, the factor of degree $7$ in Barker's formula, and of $p(-x)$. Right: squaring folds them onto the seven roots of $q(y)$, which are eigenvalues of the $77\times77$ matrix. The largest is $\lambda\approx3.8494$, and $\log_2\lambda$ is the dimension.}\label{pl:spectrum}
\vspace{1.2em}
\includegraphics[width=0.62\textwidth]{figures/plate_lambda.png}
\caption{Coefficients of the series $\lambda$ of Section \ref{sec:indep} modulo small primes, to order $162$. White is $0$. Apart from the first few rows and columns no pattern is visible.}\label{pl:lambda}
\end{figure}

\end{document}